\documentclass[a4paper,11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[inner=23mm,outer=23mm,top=24mm,bottom=23mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{needspace,xcolor}
\definecolor{linkblue}{RGB}{20,66,103}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=linkblue,
  urlcolor=linkblue,citecolor=linkblue,
  pdftitle={The twisted second moment without conjugation over all primitive cubic Hecke characters of the Eisenstein field},
  pdfsubject={Primitive cubic characters, cubic Gauss sums and multiple Dirichlet series}]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2,pdfauthor={Ziwei Hong and Mo Li}}
\allowdisplaybreaks[1]

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{hyp}[thm]{Conjecture}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[1]{\frac{1}{2\pi i}\int_{(#1)}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\eps}{\varepsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\wh}{\widehat}
\newcommand{\ph}{\widehat\Phi}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}

\newcommand{\ff}{\mathfrak f}
\newcommand{\pp}{\mathfrak p}
\newcommand{\la}{\mathfrak l}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cube}{\mathcal C_3}
\newcommand{\cX}{\mathcal X_3}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathscr L}

\newcommand{\Nm}{\mathrm N}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\GG}{\mathscr G}
\newcommand{\ga}{g_\infty}

\newcommand{\ZZ}{Z_H^{++}}
\newcommand{\rH}{\mathcal R_H}
\newcommand{\bbC}{\mathbb C}
\newcommand{\et}{e_{\mathrm{tr}}}

\title[The full family of primitive cubic Hecke characters]
  {The twisted second moment without conjugation over all primitive cubic Hecke characters of the Eisenstein field}
\author{Ziwei Hong}
\address[Ziwei Hong]{School of Mathematics, Renmin University of China\newline
  \hspace*{\parindent}School of Mathematics and Statistics, University of New South Wales}
\email{\href{mailto:hongziwei@live.com}{hongziwei@live.com}}
\author{Mo Li}
\address[Mo Li]{The Chinese University of Hong Kong, Shenzhen}
\email{\href{mailto:limof1995@gmail.com}{limof1995@gmail.com}}
\date{}

\begin{document}
\begin{abstract}
We evaluate the twisted second moment without conjugation of primitive
cubic Hecke $L$-functions over $\Q(\sqrt{-3})$, including the characters
ramified above $3$. For a fixed ideal twist and conductor norm at most
$X$, we obtain explicit terms of orders $X\log X$ and $X$ with an
unconditional error $O(X(\log X)^{-c})$ for some $c>0$. The same
method allows smooth weights and independent complex shifts. Both
main terms come from a double pole in the conductor variable. For
the remaining terms we obtain cancellation among factorizations of
a fixed ideal by varying the ratio of the two polynomial lengths.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\jot}{2.5pt}

\begingroup
\small
\renewcommand{\baselinestretch}{0.97}\selectfont
\tableofcontents
\endgroup

\section{Introduction}\label{sec:results}

Let $K=\Q(\sqrt{-3})$, $\OO=\Z[\omega]$, $\omega=e^{2\pi i/3}$ and
$\la=(\lambda)$, where $\lambda=\sqrt{-3}$. For a fixed nonzero
integral ideal $H$ of $\OO$ we study
\begin{equation}\label{defM}
 S_H(X;\Phi)=\sum_{\chi\in\cX}\chi(H)L(\half,\chi)^2
                    \Phi\!\left(\frac{q_\chi}{X}\right).
\end{equation}
Here $\cX$ consists of all primitive Hecke characters of $K$ of exact
order three, and $q_\chi=\Nm\ff_\chi$ is the absolute norm of the
conductor. We include characters ramified at $\la$, count $\chi$ and
$\bar\chi$ separately and retain all Euler factors of $L(s,\chi)$.
As usual $\chi(I)=0$ if $(I,\ff_\chi)\ne1$. We take $X\ge2$ and either
$\Phi\in C_c^\infty(0,\infty)$ or $\Phi=\ind_{(0,1]}$, writing $S_H(X)$
in the latter case.

Let $\mathscr D$ be the set of nonzero cubefree elements of $\OO$
up to sign. Since $K$ has class number one and $(\OO^\times)^3=\{\pm1\}$,
each class in $K^\times/K^{\times3}$ has a unique representative
in $\mathscr D$. For $x\in\mathscr D$ let $\xi_x$ be the primitive
Hecke character determined by
\[
 \xi_x((a))=\left(\frac{x}{a}\right)_3
 \qquad(a\equiv1\pmod3,\ (a,3x)=1).
\]
Put $\mathfrak r(x)=\prod_{\pp\mid(x),\,\pp\nmid3}\pp$ and write
$e(x)$ for the conductor exponent of $\xi_x$ at $\la$.
As we show in Sections~\ref{sec:raydata} and~\ref{sec:local},
the nontrivial classes parametrize $\cX$ without repetition. Thus
\begin{equation}\label{parammoment}
 S_H(X;\Phi)=
 \sum_{\substack{x\in\mathscr D\\x\ne1}}
 \xi_x(H)L(\half,\xi_x)^2
 \Phi\!\left(\frac{3^{e(x)}\Nm\mathfrak r(x)}{X}\right).
\end{equation}
A prime away from $3$ may occur in $(x)$ with exponent one or two.
These exponents give the two conjugate local characters, both of
conductor exponent one. The exponent $e(x)$ is given by \eqref{localexponent}.

The functional equation with root number $\epsilon_\chi$ gives
\begin{equation}\label{phase}
 L(\half,\chi)^2=\epsilon_\chi |L(\half,\chi)|^2 .
\end{equation}
Conjugate pairing makes \eqref{defM} real for real $\Phi$, but the
varying root number prevents us from recovering it from the absolute
second moment alone.

\subsection{The main result}
Write $\cube$ for the set of cubes of nonzero integral ideals and
$\tau(r)=\sum_{mn=r}1$. The terms with $Hmn\in\cube$ give both
main terms through a double pole in the conductor variable.

For a prime ideal $\pp$ write $Q=\Nm\pp$, $j=v_\pp(H)$ and let $e_j$
be the least nonnegative residue of $-j$ modulo three. We put
\begin{align}
 T_j(x)&=\sum_{\substack{k\ge0\\j+k\equiv0\ (3)}}(k+1)x^k
       =\frac{x^{e_j}[(e_j+1)+(2-e_j)x^3]}{(1-x^3)^2},\label{Tj}\\
 a_\pp(w)&=
 \begin{cases}
   2Q^{-w},&\pp\ne\la,\\
   2\cdot3^{-2w}+6\cdot3^{-3w}+18\cdot3^{-4w},&\pp=\la.
 \end{cases}\label{ap}
\end{align}
The function
\begin{equation}\label{FH}
 F_H(w)=\frac{((w-1)\zeta_K(w))^2}{3}
 \prod_\pp(1-Q^{-w})^2
 \big[T_j(Q^{-1/2})+\ind_{j=0}a_\pp(w)\big]
\end{equation}
is holomorphic near $w=1$. Put $C_H=F_H(1)$,
$D_H=F'_H(1)$ and $\ph(w)=\int_0^\infty\Phi(y)y^{w-1}\dd y$.
For the sharp cutoff $\ph(w)=1/w$. Write
\begin{equation}\label{main}
 \cJ_H(X;\Phi)=X\big[C_H\ph(1)\log X+C_H\ph'(1)+D_H\ph(1)\big].
\end{equation}

\begin{thm}\label{central}
Let $H$ be a fixed nonzero integral ideal of $\OO$. There exists
$c>0$ such that, for either choice of $\Phi$, as $X\to\infty$,
\begin{equation}\label{smfinal}
 S_H(X;\Phi)=\cJ_H(X;\Phi)+O_{H,\Phi}\big(X(\log(3X))^{-c}\big).
\end{equation}
In particular,
\begin{equation}\label{shfinal}
   S_H(X)=C_H X\log X+(D_H-C_H)X+
                      O_H\big(X(\log(3X))^{-c}\big).
\end{equation}
\end{thm}

Here $C_H>0$ by \eqref{FH}, and $-C_H X$ comes from differentiating
$1/w$ at $w=1$. Corollary~\ref{uniformtw} gives an error relative to
$C_H X$ for $\Nm\rad H$ up to a small power of $\log X$.

\subsection{The untwisted moment}
For $H=(1)$ we write
\[
 \zeta_K(s)=\frac{\rho_K}{s-1}+\gamma_K+O(s-1),\qquad
 \rho_K=\frac{\pi}{3\sqrt3}.
\]
Put
\[
 U_Q=\frac{1+2Q^{-3/2}}{(1-Q^{-3/2})^2},\qquad
 b_\pp=a_\pp'(1)=
 \begin{cases}-2Q^{-1}\log Q,&\pp\ne\la,\\-2\log3,&\pp=\la.\end{cases}
\]
\begin{cor}\label{unitcor}
For $H=(1)$, as $X\to\infty$,
\begin{equation}\label{unitcase}
 \sum_{q_\chi\le X}L(\half,\chi)^2
 =C_1X(\log X+B_1)+O\big(X(\log(3X))^{-c}\big),
\end{equation}
where
\begin{align}
 C_1&=\frac{\pi^2}{81}\prod_\pp (1-Q^{-1})^2\left(U_Q+\frac2Q\right),\label{C1}\\
 B_1&=\frac{2\gamma_K}{\rho_K}-1+
 \sum_\pp\left(\frac{2\log Q}{Q-1}+\frac{b_\pp}{U_Q+2/Q}\right).\label{B1}
\end{align}
\end{cor}
\begin{proof}
Since $T_0(Q^{-1/2})=U_Q$ and $a_\pp(1)=2/Q$ at every prime,
including $\la$, equation~\eqref{FH} gives \eqref{C1}. Taking its
logarithmic derivative at $w=1$ and using $B_1=D_1/C_1-1$ gives
\eqref{B1}. The summand in \eqref{B1} is $O(Q^{-2}\log Q)$, so
the series converges absolutely.
\end{proof}

\subsection{Related work}
For quadratic characters $L(\half,\chi)^2=|L(\half,\chi)|^2$.
Over $\mathbb F_q[T]$ with $q$ prime and
$q\equiv1\pmod4$, Florea \cite[Theorem~1.1]{Flo} determined the full
cubic polynomial in the second moment over monic squarefree
discriminants of degree $2g+1$. For prime conductors of the same
degree and odd $q$, Bui and Florea \cite[Theorem~1.1]{BF} obtained
the first two terms of the mean square.

For cubic characters over $\mathbb F_q[T]$ with $q$ odd, David, Florea
and Lal\'in \cite[Theorems~1.1 and~1.2, Corollary~1.3]{DFLmean}
obtained a lower bound for the number of nonzero central values
in both the Kummer and non-Kummer cases. They combined their first
moment formulas with a bound for the absolute second moment.
For $q\equiv2\pmod3$, they proved that a positive proportion of the
central values are nonzero \cite[Theorems~1.1, 1.3 and~1.6]{DFLnv}.
The proof uses Cauchy--Schwarz, an asymptotic for the mollified
first moment and an upper bound of the correct order for the mean of
$|L(\half,\chi)M(\chi)|^2$, where $M$ is their mollifier.
In the same non-Kummer family, Goel and Ray
\cite[Theorem~A]{GR} study the square $L(\half,\chi)^2$.

Over $K$, the sum in \cite[(1.5)]{Hong} runs over squarefree ideals
coprime to $3$. For an ideal with primary generator $x\equiv1\pmod3$
the summand is $|L^S(\half,\xi_x)|^2 W(\Nm(x)/X)$, with the Euler
factor at $\la$ omitted. In \eqref{parammoment} we average the
square without conjugation over all nontrivial cube classes,
use the full $L$-function and order by conductor norm.

For squarefree primary $x\equiv1\pmod9$, David, de Faveri, Dunn and
Stucky \cite[Theorem~1.1 and Corollary~1.7]{DFDS} evaluated the
smoothed absolute second moment and used the first two mollified
moments to prove positive-proportion nonvanishing. For the absolute second moment de Faveri
\cite[Theorems~1.2 and~1.3]{dF} obtained a bound in the conductor
aspect and an asymptotic formula with a secondary polynomial in
the squarefree family.

Diaconu, Ion, Pa\c{s}ol and Popa
\cite[Theorems~A, D and~10.5.2]{DIPP} evaluate twisted absolute
second moments. For $r=3$ write the part of $x$ prime to $3$
as $AB^2$ up to a unit, with $AB$ squarefree. In their cubefree
average the ordering is by $\Nm(AB^2)$ and the weight is $\tau(B)$.
In \eqref{parammoment} we use the full conductor $3^{e(x)}\Nm(AB)$,
count each character once and retain the root number in \eqref{phase}.

The two local choices at each prime away from $3$ give a double
pole in the conductor variable. They also lead to two conductor
factors $A,B$. The main difficulty is to obtain cancellation
when $\Nm A$ and $\Nm B$ are comparable and the two polynomial
lengths are comparable as well. We treat this range in
Theorem~\ref{newrect}.

\subsection{Further results}
Theorem~\ref{indep} allows independent shifts $s_i=\half+\nu_i$
in the two $L$-functions. For $|\Rea\nu_i|$ sufficiently small,
the error is $O(X^{1-\Rea h}(\log(3X))^{-c})$ locally uniformly in
the imaginary parts, where $h=(\nu_1+\nu_2)/2$. The same $h$ determines
the region $\Rea(w+h)>1$ to which we continue the triple Dirichlet
series \eqref{raw} meromorphically (Corollary~\ref{centralseries}). For arbitrary $\Rea\nu_i>0$,
Theorem~\ref{offcenter} gives a power saving.

Applying the functional equation to both $L$-functions introduces
the square of the root number. We prove the following estimate
for its twists.
\begin{prop}\label{rootprop}
For all nonzero integral ideals $I$ and $T\ge2$,
\begin{equation}\label{roots}
 \sum_{\substack{\chi\in\cX\\q_\chi\le T}}\epsilon_\chi^2\chi(I)
 \ll_\eps T^{49/50+\eps}(\Nm\rad I)^{1/2},\qquad
 \rad I=\prod_{\pp\mid I}\pp .
\end{equation}
\end{prop}

In Section~\ref{sec:prime} we estimate a prime contribution to the dual
sum both with and without the bounds for cubic Gauss sums in the
OpenAI preprint \cite[Theorems 1.1 and A.1]{OA}. For
$H=(1)$ and the sharp cutoff, the selected terms in \eqref{matched}
contribute $2\Rea P_{1,0}(X/9,Y)$ after pairing conjugate characters.
We obtain $O_\eps(X^{24/25+\eps})$ unconditionally
(Proposition~\ref{primebound}) and $o(X^{5/6}/\log X)$ assuming the
case $\ell=-1$ of \eqref{OAeq} (Theorem~\ref{condthm}), both uniformly
in $Y>0$. Theorem~\ref{central} for the full moment is unconditional.

\subsection{Outline of the proof}
As in the first moment calculation of \cite{Hong}, we keep the
original coefficients of the family. Here we start with the triple
Dirichlet series \eqref{raw} without correction polynomials. For each $r=mn$ we first
sum over the characters in the conductor variable $w$. Averaging over
the global units gives three Kummer characters.
Exactly one is principal if $Hr$ is a cube, and none is principal
otherwise. The two nontrivial local choices at each prime away
from $3Hr$ account for the factor $\zeta_K(w)^2$ in the principal
term. The sum over the cubes
converges at the center, and the double pole at $w=1$ gives both
terms of \eqref{main}.

Sections~\ref{sec:theta} and~\ref{sec:root} give the estimate
\eqref{roots} for the squared root numbers. In Section~\ref{sec:afe}
we choose the lengths in the approximate functional equation so that
this estimate saves a power of $X$ on the entire dual sum.
Proposition~\ref{separation} then reduces Theorem~\ref{central} to
cancellation in a single sum over $Hr\notin\cube$. We need only the
polar part computed in Section~\ref{sec:raw}, without continuing
the full triple series across $w=1$ at the center.

Write $P$ for the size of $\Nm r$. For $P\le X^{1-a}$, with $a>0$
fixed and small, we average the conductor series over $r$ before
Mellin inversion (Sections~\ref{sec:atom}--\ref{sec:short}). For
$P\ge X^{1+a}$ the two functional equations replace $P$ by the
dual length $Q^2/P$ on $q_\chi\asymp Q$. This length is short
compared with $Q$. In Section~\ref{sec:iteration} we relate
the mean squares of the two Gauss polynomials by Poisson summation.
The resulting estimate, Corollary~\ref{boostthm}, gives a power
saving on these rectangles in Section~\ref{sec:localize}.

The difficulty occurs when $P$ is comparable with $Q$. We factor
$r=mn$ and vary the lengths $U,V$ of the two sums at fixed $UV$.
Reflection of the longer sum in Section~\ref{sec:skew} gives
cancellation when the lengths are sufficiently far apart. To reach comparable lengths we
differentiate with respect to $\tfrac12\log(U/V)$. The resulting
weight $W$ satisfies
\[
             \int_0^\infty W(u,z/u)\frac{\dd u}{u}=0\qquad(z>0).
\]
This identity removes a double residue in Section~\ref{sec:fourth}
and the zero Fourier frequency in Section~\ref{sec:transratio}.
For the other frequencies we group the factorizations of a fixed
$r$ before taking absolute values. The mean squares in
Sections~\ref{sec:longJ}--\ref{sec:sparse} allow us to average over
the assignments of its small prime divisors. We adapt this argument from
\cite{fusion}, retaining the factor $\bar\chi_u(v)$ in $\GG(uv)$.

In Section~\ref{sec:newrect} we integrate the derivative and use
Section~\ref{sec:realstrip} to recover sharp conductor intervals.
The resulting decay in the three ratios in \eqref{xyt} lets us
sum over the lengths without losing the logarithmic saving.
Section~\ref{sec:centralproof} completes the proof of
Theorem~\ref{central}, and Section~\ref{sec:twoshift} uses the same
bounds with shifted divisor coefficients.

\subsection{Notation}
Ideals are nonzero and integral. We write $(a,b)$ and $[a,b]$ for
their greatest common divisor and least common multiple. We identify
ideals prime to $3$ with their primary generators, set
$|a|_K=\Nm a=|a|^2$ and write $a\sim A$ for $A\le|a|_K<2A$.
The positive constants $c,\delta,C$ may vary from line to line.
All vertical lines of integration are oriented upwards.

Weights are smooth of fixed compact support in the positive orthant
unless otherwise specified. Scales may vary by fixed factors.
The seminorm $\|W\|_k$ is the maximum of the supremum norms of
the logarithmic derivatives of order at most $k$, including $W$.
Fourier inversion in the logarithms separates variables with rapid
decay at the expense of finitely many seminorms. When using
\eqref{ratiozero} we keep the two variables together.

\section{The conductor series and its polar part}\label{sec:raw}
\subsection{The triple Dirichlet series}
For a nonzero integral ideal $I$ and $\Rea w>1$ put $\cD_I(w)=\sum_{\chi\in\cX}\chi(I)q_\chi^{-w}$.
If also $\Rea s_1,\Rea s_2>1$, absolute convergence gives
\begin{equation}\label{raw}
 \ZZ(s_1,s_2,w)=\sum_{\chi\in\cX}
 \frac{\chi(H)L(s_1,\chi)L(s_2,\chi)}{q_\chi^w}
 =\sum_{m,n}\frac{\cD_{Hmn}(w)}{(\Nm m)^{s_1}(\Nm n)^{s_2}}.
\end{equation}
We first extract the pole of $\cD_I$ at $w=1$ and then sum its
contribution over $m,n$.

\subsection{Characters on primary generators}\label{sec:raydata}

We call $a\in\OO$ primary if $a\equiv1\pmod3$ and write
$\chi_a(x)=(x/a)_3$. The six units represent all invertible classes
modulo $3$, giving a unique primary generator for every ideal prime
to $3$. Writing
$a\equiv1+a_2\lambda^2+a_3\lambda^3\pmod 9$, $a_i\in\{-1,0,1\}$,
we obtain from the supplementary laws \cite[(1.5)]{DR}
\begin{equation}\label{supplement}
             \chi_a(\omega)=\omega^{a_2},\qquad
             \chi_a(\lambda)=\omega^{-a_3}.
\end{equation}
These two characters generate the dual of the nine primary classes
modulo $9$.

Let $x=\pm\omega^b\lambda^j c$ with $c$ primary. We write
$c=c_1c_2^2c_3^3$, where $c_1c_2$ is squarefree and $c_3$ need
not be coprime to $c_1c_2$. Cubic reciprocity gives, for $a$ primary,
\begin{equation}\label{raydata}
 \chi_a(x)=
 \chi_a(\omega)^b\chi_a(\lambda)^j
        \chi_{c_1}(a)\bar\chi_{c_2}(a)\ind_{(a,c_3)=1}.
\end{equation}
The first four factors of \eqref{raydata} give the primitive
character $\xi_x$ on primary arguments, where for general $x$ we
use its representative in $\mathscr D$. Its part away from $3$ is
$\chi_{c_1}\bar\chi_{c_2}$. The last factor in \eqref{raydata}
retains the zeros at primes dividing only the removed cube.
In particular $\xi_x$ is principal precisely when $x$ is a cube.

\Needspace{12\baselineskip}
\subsection{Local conductors and the unit projection}\label{sec:local}
By class number one, $\chi\in\cX$ corresponds to a nontrivial
collection of local unit characters of order dividing three, trivial
almost everywhere, whose product is trivial on the global units.
At $\pp\nmid3$ both nontrivial choices have conductor exponent one.
At $\la$ write $U^{(j)}=1+\la^j\OO_{K_\la}$. The local logarithm
gives $(U^{(2)})^3=U^{(4)}$. Since $U^{(1)}=\mu_3\times U^{(2)}$
has index two in $\OO_{K_\la}^\times$, all such characters factor
through the quotient by $U^{(4)}$. There are $1,3,9,27$ of conductor
exponent at most $1,2,3,4$, respectively, giving \eqref{ap} by
successive differences.

To verify \eqref{parammoment}, take $x\in\mathscr D$ and choose
the sign so that $x=\omega^b\lambda^j c$ with $0\le b,j\le2$ and
$c$ primary. Write $c=AB^2$ with $A,B$ primary and $AB$ squarefree.
By \eqref{raydata} a ramified prime $\pp\nmid3$ divides $A$ or $B$
according as its character is $\chi_\pp$ or $\bar\chi_\pp$, so the
local choices determine both factors uniquely. At $\la$ the images of $\OO^\times$ and the
primary classes form a direct product in $(\OO/9)^\times$.
The local character $\theta$ must satisfy
\[
 \theta(\omega)=\overline{\chi_c(\omega)},\qquad
 \theta(a)=\omega^{b a_2-j a_3}\quad(a\equiv1\pmod3),
\]
by the unit condition and \eqref{supplement}. Conversely the two
independent coordinates $a_2,a_3$ show that every admissible
$\theta$ occurs for exactly one pair $(b,j)$. Testing successively
on $U^{(3)}$, $U^{(2)}$ and $\mu_3$ gives
\begin{equation}\label{localexponent}
 e(x)=
 \begin{cases}
  4,& j\ne0,\\
  3,& j=0,\ b\ne0,\\
  2,& b=j=0,\ \chi_c(\omega)\ne1,\\
  0,& b=j=0,\ \chi_c(\omega)=1.
 \end{cases}
\end{equation}
Thus $\ff_{\xi_x}=\la^{e(x)}(AB)$ and $\mathfrak r(x)=(AB)$.
For $H=(\alpha)$ the twist in \eqref{parammoment} is
\[
 \xi_x(H)=\chi_A(\alpha)\overline{\chi_B(\alpha)}\,\theta(\alpha).
\]
Here $\theta$ is evaluated modulo its conductor and extended by
zero on nonunits when $e(x)>0$. For $e(x)=0$ it is identically one,
so $\xi_x(\la)=(\lambda/c)_3$. We also write
$\chi_{A,B,\theta}=\xi_x$. Conjugation interchanges $A,B$ and replaces
$\theta$ by $\bar\theta$. The triple $(1,1,1)$ corresponds to the trivial class alone.

For a nonzero ideal $I$, we claim that
\begin{align}
 \cD_I(w)&=\ind_{I\in\cube}\Lambda_I(w)+E_I(w),\label{proj}\\
 \Lambda_I(w)&=\frac{\zeta_K(w)^2}{3}\prod_\pp(1-Q^{-w})^2
       \big(1+\ind_{\pp\nmid I}a_\pp(w)\big),\label{Lambda}
\end{align}
where $E_I$ is holomorphic for $\Rea w>1/2$.
To see this, write $I=(\alpha)$ and put
\[
 W_\la(w,\alpha)=
 \begin{cases}
    \displaystyle\sum_{\theta^3=1}\theta(\alpha)3^{-e(\theta)w},
                                    &\la\nmid\alpha,\\
    1,                              &\la\mid\alpha,
 \end{cases}
\]
where $\theta$ runs over the local unit characters and $e(\theta)$
denotes its conductor exponent. Since $\omega$ generates
$\OO^\times/(\OO^\times)^3$, averaging over the unit classes gives
\begin{equation}\label{projexact}
 1+\cD_I(w)=\frac13\sum_{b=0}^2 W_\la(w,\omega^b\alpha)
 \prod_{\pp\nmid3I}
 \left(1+\frac{\chi_\pp(\omega^b\alpha)+
                  \overline{\chi_\pp(\omega^b\alpha)}}{Q^w}\right).
\end{equation}
The $1$ on the left accounts for the trivial character. In the
$b$-th summand we extract $L(w,\xi)L(w,\bar\xi)$ with
$\xi=\xi_{\omega^b\alpha}$. The remaining factors at $\pp\nmid3I$
are $1+O(Q^{-2\Rea w})$, giving absolute convergence for $\Rea w>1/2$.

Both $L$-functions are entire unless $\omega^b\alpha$ is a cube.
This requires $I\in\cube$, in which case $\alpha=u\beta^3$ for
a unit $u$ and exactly one $\omega^bu$ is a cube. For that $b$
we extract $\zeta_K(w)^2$ from the local sums $1+a_\pp(w)$ at
$\pp\nmid I$ and $1$ at $\pp\mid I$, even if $3\mid v_\pp(I)$.
This proves \eqref{proj} and \eqref{Lambda}, including the factor
$1/3$. Since $\Nm\ff_\xi\ll\Nm\rad I$, convexity bounds $E_I(w)$
by a fixed power of $\Nm I$ on a small disk about $1$.

\subsection{Uniform counting estimates}\label{sec:count}
For a nonzero ideal $I$ write
\[
 A_I(X;\Phi)=\sum_{\chi\in\cX}\chi(I)\Phi(q_\chi/X),\qquad
 A_I(X)=\sum_{q_\chi\le X}\chi(I).
\]
By the divisor bound, $O_\eps(q^\eps)$ triples $(A,B,\theta)$
have conductor norm $q$.

\begin{lem}\label{counting}
For $X\ge2$ and either choice of $\Phi$, if $I\in\cube$, then
\begin{equation}\label{cnt1}
 A_I(X;\Phi)=\Res_{w=1}\big[X^w\ph(w)\Lambda_I(w)\big]
       +O_{\Phi,\eps}(X^{3/4}(\Nm I)^\eps).
\end{equation}
If $I\notin\cube$, then
\begin{equation}\label{cnt2}
 A_I(X;\Phi)\ll_{\Phi,\eps} X^{3/4}(\Nm I)^{1/2+\eps}.
\end{equation}
\end{lem}
\begin{proof}
For the sharp cutoff put $F=\Nm\ff_\xi$. If $\xi$ is nonprincipal,
we count generators modulo $\ff_\xi$ and divide by the number of
units. The area terms cancel by orthogonality, and similarity of
$\ff_\xi$ to $\OO$ gives an error $O(1+\sqrt{T/F})$ per class.
Summing for $T\ge F$ and counting ideals directly for $T<F$ yields
\[
 \sum_{\Nm m\le T}\xi(m)\ll\sqrt{FT}\qquad(T\ge1).
\]
Splitting the hyperbola at $\sqrt T$, we use this bound in one
variable on each side and in the overlap. Thus
\[
 \sum_{\Nm(mn)\le T}\xi(m)\bar\xi(n)
 \ll \sqrt{FT}\sum_{\Nm m\le\sqrt T}(\Nm m)^{-1/2}
 \ll F^{1/2}T^{3/4}.
\]
When $I$ is a cube, $F$ is bounded for both nonprincipal characters, since
their Kummer classes are represented by units.

For the principal character each ideal count is $\rho_K T+O(\sqrt T)$. Partial summation gives
$\sum_{\Nm m\le T}(\Nm m)^{-1}=\rho_K\log T+\gamma_K+O(T^{-1/2})$.
The same hyperbola formula gives $T(\rho_K^2\log
T+2\rho_K\gamma_K-\rho_K^2)+O(T^{3/4})$. The main term is exactly the residue
of $\zeta_K(w)^2 T^w/w$ at $w=1$.

In each summand the ideal coefficients $\beta(d)$ of the remaining Euler product satisfy
\[
 \sum_d|\beta(d)|(\Nm d)^{-3/4}
 \ll\prod_{\pp\mid3I}(1+O(Q^{-3/4}))\ll_\eps(\Nm I)^\eps .
\]
Here the linear terms cancel away from $3I$, and we remove the
omitted Hecke factors at the exceptional primes. Convolution with
$\beta$ gives the stated errors. We extend the main term to all $d$
using $y(1+|\log y|)\ll y^{3/4}$ for $y=T/\Nm d<1$, obtaining the
residue in \eqref{cnt1}. Removing the trivial character costs $O(1)$.
Partial summation gives the result for smooth weights.
\end{proof}

\subsection{The polar part of the triple series}
For $\Rea s_1,\Rea s_2$ large, the polynomial bound in
Section~\ref{sec:local} allows us to take the principal part at
$w=1$ termwise. For $j=v_\pp(H)$ put
\[
 U_j(x,y)=\sum_{\substack{i,l\ge0\\j+i+l\equiv0\ (3)}}x^iy^l,\qquad
 x=Q^{-s_1},\quad y=Q^{-s_2}.
\]
Replacing $\cD_{Hmn}$ in \eqref{raw} by the first term of
\eqref{proj} defines $\cB_H$. The unramified choice contributes
$U_j$, where $i,l$ are the valuations of $m,n$. A ramified choice
requires $i=l=j=0$, giving
\begin{equation}\label{Bdef}
 \cB_H(w;s_1,s_2)=\frac{\zeta_K(w)^2}{3}
 \prod_\pp(1-Q^{-w})^2
 \big[U_j(x,y)+\ind_{j=0}a_\pp(w)\big].
\end{equation}
At primes away from $H$ we have
\[
 U_0(x,y)=\frac{1+xy^2+x^2y}{(1-x^3)(1-y^3)}
         =1+O\big((|x|+|y|)^3\big)
\]
as $(x,y)\to(0,0)$. There is no $xy$ term and hence no pole from
$\zeta_K(s_1+s_2)$ at $s_1+s_2=1$. Away from $3H$ the linear terms
in $Q^{-w}$ also cancel. The product in \eqref{Bdef} after extraction
of $\zeta_K(w)^2$ therefore converges normally near $(1,\half,\half)$.
Since $U_j(x,x)=T_j(x)$,
\begin{equation}\label{pole}
 \cB_H(w;\half,\half)
 =\frac{F_H(w)}{(w-1)^2}=
 \frac{C_H}{(w-1)^2}+\frac{D_H}{w-1}+O_H(1).
\end{equation}
The residue in the Mellin integral is
\[
 \Res_{w=1}\big[X^w\ph(w)\cB_H(w;\half,\half)\big]
 =\left.\partial_w\!\left[X^w\ph(w)F_H(w)\right]\right|_{w=1}
 =\cJ_H(X;\Phi).
\]
For the sharp cutoff the derivative of $\ph(w)=1/w$ contributes
$-C_H X$. Only the conductor variable is differentiated.

We record the absolute convergence used below to remove weights
on the cube terms. The condition $Hr\in\cube$ is equivalent to $r=r_H b^3$, where
$v_\pp(r_H)=e_{v_\pp(H)}$. Since
$\tau(r_H b^3)\le\tau(r_H)\tau(b^3)$, we have for $0\le\delta<1/6$
\begin{equation}\label{sumcub}
 \sum_{Hr\in\cube}\tau(r)(\Nm r)^{-1/2+\delta}<\infty .
\end{equation}

\subsection{Application of both functional equations}
With the normalization at the center, the archimedean factor
and the weight in the approximate functional equation are
\begin{equation}\label{V}
 \ga(v)=3^{v/2}(2\pi)^{-v}\frac{\Gamma(\half+v)}{\Gamma(\half)},
 \qquad V(y)=\av1 e^{v^2}\ga(v)^2y^{-v}\frac{\dd v}{v}.
\end{equation}
For $s_i=\half+v_i$ and $\Rea w$ sufficiently large, we have
\begin{equation}\label{both}
 \ZZ(s_1,s_2,w)=
 \prod_{i=1}^2\frac{\ga(-v_i)}{\ga(v_i)}
 \sum_\chi\frac{\chi(H)\epsilon_\chi^2
 L(1-s_1,\bar\chi)L(1-s_2,\bar\chi)}
 {q_\chi^{w+v_1+v_2}} .
\end{equation}
For $\Rea s_1,\Rea s_2<0$ the expansion on the right gives the
coefficient $\epsilon_\chi^2\chi(H(mn)^2)$, retaining the root
number even for $H(mn)^2\in\cube$. For fixed $m,n$, \eqref{roots}
and partial summation give holomorphy of its conductor series for
$\Rea(w+v_1+v_2)>49/50$. The dependence on $m,n$ in \eqref{roots}
dictates the lengths in Section~\ref{sec:afe}. We use \eqref{pole}
only for $\cB_H$ and require no Laurent expansion of $\ZZ$ at the
center.

\section{Cubic Gauss sums with periodic twists}\label{sec:theta}

To prove Proposition~\ref{rootprop} we first estimate a single
Gauss sum polynomial with a periodic twist. For primary $a$ and
$\et(z)=e^{2\pi i(z+\bar z)}$ put
\[
 \GG(a)=\frac1{\sqrt{\Nm a}}\sum_{x\bmod a}\chi_a(x)\et(x/a).
\]
Write $\mu$ for the ideal M\"obius function and $\Theta(a)=a/|a|$.
In this normalization, Dunn and Radziwi{\l}{\l} \cite[(1.7)--(1.8)]{DR} give
$\GG(a)^3=\mu(a)\Theta(a)$ for every primary $a$. In particular,
\begin{equation}\label{twistmult}
 |\GG(a)|=\mu^2(a),\qquad
 \GG(ab)=\GG(a)\GG(b)\overline{\chi_b(a)} .
\end{equation}
For $(a,b)=1$ the Chinese remainder theorem gives the cross term
$\chi_b(a)\chi_a(b)=\bar\chi_b(a)$ by reciprocity. Otherwise both
sides vanish. Multiplication of the cubic identity by $\overline{\GG(a)}$ gives
\begin{equation}\label{squareG}
 \GG(a)^2=\mu(a)\Theta(a)\overline{\GG(a)} .
\end{equation}
We use the cubic theta function for additive twists of
$\Theta(a)\overline{\GG(a)}$, then insert $\mu$ by convolution.

\subsection{Additive twists from the cubic theta function}

Let $0<\Delta\le1/2$ and let $W$ be a smooth function supported in a
fixed compact subinterval of $(0,\infty)$, with
\[
 \|W\|_\infty+\|W'\|_1\ll1,\qquad
 \|W'\|_2\ll\Delta^{-1/2},\qquad
 \|W''\|_2\ll\Delta^{-3/2}.
\]
We put $K_\Delta=\Delta^{-1/2}\sqrt{\log(2/\Delta)}$. For interval
weights smoothed by rescaling a fixed smooth step function near the endpoints,
$W''\ll\Delta^{-2}$ with support of length $O(\Delta)$, hence
$\|W''\|_1\ll\Delta^{-1}$.

\begin{lem}\label{thetaest}
Let $Y_0\ge1$ and $\psi\colon\OO\to\bbC$ be periodic modulo a nonzero
ideal $\mathfrak m$, with $|\psi|\le1$. Then
\begin{equation}\label{periodic}
 \left|\sum_a\overline{\GG(a)}\Theta(a)\psi(a)W(\Nm a/Y_0)\right|
 \ll K_\Delta Y_0^{5/6}(\Nm\mathfrak m)^{1/2}.
\end{equation}
\end{lem}
\begin{proof}
Extend $\et(z)=\exp(2\pi i(z+\bar z))$ to $\bbC$. For twists
$\et(\beta a)$, $\beta\in\bbC$, we use
Patterson's Fourier expansion \cite{Pat} and the projection onto
$\lambda^{-3}cd^3$ in \cite[(5.7), (5.15)--(5.18) and Lemma~5.1]{DR}.
Consider
\begin{equation}\label{theta}
 \mathscr T(z,v)=
 \sum_{c,d}\overline{\GG(c)}\,|d|\,v
 K_{1/3}\!\left(4\pi|\lambda^{-3}cd^3|v\right)
 \et(\lambda^{-3}cd^3z),
 \qquad z\in\bbC,\quad v>0,
\end{equation}
where $K_{1/3}$ is the modified Bessel function and only squarefree
$c$ contribute. For the projection $G_{\mathcal S}=\overline{F_1}(w)_{\mathcal S}$
of \cite[Lemma~5.1]{DR} at $w=(z,v)$, the coefficient of
$\lambda^{-3}cd^3$ is $3^{5/2}\GG(c)|d|$ by \cite[(5.7)]{DR}.
Thus $\mathscr T(z,v)=3^{-5/2}\overline{G_{\mathcal S}(-z,v)}$.
We claim that
\begin{equation}\label{sup}
 \sup_{z\in\bbC}|\mathscr T(z,v)|\ll v^{-2/3}\qquad(0<v\le1).
\end{equation}
The projection expresses $G_{\mathcal S}$ as a fixed linear combination
of conjugates of the translates $F_j$ in \cite[(5.9)]{DR}. The action of
$\mathrm{SL}_2(\OO)$ permutes the $F_j$ up to factors of absolute value
one by \cite[(5.11)]{DR}. On a standard fundamental domain each $F_j$
is $O(1+(v')^{2/3})$ at height $v'$, since the nonconstant terms in
\cite[(5.15)]{DR} decay exponentially at the cusp. If the matrix taking
$(z,v)$ into this domain has bottom row $(c_0,d_0)$, then
\[
 v'=\frac{v}{|c_0z+d_0|^2+|c_0|^2v^2}\le v^{-1}.
\]
Indeed, $|d_0|=1$ if $c_0=0$, and otherwise $|c_0|\ge1$. This proves
\eqref{sup}.

Take $v=Y_0^{-1/2}$, $b=4\pi|\lambda|^{-3}$ and put
\[
 W_*(x)=\frac{(x/|x|)\,W(|x|^2)}{K_{1/3}(b|x|)}
\]
on the fixed supporting annulus, where the denominator is positive.
Extend $W_*$ by zero. With the self-dual measure for $\et(x\xi)$
we have $W_*(x)=\int_{\bbC}\widehat W_*(\xi)\et(x\xi)\dd\xi$ and
by Plancherel
\begin{equation}\label{FourierL1}
 \|\widehat W_*\|_1\ll
 \|W_*\|_2+\sqrt{\log(2/\Delta)}\,\|\nabla W_*\|_2+
 \Delta\|\nabla^2 W_*\|_2\ll K_\Delta .
\end{equation}
Indeed, on $|\xi|\le1$, $1<|\xi|\le\Delta^{-1}$ and
$|\xi|>\Delta^{-1}$, we use Cauchy--Schwarz with factors $1$,
$|\xi|^{-1}$ and $|\xi|^{-2}$, respectively, then the bounds on $W$.

Integrating \eqref{theta} at $z=\lambda^3(\beta+v\xi)$ against
$\widehat W_*(\xi)\dd\xi$ inserts $W_*(vcd^3)$ and cancels the
Bessel factor. Dividing by $v$ and using \eqref{sup} and
\eqref{FourierL1} gives, uniformly in $\beta$,
\begin{equation}\label{completed}
 \left|\sum_{c,d}\overline{\GG(c)}\,|d|\,\Theta(cd^3)
       \et(\beta cd^3) W\!\left(\frac{\Nm(cd^3)}{Y_0}\right)\right|
 \ll K_\Delta v^{-1-2/3}=K_\Delta Y_0^{5/6}.
\end{equation}

Write $\mathscr S(Y_0,\beta)$ for the sum inside the absolute value in
\eqref{completed}. M\"obius inversion in the cube factor gives
\[
 \sum_a\overline{\GG(a)}\Theta(a)\et(\beta a)W(\Nm a/Y_0)
 =\sum_e\mu(e)|e|\Theta(e^3)
   \mathscr S\!\left(Y_0/(\Nm e)^3,\beta e^3\right).
\]
Indeed, grouping by $ed=f$ leaves only $f=1$ since
$\sum_{e\mid f}\mu(e)=\ind_{f=1}$. Estimate \eqref{completed} extends
to scales below one, since the support of $W$ then bounds the scale
away from zero for nonempty sums with $O(1)$ terms. The last sum is
$\ll K_\Delta Y_0^{5/6}\sum_e(\Nm e)^{-2}\ll K_\Delta Y_0^{5/6}$.
Expanding $\psi$ in additive characters $\et(\beta a)$ of
$\OO/\mathfrak m$ gives \eqref{periodic}, since Parseval and
Cauchy--Schwarz bound the $\ell^1$ norm of the normalized Fourier
coefficients by $(\Nm\mathfrak m)^{1/2}$.
\end{proof}

\subsection{Inserting the M\"obius factor}

\begin{lem}\label{oneG}
Suppose that $\psi$ is completely multiplicative on primary elements,
periodic modulo $\mathfrak m$, and bounded in absolute value by one.
It may vanish at some primes. For $Z\ge2$ we have
\begin{equation}\label{singlebound}
 \sum_{\Nm a\le Z}\psi(a)\GG(a)^2
 \ll_\eps Z^{24/25+\eps}(\Nm\mathfrak m)^{1/2}.
\end{equation}
The same bound holds with $\GG(a)^2$ replaced by $\overline{\GG(a)^2}$.
\end{lem}

\begin{proof}
On a dyadic interval of scale $Y_0$ we smooth both endpoints over
a relative width $\Delta=Y_0^{-1/25}$. The boundary annuli contribute
$O(\Delta Y_0+\sqrt{Y_0})$ by the lattice count. We take $Y_0$
sufficiently large, treating bounded scales trivially. Put
$U=Y_0^{2/25}$, $\mu_{\le U}(a)=\mu(a)\ind_{\Nm a\le U}$ and
$\mu_{>U}=\mu-\mu_{\le U}$. On ideals prime to $3$,
\begin{equation}\label{muidentity}
 \mu=2\mu_{\le U}-\mu_{\le U}*\mu_{\le U}*\mathbf1+
               \mu_{>U}*\mu_{>U}*\mathbf1 .
\end{equation}
Indeed, expand the last convolution and use $\mu*\mathbf1=\ind_{(1)}$.
On inserting \eqref{muidentity} into \eqref{squareG}, the first term
vanishes on the support for $Y_0$ large.

\smallskip
\noindent\emph{Type I sums.}
Combining the two short variables in the second convolution, we
write $a=ru$ with $\Nm r\le U^2$ and coefficient bounded by $\tau(r)$.
By \eqref{twistmult} and reciprocity,
\[
 \overline{\GG(ru)}\Theta(ru)\psi(ru)
 =\overline{\GG(r)}\Theta(r)\psi(r)\,
  \overline{\GG(u)}\Theta(u)\psi(u)\chi_r(u).
\]
The twist in $u$ has period $\mathfrak m\cdot(r)$ and length
$Y_0/\Nm r$. Lemma~\ref{thetaest} gives for the Type I sum
\begin{align}
 &\ll K_\Delta Y_0^{5/6}(\Nm\mathfrak m)^{1/2}
       \sum_{\Nm r\le U^2}\tau(r)(\Nm r)^{-1/3}\notag\\
 &\ll_\eps (\Nm\mathfrak m)^{1/2}
       Y_0^{5/6+\eps}\Delta^{-1/2}U^{4/3}
 \ll_\eps(\Nm\mathfrak m)^{1/2}Y_0^{24/25+\eps}.\label{TypeI}
\end{align}

\smallskip
\noindent\emph{Type II sums.}
In $\mu_{>U}*(\mu_{>U}*\mathbf1)$ write $a=rs$ with
$\Nm r\asymp M$, $\Nm s\asymp N$, so $MN\asymp Y_0$ and
$M,N\gg U$. By complete multiplicativity and \eqref{twistmult}
the only coupling is $\chi_r(s)$. Both sequences are divisor
bounded and supported on squarefree elements by the Gauss sums.

Mellin inversion on $\Rea z=0$ separates $W(\Nm(rs)/Y_0)$.
One and two integrations by parts give
$\widehat W(it)\ll\min(1,|t|^{-1},\Delta^{-1}|t|^{-2})$, hence
$\int_\R|\widehat W(it)|\dd t\ll\log(2/\Delta)$. The two
$\ell^2$ norms are $\ll_\eps M^{1/2+\eps}$ and $\ll_\eps N^{1/2+\eps}$ uniformly
in $t$. Cauchy--Schwarz and Heath-Brown's cubic large sieve
\cite[Theorem~2]{HB} give the bound
\begin{equation}\label{TypeII}
 \ll_\eps Y_0^\eps\sqrt{MN}\,
       \big(M+N+(MN)^{2/3}\big)^{1/2}
 \ll_\eps Y_0^{1+\eps}U^{-1/2}.
\end{equation}
Here $M+N\ll Y_0/U$ and $U\le Y_0^{1/3}$. This gives the exponent
$24/25$ as in \eqref{TypeI} and the smoothing error. Summing
dyadically proves \eqref{singlebound}. Conjugating the estimate for
$\bar\psi$ proves the last assertion.
\end{proof}

\section{A mean value estimate for the squares of root numbers}\label{sec:root}

\subsection{Factorization of the root number}

Write $\chi=\chi_{A,B,\theta}$ as in Section~\ref{sec:local} and put
$e=e(\theta)$. Then $\ff_\chi=(\lambda^e AB)$ and
$q_\chi=3^e\Nm(AB)$.

Since $(\lambda)$ is the different, the primitive Gauss sum formula gives
\[
 \epsilon_\chi=q_\chi^{-1/2}
 \sum_{x\bmod \lambda^e AB}\chi((x))\et\!\left(\frac{x}{\lambda^{e+1}AB}\right).
\]
By the Chinese remainder theorem we may write
$x=\lambda^{e+1}B x_1+\lambda^{e+1}A x_2+AB x_3$,
with $x_1,x_2,x_3$ running modulo $A,B,\lambda^e$, respectively.
The two cross terms have product
$\chi_A(B)\overline{\chi_B(A)}=1$ by cubic reciprocity.
Since $\chi_B(-1)=1$, the sum modulo $B$ gives the conjugate Gauss sum.
Thus
\begin{equation}\label{rootfac}
 \epsilon_\chi=\kappa_\theta\,\theta(AB)
 \chi_A(\lambda^{e+1})\overline{\chi_B(\lambda^{e+1})}
 \GG(A)\overline{\GG(B)},
\end{equation}
where $\kappa_\theta=1$ if $e=0$ and
\[
 \kappa_\theta=3^{-e/2}\sum_{x\bmod\lambda^e}
       \theta(x)\et(x/\lambda^{e+1})
 \qquad(e>0).
\]
In the latter sum we extend $\theta$ by zero on nonunits.
Primitivity gives $|\kappa_\theta|=1$.

Write $I=(\lambda^h i)$ with $i$ primary. If $e,h>0$ then $\chi(I)=0$.
Otherwise $\chi_A(i)=\chi_i(A)$ and $\chi_B(i)=\chi_i(B)$ depend
only on $A,B\bmod\rad(i)$, including their zeros. The symbols at
$\omega,\lambda$ are multiplicative in $A,B$ and depend only on
their classes modulo $9$ by \cite[(1.5)]{DR}. We impose the unit
condition by inserting $(1+u+u^2)/3$ with
$u=\chi_A(\omega)\bar\chi_B(\omega)\theta(\omega)$.
Squaring \eqref{rootfac} and multiplying by $\chi(I)$ now expresses
\eqref{roots} as a bounded linear combination of sums
\begin{equation}\label{AB}
 \sum_{\substack{\Nm(AB)\le Z\\(A,B)=1}}
 \psi_1(A)\psi_2(B)\GG(A)^2\overline{\GG(B)^2},
 \qquad Z=T/3^e,\qquad
 \Nm\mathfrak m_i\ll\Nm\rad I ,
\end{equation}
up to $O(1)$ for the trivial character. Each $\psi_i$ is completely
multiplicative on primary elements, periodic modulo $\mathfrak m_i$
and bounded by one. Since $e\le4$, only the symbols at $i$ require
primes away from $3$. The Gauss sums impose squarefreeness on $A,B$
separately.

\subsection{A hyperbola decomposition}

\begin{proof}[Proof of Proposition~\ref{rootprop}]
For $\Nm A\ge\Nm B$ in \eqref{AB}, fix $B$ with $\Nm B\le\sqrt Z$
and impose $(A,B)=1$ by M\"obius inversion. Writing $A=da$, $d\mid B$,
we have $\GG(da)^2=\GG(d)^2\GG(a)^2\chi_d(a)$ by \eqref{twistmult}
and reciprocity. Thus the twist in $a$ has period of norm at most
$\Nm\mathfrak m_1\Nm d$. With $\sigma=24/25$, Lemma~\ref{oneG} at
the endpoints $\Nm B/\Nm d$ and $Z/(\Nm B\Nm d)$, using the trivial
bound for bounded endpoints, gives an inner sum
\[
 \ll_\eps(\Nm\rad I)^{1/2}
 \left(\frac Z{\Nm B}\right)^{\sigma+\eps}
 \sum_{d\mid B}(\Nm d)^{1/2-\sigma}
 \ll_\eps(\Nm\rad I)^{1/2}
 \left(\frac Z{\Nm B}\right)^\sigma Z^{2\eps}.
\]
Since $\sum_{\Nm B\le\sqrt Z}(\Nm B)^{-\sigma}\ll Z^{(1-\sigma)/2}$,
we obtain the exponent $(1+\sigma)/2=49/50$ up to $2\eps$.
Interchanging $A,B$ and using the conjugate bound treats $\Nm A<\Nm B$.
Summing over the local choices and shrinking $\eps$ proves \eqref{roots}.
\end{proof}

\begin{cor}[The dual cube terms]\label{dualcube}
Uniformly for $Y>0$, we have
\[
 \sum_{\chi}\epsilon_\chi^2\Phi(q_\chi/X)
 \sum_{Hr^2\in\cube}\frac{\tau(r)\chi(Hr^2)}{\sqrt{\Nm r}}\,
 V\!\left(\frac{Y\Nm r}{q_\chi^2}\right)
 \ll_{H,\Phi,\eps} X^{49/50+\eps}.
\]
\end{cor}
\begin{proof}
When $Hr^2\in\cube$, the value of $\chi(Hr^2)$ is the indicator of
$(\ff_\chi,Hr)=1$. We impose this condition at $\la$ in the local sum and write $J$
for the part of $Hr$ prime to $3$. In the range $\Nm A\ge\Nm B$
of \eqref{AB}, we require $(B,J)=1$ and impose $(A,BJ)=1$ by
M\"obius inversion. The periodic factors before inversion now have
bounded moduli. The divisor sum in the preceding proof becomes
\[
 \sum_{d\mid\rad(BJ)}(\Nm d)^{1/2-\sigma}
 \ll_\eps (\Nm B\Nm J)^\eps.
\]
The other region is identical after interchanging the variables. Hence
in \eqref{roots} with $I=Hr^2$ we may replace $(\Nm\rad I)^{1/2}$ by
$(\Nm(Hr))^\eps$.

Moving the line in \eqref{V} to $-1/4$ or $1$ gives $V\ll1$ and
$yV'(y)\ll\min(y^{1/4},y^{-1})$. Thus $q\mapsto V(Y\Nm r/q^2)$
has uniformly bounded total variation. Partial summation gives the
same estimate with weight $\Phi(q_\chi/X)V(Y\Nm r/q_\chi^2)$
and $T$ replaced by $X$.
Finally, $Hr^2\in\cube$ is equivalent to $r=r_0 b^3$, where
$v_\pp(r_0)$ is the least nonnegative residue of $v_\pp(H)$ modulo
three. Thus $\sum_{Hr^2\in\cube}\tau(r)(\Nm r)^{-1/2+\eps}$ converges
for sufficiently small $\eps$, as required.
\end{proof}

\section{Mean squares of cubic character sums in two variables}\label{sec:atom}

We now turn to the sums over $Hr\notin\cube$. In
Section~\ref{sec:short} we shall need a mean square both over the
Kummer characters in \eqref{projexact} and over the original family
$\cX$. The two estimates below keep the lengths of the conductor
factors separate.

For sums longer than the square root of the conductor, we follow
\cite{fusion} in applying two functional equations, extracting three
reciprocal Euler products and inserting a common prime. Keeping the
modulus ranges separate lets us take a supremum over lengths for one
fixed weight. In the long sums from the reciprocal factors we pair
each divisor with the summation variable in the opposite copy.

Recall that $a\sim M$ means $M\le |a|_K<2M$, where
$|a|_K=\Nm a$. For $L>0$ and $w\in C_c^\infty(0,\infty)$, let
\[
    P_\xi(L;w)=\sum_n\frac{\xi(n)}{\sqrt{|n|_K}}w(|n|_K/L)
\]
where $n$ runs over primary elements. Implied constants depend on a
fixed seminorm of $w$. For primary $a,b$ set
$\xi_{a,b}=\theta\chi_a\bar\chi_b$, retaining the zeros at primes
dividing $ab$. Here $\theta$ is a character of the primary classes
modulo $9$, identified with $(1+3\OO)/(1+9\OO)$ at $\la$. We evaluate
it on ideals prime to $3$ via primary generators. A superscript
$\circ$ restricts sums to $ab^2\notin\cube$, ensuring nontrivial
ramification away from $3$.

\begin{thm}\label{ordinaryinput}
Let $M,J\ge1$, $Q=MJ$ and $L>0$. With $a\sim M$, $b\sim J$,
we have
\begin{align}
 \sum_{a,b}^{\circ}|P_{\xi_{a,b}}(L;w)|^2&\ll Q,
                                      \label{atominP}\\
 \sum_{a,b}\left|\frac1{\sqrt L}\sum_{n\sim L}
           \beta_n\chi_n(a)\bar\chi_n(b)\right|^2
      &\ll Q+\sqrt Q L,\qquad |\beta_n|\le1 .\label{rectin}
\end{align}
In \eqref{rectin} we can also replace $\bar\chi_n(b)$ by $\chi_n(b)$.
By reciprocity and a change of the weight, \eqref{atominP} is
equivalent to the estimate
\begin{equation}\label{atomin}
 \sum_{\substack{u\sim U,v\sim V\\uv^2\notin\cube}}
     |K_{u,v}(L)|^2\ll UV L,\qquad
 K_{u,v}(L)=\sum_n\theta(n)\chi_n(u)\bar\chi_n(v)w(|n|_K/L).
\end{equation}
There are no squarefree restrictions in these estimates.
\end{thm}

\subsection{Reduction to a fixed weight}

For a primitive nonprincipal $\xi$ of conductor norm $F$, Mellin
inversion and the functional equation give, over all integral ideals,
\begin{equation}\label{rawFE}
 \begin{aligned}
  \sum_{a}\xi(a)W(\Nm a/M)
  &=\epsilon_\xi\frac M{\sqrt{c_KF}}
            \sum_e\bar\xi(e)\widetilde W(\Nm e\,M/(c_KF)),\\
  \widetilde W(y)&=\av2\widehat W(1-s)
              \frac{\Gamma(s)}{\Gamma(1-s)}y^{-s}\dd s,
               \qquad c_K=3/(2\pi)^2 .
 \end{aligned}
\end{equation}
The completion factor is $(c_KF)^{s/2}\Gamma(s)$. Shifting to
$\Rea s=-1/2$ across the pole at zero shows that $\widetilde W$ and
its logarithmic derivatives are bounded there. Shifting right gives
rapid decay at infinity. Both bounds persist under differentiation
in smooth parameters with the corresponding seminorms of $W$.

With inverse square root normalization the dual weight on
$\Nm e\asymp YF/M$ thus has seminorms $O_j(\sqrt Y(1+Y)^{-j})$.
For primary sums, deleting the Euler factor at $\la$ first gives
two full ideal sums of lengths $M,M/3$. Writing $e=\la^h e'$ with
$(e',3)=1$ on the dual side costs $3^{-h/2}$, summable in $h$ as
are the weight bounds over dyadic $Y$.

We fix a nonnegative smooth weight $w_*$ such that
$w_*(t)/\sqrt t\ge1$ on $[1,2]$. For $0<\epsilon\le1$ put $V_\epsilon(Q)=1+\epsilon Q$ and
\[
 \mathcal K_\epsilon=1+\sup_{M,J,L}
   \frac{1}{Q V_\epsilon(Q)}\sum_{a,b}^{\circ}
                   |P_{\chi_a\bar\chi_b}(L;w_*)|^2 .
\]
The supremum uses $M,J\ge1$, $L>0$, fixed $w_*$ and trivial $\theta$.
Fixed dilations require only boundedly many such intervals. On the
classes $1\bmod 3$ modulo $3ab$ the character is nontrivial, so
Lemma~\ref{counting} and partial summation give
$|P_{\chi_a\bar\chi_b}(L;w_*)|\ll\sqrt Q$ uniformly in $L$.
The quotient is $O(Q/V_\epsilon(Q))$, hence $\mathcal K_\epsilon<\infty$.

We first prove \eqref{rectin} with the right-hand side replaced by
\begin{equation}\label{recttemp}
                   O(Q+\mathcal K_\epsilon\sqrt Q L V_\epsilon(L^2)).
\end{equation}
Majorize both intervals by $w_*(t)/\sqrt t$ and expand the square.
Pairs $m,n\sim L$ with $mn^2\in\cube$ share a cubefree part $d$.
There are $\ll\sum_{|d|_K\le 2L}(L/|d|_K)^{2/3}\ll L$ such pairs,
contributing $O(Q)$. Otherwise reciprocity gives sums of lengths
$M,J$ with weight $w_*$. Cauchy--Schwarz in $m,n$ and the definition
of $\mathcal K_\epsilon$ bound their contribution by
\[
 \ll \frac{\sqrt{MJ}}L\,\mathcal K_\epsilon L^2 V_\epsilon(L^2).
\]
This proves \eqref{recttemp} for either sign in each variable,
uniformly in $\epsilon$.

For $R\ge1$ and $C\ge0$ put
\[
   \tau_R(v)=\sum_{\substack{d\mid v\\|d|_K\le R}}1,\qquad
   \mathcal W_C(v)=\prod_{\pp\mid v}(1+C(\Nm\pp)^{-3/4}).
\]
We will need the bound
\begin{align}
 \sum_{a,b}^{\circ}
   \mathcal W_C(ab)\tau_R(a)\tau_R(b)
     |P_{\xi_{a,b}}(L;w)|^2
        \ll_C \mathcal K_\epsilon Q V_\epsilon(Q)R .
 \label{weighttemp}
\end{align}
Writing $w(a,b)=\prod_{\pp^h\Vert ab,\,h\ge2}\pp^h$ for the squarefull
part of $ab$, we prove \eqref{weighttemp} even with the weight
$\tau(w(a,b))^C$ and a saving $Z^{-\delta}$ on $\Nm w(a,b)\ge Z$
for some fixed $\delta>0$.

We first suppose that $ab$ is squarefree. For $L\le\sqrt Q$ we
claim that the left-hand side of \eqref{weighttemp} is
\begin{equation}\label{primtemp}
       \ll_C Q\log^2(3R)
          +\mathcal K_\epsilon Q V_\epsilon(Q)R\,L/\sqrt Q.
\end{equation}
Expand $\tau_R(a)\tau_R(b)$ over $h\mid a,k\mid b$ of norm at most $R$ and
majorize $\mathcal W_C(ab)$ by $\mathcal W_C(a)\mathcal W_C(b)$.
Expanding these products imposes divisibilities $d\mid a,e\mid b$.
Write $a=da',b=eb'$, absorb the factors from $d,e$ in the bounded
coefficients and drop the squarefree and noncube restrictions by positivity. Applying
\eqref{recttemp} to $a',b'$ leaves, in each variable for $\sigma=1,1/2$,
\[
 \sum_{|h|_K\le R}\sum_{v\ {\rm sf}}
       \frac{C^{\omega(v)}}{|v|_K^{3/4}|[h,v]|_K^\sigma}
   \ll_C \sum_{|h|_K\le R}
          \frac{\prod_{\pp\mid h}(1+C(\Nm\pp)^{-3/4})}{|h|_K^\sigma}
\]
since the Euler factors away from $h$ converge absolutely. Expanding
the finite product gives $O_C(\log(3R))$ and $O_C(\sqrt R)$,
respectively, proving \eqref{primtemp}. For arbitrary $y=L/\sqrt Q$
we may replace $L/\sqrt Q$ there by $y(1+y^2)$, since
$V_\epsilon(L^2)\le(1+y^2)V_\epsilon(Q)$.

For $L>\sqrt Q$ we obtain \eqref{primtemp} with $\sqrt Q/L$ in place
of $L/\sqrt Q$. Restore the factor at $\la$ and apply \eqref{rawFE}.
As $ab$ is squarefree, $F\asymp Q$. Fixing the finitely many data
at $\la$, we separate $F/Q$ on a compact interval by Fourier
inversion. The dual weights at lengths $\asymp 2^jQ/L$ have seminorms
decaying geometrically for $j<0$ and rapidly for $j>0$, with a further
factor $3^{-i/2}$ for $\la^i$. Applying the estimate for arbitrary $y$
and summing by Minkowski gives the claim since $\sqrt Q/L\le1$.
The same separation permits multiplication of the length by a fixed
positive smooth function of $|a|_K/M,|b|_K/J$.

In general write $w(a,b)=fg^2$, where $g$ is the product of primes
with exponent pair $(2,0)$ or $(0,2)$. Thus $f$ contains the full
powers of total exponent at least three and the squares from $(1,1)$.
Fix $f$ and its allocation between $a,b$, and let $k_f$ be the part
of $\rad f$ still ramified. Deleting Euler factors at unramified
primes of $f$ by inclusion and exclusion costs at most $\tau(f)$
sums, hence $\tau(f)^2$ in the mean square. For $|g|_K\asymp G$
the primitive tame conductor has norm
$Q_0\asymp Q |k_f|_K/(|f|_K G)$. Its coprime factors $a_0,b_0$
lie in $O(1+\log(2G))$ dyadic rectangles. Indeed, $f$ shifts
$\log(|a|_K/|b|_K)$ by a fixed amount, while each prime of $g$
switches sides and drops from exponent two to one, changing the
logarithm by at most $3\log|g|_K$ in total.

For a fixed primitive pair $a_0,b_0$ the remaining
choices are determined by $g\mid a_0b_0$.
We have $\tau_R(a)\le\tau_R(a_0)\tau(fg^2)$, and
the same bound for the other component. For every
fixed $C'$,
\[
       \sum_{\substack{g\mid a_0b_0\\ |g|_K\asymp G}}
                   \tau(g^2)^{C'}
        \le (2G)^{3/4}\mathcal W_{3^{C'}}(a_0b_0).
\]
Thus \eqref{primtemp} and its reflected version, with
a larger fixed weight, give at fixed $f,G$ a bound
\begin{equation}\label{tempg}
  \ll \mathcal K_\epsilon Q V_\epsilon(Q) R\,
       \tau(f)^{C''}\frac{|k_f|_K}{|f|_K}
                   G^{-1/4}(1+\log(2G)).
\end{equation}
Here we have included all possible allocations by increasing $C''$
and taking the largest $|k_f|_K$ for fixed $f$. The quotient locally
is $(\Nm\pp)^{-2}$ for exponent two, and is at most
$(\Nm\pp)^{1-h}$ for exponent $h\ge3$. Hence the sum
over $f$ and dyadic $G$ converges with an extra factor
$(|f|_K G^2)^\delta$ for sufficiently small fixed
$\delta>0$. This proves \eqref{weighttemp} including
its tail assertion.

\subsection{A mixed moment with a squarefree restriction}

The two functional equations require a squarefree product. For
$U,V>0$ and a fixed ideal $b_0$ put
\begin{align*}
  \mathcal P_{U,V}(\xi)=\frac1{\sqrt{UV}}
       \sum_{(mn,b_0)=1}\mu^2(mn)\xi(m)\bar\xi(n)
                 W(|m|_K/U,|n|_K/V).
\end{align*}
For $\mathcal R=2+(U+V)/\sqrt Q$ we claim
\begin{equation}\label{tempdouble}
    \sum_{a,b}^{\circ}|\mathcal P_{U,V}(\xi_{a,b})|
      \ll \tau(b_0)^C\,\mathcal K_\epsilon Q V_\epsilon(Q)
                                  \log^C(3\mathcal R).
\end{equation}
We also allow the supremum over $W$ inside the sum, provided the
weights have common compact support and bounded derivatives up to
a sufficiently large fixed order.

At $\pp\nmid 3b_0$ we extract from $1+X+Y$ the factor
\[
  (1+X)(1+Y)(1-XY)
   =\frac{(1-X^2)(1-Y^2)(1-XY)}{(1-X)(1-Y)} .
\]
Here $X=\xi(\pp)(\Nm\pp)^{-s_1}$ and
$Y=\bar\xi(\pp)(\Nm\pp)^{-s_2}$. The quotient is one up to terms
of degree at least three, so its coefficients have a summable
absolute majorant at $\Rea s_1=\Rea s_2=\half$, uniform in $a,b$.
At primes of $b_0$ away from $3$ the reciprocal extracted factors
cost $O(\tau(b_0)^C)$ since the norms are at least four. Convolution
only decreases $U,V$, so it suffices to treat the extracted product.

Fourier inversion in the logarithms of the normalized variables
separates $W$ into fixed smooth cutoffs times imaginary powers.
Their seminorms grow polynomially in the frequencies, absorbed by
the uniform decay from the assumed derivative bounds. This reduction
also holds for the supremum inside the sum.

We first treat $(1-X^2)/(1-X)$ and $(1-Y^2)/(1-Y)$. Since
$\xi^2=\bar\xi$, the two corresponding polynomials have the form
\[
       B_\xi(L)=\sum_l\frac{\mu(l)\bar\xi(l)}{|l|_K}
                     P_\xi(L/|l|_K^2;w)
\]
and $B_{\bar\xi}(L)$, with the normalizing square root absorbed in
$w$. We claim the following bound for $B_\xi$ and for $L\partial_L B_\xi$,
\begin{equation}\label{tempB}
     \sum_{a,b}^{\circ}\mathcal W_C(ab)|B_{\xi_{a,b}}(L)|^2
      \ll_C \mathcal K_\epsilon Q V_\epsilon(Q)
                     \log^2(3+L/\sqrt Q).
\end{equation}

For the block $l\sim R$ we first omit $\mathcal W_C(ab)$ and
enlarge the mean square to all $a,b$. Majorize the outer intervals
as before and expand. Pairing the reciprocal indices $l,l'$ with
the opposite polynomial indices $m,n$ gives $\xi(u)\bar\xi(v)$,
where $u=l'n$, $v=lm$. Both norms are $\asymp D=L/R$ and the
coefficients are $O(1/L)=O(1/(DR))$. The multiplicities are at most
$\tau_{2R}(u)\tau_{2R}(v)$ and sum over $uv^2\in\cube$ to
$O(D\log^C(3R))$. To see this, we write $u=d u_1^3,v=d v_1^3$
with $d$ cubefree and $|u_1|_K,|v_1|_K\asymp H_1$. We use
$\tau_{2R}(d u_1^3)\le\tau_{2R}(d)\tau(u_1^3)$ and the bound
\[
       \sum_{|d|_K\le D_0}\tau_{2R}(d)^2
                    \ll D_0\log^C(3R).
\]
Indeed, summing first over $d$ gives the upper bound
$O(D_0\sum_{|h|_K,|k|_K\le2R}|[h,k]|_K^{-1})$, which suffices
on separating $(h,k)$. The sum of $\tau(u_1^3)\tau(v_1^3)$ is
$O(H_1^2\log^C(3H_1))$. Since $D_0\ll D/H_1^3$, the sum over
dyadic $H_1$ converges. Thus the cube pairs contribute
$O(Q\log^C(3R)/R)$.

For $uv^2\notin\cube$, Cauchy--Schwarz with these multiplicities
and \eqref{weighttemp} with cutoff $2R$ for the two polynomials
of lengths $M,J$ over $u,v$ give
\[
   \ll \frac{\mathcal K_\epsilon D^2V_\epsilon(D^2)R\sqrt Q}{DR}
       \ll \frac{\mathcal K_\epsilon Q V_\epsilon(Q)}R
                              (1+L/\sqrt Q)^3 .
\]
Here the fixed twist $\theta(u)\bar\theta(v)$ is independent of
$a,b$, and the two sums over $a,b$ are estimated separately.
The last inequality follows from $D=L/R$ and
$V_\epsilon(D^2)\le(1+D^2/Q)V_\epsilon(Q)$.

To restore $\mathcal W_C(ab)$ split its divisor expansion at
$R^\nu$ for small fixed $\nu>0$. By the divisor bound the initial
part is $O_C(R^{2\nu})$ pointwise. The rest is at most
\[
       R^{-\nu/8}\prod_{\pp\mid ab}(1+C(\Nm\pp)^{-5/8}).
\]
For this tail use Minkowski in $l\sim R$ and \eqref{weighttemp}
with divisor cutoff one and exponent $5/8$ replacing $3/4$.
Indeed any exponent in $(1/2,1)$ gives convergent Euler products,
keeping $3/4$ in the count of $g$. Since
$\sum_{l\sim R}|l|_K^{-1}\ll1$, the weighted mean square of the
block over nonprincipal pairs is
$O_C(\mathcal K_\epsilon Q V_\epsilon(Q)(1+L/\sqrt Q)^3 R^{-c})$
for some $c>0$. For $R\le(3+L/\sqrt Q)^{4/c}$ apply
\eqref{weighttemp} with cutoff one and the triangle inequality over
$O(\log(3+L/\sqrt Q))$ blocks. The larger blocks give a convergent
geometric sum of norms, proving \eqref{tempB}. Differentiating
$P_\xi$ only changes the smooth weight.

The factor $1-XY$ produces a common divisor $c$ with
coefficient $\mu(c)\ind_{(c,ab)=1}/|c|_K$ and replaces
the two lengths by $U/|c|_K,V/|c|_K$. To sum over $c$ we use
the identity
\[
       \mu(c)\ind_{(c,ab)=1}
             =\sum_{\substack{re=c\\\rad r\mid ab}}\mu(e).
\]
For fixed $r$ we sum over $e$ by partial summation, using
the classical fixed-field estimate
$\sum_{|e|_K>Y}\mu(e)/|e|_K\ll\exp(-c\sqrt{\log Y})$
for $Y\ge2$, obtained from the zero-free region for
$\zeta_K$ with the factor at $\la$ deleted.
On each dyadic interval in $e$, we estimate the endpoint terms
and the logarithmic derivative of the product of the two $B$ sums
by Cauchy--Schwarz and \eqref{tempB}.

For $r\sim R_1$ the two logarithmic lengths vary together on a
bounded interval. Bound the supremum of the product by its absolute
value at one endpoint plus the integral of its absolute derivative.
The resulting weight satisfies
\[
    \sum_{\substack{r\sim R_1\\\rad r\mid ab}}\frac1{|r|_K}
           \ll R_1^{-1/4}\mathcal W_{C_0}(ab)
\]
by geometric summation at each prime. For differentiated products
we use one more derivative. Both dyadic sums therefore converge with
the stated powers of $\log(3\mathcal R)$, proving \eqref{tempdouble}.

\subsection{Proof of the mean square estimate}

\begin{proof}[Proof of Theorem~\ref{ordinaryinput}]
Write $\mathcal K_\epsilon^*$ for the supremum defining
$\mathcal K_\epsilon$ restricted to squarefree $ab$.
We first show that
\begin{equation}\label{reduceK}
                  \mathcal K_\epsilon\ll 1+\mathcal K_\epsilon^* .
\end{equation}
By the tail of \eqref{weighttemp} with $R=1$, a fixed large $Z$
makes the contribution of $\Nm w(a,b)>Z$ at most
$\mathcal K_\epsilon/2$ after normalization. Each remaining
allocation of $w(a,b)$ places the primitive pair in a fixed dilation
of the rectangle, with bounded multiplicity. Reducing exponents
modulo $3$ preserves the symbols on primary arguments prime to $ab$
and introduces no new character at $\la$. Removing the extra Euler
factors gives finitely many lengths with the same weight $w_*$,
proving \eqref{reduceK}.

For squarefree $ab$ and $L\notin[\sqrt Q/H_0,H_0\sqrt Q]$,
\eqref{primtemp} and its reflected bound give a normalized mean
square $O(1+\mathcal K_\epsilon/H_0)$. Fix $H_0$ large in terms of
\eqref{reduceK}. In the central range average over the
$N_P\gg P/\log(2P)$ primary primes $P\le |p|_K\le2P$, choosing
$P$ after $H_0$. Multiplying $a,b$ by $p$ deletes only the terms
at multiples of $p$, namely
\[
       \frac{\chi_a(p)\bar\chi_b(p)}{\sqrt{|p|_K}}\,
               P_{\chi_a\bar\chi_b}(L/|p|_K;w_*).
\]
This costs at most $\mathcal K_\epsilon/P$ per prime in the
normalized mean square. Since $(a,b)=1$, we recover $p=(pa,pb)$.
By injectivity we may drop the common prime condition, majorize
the enlarged intervals of lengths $MP,JP$ by fixed smooth weights
and divide by $N_P$.

Putting $X=Q P^2$, we claim that the enlarged sum is
\begin{equation}\label{ampordinary}
    \ll_{H_0} X+L\sqrt X+
            \mathcal K_\epsilon L^2 V_\epsilon(Q)
                                  \log^C(3P).
\end{equation}
Expand the square. Pairs $mn^2\in\cube$ contribute $O(X)$ as in
\eqref{recttemp}. Otherwise write $m=s_1u,n=s_2v$ with
$s_1s_2=w(m,n)$ and $uv$ squarefree and coprime to $s_1s_2$.
Let $W_0=|s_1s_2|_K$, and let $k$ collect primes of $s_1s_2$ with
exponent difference nonzero modulo three. Put $K_0=|k|_K$. The two
outer primitive characters are conjugates of conductor norm
$F=c_0 K_0 |uv|_K$ with finitely many choices of $c_0$ at three.
Their omitted Euler primes divide $3s_1s_2$ and lie outside the
conductor. Use inclusion and exclusion with divisors $r_1,r_2$,
temporarily suppressing bounded factors at $3$, and put
\[
     R_i=\Nm r_i,\quad r=(r_1,r_2),\quad
     R=\Nm r,\quad F_0=K_0 L^2/W_0 .
\]
Thus $F\asymp F_0$ and $r_1r_2$ is prime to $k$.

Applying \eqref{rawFE} in both variables cancels the conjugate
root numbers. Up to smooth functions of normalized variables, the
prefactor and the dual lengths for $e_1,e_2$ are
\[
       \frac{X}{L R_1R_2 F_0},\qquad
       E_1=\frac{F_0 R_1}{M P},\qquad
       E_2=\frac{F_0 R_2}{J P}.
\]
The factor $1/L$ comes from the two original polynomial
weights. Write $Y_i$ for the dyadic length of $\Nm e_i/E_i$
and $h_i$ for the exponent of $\la$ in $e_i$.
By \eqref{rawFE} the seminorms of the transformed weights are
$O_j((1+Y_1)^{-j}(1+Y_2)^{-j})$. Their dependence on $u,v$ is
through the ratios $|u|_K/U,|v|_K/V$, where
$U=L/|s_1|_K$ and $V=L/|s_2|_K$. Writing $e_i'$ for the primary
part of $e_i$, we obtain the two arguments
\begin{equation}\label{newouter}
               a'=(r_1/r)e_2',\qquad b'=(r_2/r)e_1',
\end{equation}
retaining only the primary parts of the extracted divisors. Indeed,
for the first primitive character $\xi$ the factor is
$\xi(r_1e_2)\bar\xi(r_2e_1)$. The common part $r$ cancels by
$(uv,s_1s_2)=1$ and $(r,k)=1$. Reciprocity away from $3$ gives
$\chi_{a'}\bar\chi_{b'}$ in $u$ and its conjugate in $v$.

For fixed $s_1,s_2$ the radicand $s_1s_2^2uv^2$ determines the
local character, conductor and unramified value at $\la$ via
$uv^2\bmod 9$ alone by Section~\ref{sec:raydata}. Expanding in
characters of this class gives finitely many twists
$\theta(u)\bar\theta(v)$, accounting for $c_0$, the dual powers of
$\la$ and the omitted Euler factors there. The remaining factors
depending only on dual indices are bounded.

The product of the two lengths in
\eqref{newouter} is comparable to
\[
       Q_1=\frac{F_0^2(R_1 R_2)^2}{X R^2}
                           Y_1Y_2\,3^{-h_1-h_2}.
\]
For fixed $r_i,h_i$ the map $(e_1',e_2')\mapsto(a',b')$ is
injective. Taking absolute values after summation over $u,v$, we
may enlarge both ranges to full dyadic intervals.

There are $O(\sqrt{Q_1})$ pairs with $a'(b')^2\in\cube$. Write
$a'=d a_1^3,b'=d b_1^3$ with $d$ cubefree and sum up to the shorter
length as in \eqref{recttemp}. Bounding the inner sum by $O(UV)$
and including the prefactor gives
\[
          \ll \frac{\sqrt X L}{W_0 R}
               (Y_1Y_2\,3^{-h_1-h_2})^{1/2}
\]
before rapid decay. This sums to $O(\sqrt X L)$ since
$s_1s_2$ is squarefull and the multiplicities are bounded by
a fixed power of $\tau(s_1s_2)$.

For the other pairs the original noncube condition excludes only
$u=v=1$ when $k=1$, since $uv$ is squarefree. If this pair meets
the support then $U,V\asymp1$. Multiply the normalized test by
$1-\psi(Ux)\psi(Vy)$ with $\psi$ smooth, supported in $(1/2,3/2)$
and equal to one at $1$. This deletes just that pair with bounded
seminorms. For $k\ne1$ there is no exclusion. Apply \eqref{tempdouble}
with $b_0=s_1s_2$ and $Q_1$ replacing $Q$. Including the prefactor
and restoring $\sqrt{UV}=L/\sqrt{W_0}$ gives per block
\begin{align}
  \ll \mathcal K_\epsilon L^2
   \frac{K_0 R_1R_2}{R^2 W_0^{3/2}}
   \tau(s_1s_2)^C V_\epsilon(Q_1)
   Y_1Y_2\,3^{-h_1-h_2}
       \log^C(3+(U+V)/\sqrt{Q_1}) .
 \label{ampscalar}
\end{align}
The supremum in \eqref{tempdouble} absorbs the dependence on dual
indices. The logarithm is bounded in terms of $H_0$ by a multiple of
\[
     \log(3P W_0)+|\log Y_1|+|\log Y_2|+h_1+h_2 .
\]
The extracted divisors are squarefree and prime to $k$. Their
least common multiple has norm $R_1R_2/R$, so
\[
 K_0 R_1R_2/R^2\le K_0 R_1R_2/R\ll|\rad(s_1s_2)|_K .
\]
Thus $Q_1\ll_{H_0} Q\,Y_1Y_2\,3^{-h_1-h_2}$ and
$V_\epsilon(Q_1)\ll_{H_0}(1+Y_1Y_2)V_\epsilon(Q)$ uniformly in
$\epsilon,P$.
The sum over squarefull $s_1s_2$ in \eqref{ampscalar}
converges absolutely even after multiplication by a small positive
power of $W_0$, since the local norm weight at exponent $j\ge2$
is at most $(\Nm\pp)^{1-3j/2}$. The geometric decay for $Y_i<1$ and rapid decay for $Y_i>1$
now give \eqref{ampordinary}.

Dividing by $N_P Q V_\epsilon(Q)$ gives, for the central
range in the primitive supremum, the upper bound
\[
        O_{P,H_0}(1)+
     O_{H_0}\big(\mathcal K_\epsilon\log^C(3P)/P\big)
\]
including the omitted terms. Choose $P$ so large after $H_0$ that
the total coefficient of $\mathcal K_\epsilon$ in \eqref{reduceK}
is less than $1/2$. Thus $\mathcal K_\epsilon\ll1$ uniformly in
$\epsilon$. Letting $\epsilon\to0$ in \eqref{weighttemp} and
\eqref{recttemp} gives the theorem and the tail bounds.
\end{proof}

\section{The contribution of repeated prime factors}\label{sec:tails}

We record the tail bound on a single rectangle, since summing over
all factorizations of a primitive conductor can cost a logarithm.
Let $a\sim M,b\sim J$ be primary, $Q=MJ$, and $w(a,b)$ the
squarefull part of $ab$ as in Section~\ref{sec:atom}. A normalized
polynomial of length $L$ has weight $w_0(\Nm n/L)/\sqrt{\Nm n}$
with $w_0\in C_c^\infty(0,\infty)$ of fixed support. Implied
constants depend on finitely many seminorms.

On primary arguments take $\xi=\theta\chi_a\bar\chi_b$, retaining
all zeros at primes of $ab$. For sums over all ideals impose the
unit condition and use the ideal character with the prescribed data
at $\la$. Here $\circ$ excludes only principal primitive characters,
allowing $ab^2\in\cube$ when the character at $\la$ is nonprincipal.

\begin{lem}\label{freemean}
For any fixed $C>0$ and some $\delta>0$, uniformly in
$L>0,Z\ge1$,
\begin{align}
 \sum_{\substack{a\sim M,b\sim J\\\Nm w(a,b)\ge Z}}^\circ
  \tau(w(a,b))^C
    \left|\sum_n\frac{\xi(n)}{\sqrt{\Nm n}}w_0(\Nm n/L)\right|^2
                       \ll Q Z^{-\delta}.
 \label{freemeanbd}
\end{align}
In particular the sum over all primitive characters on
one conductor rectangle is $O(Q)$, even when $L$ is
arbitrarily large. The estimate remains valid if $L$ is multiplied by a fixed positive
smooth function of $|a|_K/M$ and $|b|_K/J$.
\end{lem}
\begin{proof}
For primary sums with $ab^2\notin\cube$ use the tail of
\eqref{weighttemp} with $R=1$ and let $\epsilon\to0$.

For $ab^2\in\cube$ and nonprincipal primitive character at $\la$,
writing $a=d a_1^3$, $b=d b_1^3$ with $d$ cubefree gives
\[
 \ll (MJ)^{1/3}\sum_{|d|_K\le 2\min(M,J)}|d|_K^{-2/3}
 \ll (MJ)^{1/2}
\]
such pairs. For the finitely many nonprincipal primitive characters
at $\la$, Mellin inversion on the central line gives $O(1)$
uniformly in $L$. Inclusion and exclusion at the omitted primes
introduces a factor at most $\tau(ab)$. Hence these pairs contribute
$O_{C,\eps}(Q^{1/2+\eps})$, which is admissible after decreasing
$\delta$, since a nonempty sum requires $Z\le4Q$.

For sums over all ideals we separate the powers of $\la$ and
sum the resulting geometric series by Minkowski's inequality.
Fourier inversion in the normalized outer variables proves the
assertion about varying lengths.
\end{proof}

Cauchy--Schwarz extends \eqref{freemeanbd} to products of two
polynomials with either conjugation. In \eqref{atomin}, for squarefree
$u,v$ prime to a fixed ideal $d_0$, we may insert a cubic twist of
conductor supported on $3d_0$ and omit Euler factors there, provided
the primitive character remains nonprincipal. The cost is polynomial
in $|d_0|_K$. Indeed fix $g=(u,v)$, remove its Euler factors and
adjoin the ramified primes of $d_0$ to $u/g,v/g$. Apply
\eqref{freemeanbd} on the resulting rectangle of size
$O(|d_0|_K UV/|g|_K^2)$ and sum using
$\sum_g\tau(g)^2/|g|_K^2<\infty$.

\section{Mean estimates for the noncube terms}\label{sec:short}

For $Hr\notin\cube$ all three Kummer characters in \eqref{projexact}
are nonprincipal. We avoid the factor $(\Nm r)^{1/2+\eps}$ in
Lemma~\ref{counting} by averaging $\cD_{Hr}(w)$ over $r$ to the
right of $\Rea w=1/2$ before Mellin inversion.

\begin{lem}\label{Dmean}
Let $P\ge1$, $w=\half+\eta+it$, $0<\eta<1/8$, and $T=1+|t|$. Then
\begin{equation}\label{Dmeanbd}
 \sum_{\substack{P\le\Nm r<2P\\Hr\notin\cube}}|\cD_{Hr}(w)|
 \ll_{H,\eta,\eps} (PT)^\eps\big(PT^{2/3}+P^{2/3}T\big).
\end{equation}
\end{lem}

\begin{proof}
Extract $L(w,\xi)L(w,\bar\xi)$ with $\xi$ primitive from each term
of the unit average in \eqref{projexact}. The remaining factors
are $1+O((\Nm\pp)^{-1-2\eta})$ away from $3Hr$ and cost
$O_{H,\eps}(P^\eps)$ in total at primes dividing $3Hr$. The term
$-1$ contributes $O(P)$. By $2|uv|\le |u|^2+|v|^2$ it suffices
to bound the two second moments.

Let $S$ be the set of primes dividing $3H$. We have a unique decomposition
\[
 r=r_S a b^2 c^3,\qquad
 \operatorname{supp}r_S\subseteq S,\qquad (abc,3H)=1,
\]
with $a,b$ squarefree and coprime and $c$ otherwise arbitrary.
Use primary generators outside $S$ and fixed generators of $r_S,H$
to represent $Hr$. Fix $r_S,c$ and the unit in \eqref{projexact},
and take dyadic $\Nm a\asymp A$, $\Nm b\asymp B$. Removing $c^3$
preserves the Kummer class. Primes of $c$ outside $3Hab$, though
omitted in \eqref{projexact}, are thus unramified. The conductor
away from $S$ is $ab$, so $F=\Nm\ff_\xi\asymp_H AB$. Put
\[
 M=\max(A,B),\qquad J=\min(A,B),\qquad L_0=\sqrt{MJ}\,T .
\]
We claim that on each such block,
\begin{equation}\label{Kblock}
 \sum_{a,b}|L(w,\xi)|^2
 \ll_{H,\eta,\eps}(PT)^\eps J\big[M+L_0+(ML_0)^{2/3}\big],
\end{equation}
where the sum retains the restriction $Hr\notin\cube$. The same estimate holds for $\bar\xi$.

To make the uniformity of the weights explicit, let $Q_F=\sqrt{3F}/(2\pi)$ and consider the integral
\[
 \av1 L(w+z,\xi)\,e^{z^2} Q_F^z
       \frac{\Gamma(w+z)}{\Gamma(w)}\frac{\dd z}{z}.
\]
Shift to $\Rea z=-1$, apply the functional equation and replace $z$
by $-z$. The completion is entire, so the sole residue $L(w,\xi)$
equals the displayed integral plus its counterpart at
$(1-w,\bar\xi)$ multiplied by
\[
 \epsilon_\xi Q_F^{1-2w}\frac{\Gamma(1-w)}{\Gamma(w)}
 \ll_{H,\eta} L_0^{-2\eta}.
\]
Expand both series on blocks $\Nm n\asymp D$ and move the line
to $\Rea z=\delta>0$ or farther right. After extracting
$(\Nm n)^{-1/2}$, Stirling's formula and Gaussian decay bound
the absolute integrals of the separated weights by
\[
 \ll_{\delta,k,H,\eta}
 \begin{cases}
 D^{-\eta} & \text{in the first sum},\\
 L_0^{-2\eta}D^\eta & \text{in the dual sum}
 \end{cases}
 \left(\frac{L_0}{D}\right)^\delta(1+D/L_0)^{-k}
 \qquad(k>0).
\]
Here $Q_F^z$ depends only on the character and $(\Nm n/D)^{-z}$
only on $n$. Taking $\delta$ arbitrarily small for $D\le L_0$ and
$k$ large for $D>L_0$, we may replace $D$ by $L_0$ in the large
sieve bound below after summing the blocks at cost $(PT)^\eps$.

Fix the shorter generator and denote the other by $m$. Write
$n=u d e^2 f^3$ with $u$ supported on $S$, $d,e$ coprime and
squarefree, and $(def,3H)=1$. For fixed $u,e,f$, multiplicativity
and cubic reciprocity leave only $\chi_m(d)$ or its conjugate
depending jointly on $m,d$, including zeros at common primes.
Take $\xi(u)$ and $\xi(e^2 f^3)$, of modulus at most one, outside
the $d$-sum. The separated coefficients are independent of $m$
and $O((\Nm d)^{-1/2})$, hence have squared $\ell^2$-norm $O(1)$
on a dyadic interval.

Since $m,d$ are squarefree, Heath-Brown's cubic large sieve \cite{HB}
bounds the $\ell^2(m)$-norm of the $d$-sum by
\[
 \ll_\eps(PTD)^\eps\big[M+D+(MD)^{2/3}\big]^{1/2}.
\]
We have used the upper bound $O(D)$ for the length of the $d$-sum.
Restoring the factors $(\Nm(u e^2 f^3))^{-1/2}$ and summing over
$u,e,f$ by Minkowski's inequality introduces a factor at most
\[
 \sum_{\operatorname{supp}u\subseteq S}(\Nm u)^{-1/2}
 \sum_{\Nm e\le\sqrt{2D}}(\Nm e)^{-1}
 \sum_f(\Nm f)^{-3/2}\ll_H \log(2D).
\]
We now integrate the separated weights, sum over the dyadic intervals, square
the resulting bound, and sum over the shorter variable. This proves
\eqref{Kblock}.

Finally, $J\le B$ and $J\le(AB^2)^{1/3}$ give
\[
 JM=AB,\qquad J(ML_0)^{2/3}=ABJ^{1/3}T^{2/3}\le AB^2 T^{2/3},
 \qquad JL_0\le (AB^2)^{2/3}T .
\]
For the last inequality we used
$J\sqrt{AB}\le\sqrt{JAB^2}$. Since $AB^2\asymp P/((\Nm r_S)(\Nm c)^3)$, the
resulting bounds are absolutely summable over $r_S$ and $c$. The weaker decay
requires only $\sum_c(\Nm c)^{-2}<\infty$ and
$\sum_{\operatorname{supp}r_S\subseteq S}(\Nm r_S)^{-2/3}<\infty$. Absorbing
the logarithms from the dyadic decomposition into $(PT)^\eps$ proves
\eqref{Dmeanbd}.
\end{proof}

\subsection{Mean squares on the original family}

\begin{lem}\label{twofactor}
For a conductor block with $A\sim M,B\sim J$, $Q=MJ$,
and arbitrary coefficients $|c_r|\le\tau(r)$,
\begin{equation}\label{dirpoly}
 \sum_{\chi\ {\rm in\ the\ block}}\left|
 \sum_{\Nm r\le P}\frac{c_r\chi(r)}{\sqrt{\Nm r}}\right|^2
 \ll_\eps (QP)^\eps\big(Q+\sqrt Q P\big).
\end{equation}
\end{lem}
\begin{proof}
Fix the local character at $\la$ and write $r=\la^h d$ with $d$
primary. Extract $3^{-h/2}\chi(\la^h)$ and split $d$ dyadically.
Absorbing the local character on $d$ gives coefficients
$O_\eps(P^\eps)$ in the normalization of \eqref{rectin}.
Reciprocity leaves $\chi_d(A)\bar\chi_d(B)$. Enlarge $A,B$ to
full intervals, apply \eqref{rectin} and sum the norms over the
dyadic blocks and $h$, using $\sum_h 3^{-h/2}\ll1$.
\end{proof}

\begin{cor}\label{meansquare}
For $X\ge2$ and $t\in\R$,
\begin{equation}\label{centerupper}
 \sum_{q_\chi\le X}|L(\half+it,\chi)|^2
 \ll_\eps X^{1+\eps}(1+|t|)^2 .
\end{equation}
\end{cor}
\begin{proof}
Use the two integrals of \eqref{Kblock} with $\eta=0$ and
$F=q_\chi\asymp Q$ on each conductor rectangle. Both have effective
length $L_0=\sqrt Q(1+|t|)$. After extracting the same majorants,
the character factors are bounded and the imaginary powers of
$\Nm r$ enter $c_r$. Applying \eqref{dirpoly} in both integrals
with rapid decay beyond $L_0$ gives
$\ll_\eps (Q(1+|t|))^\eps(Q+\sqrt Q L_0)$ per rectangle.
Summing and shrinking $\eps$ proves \eqref{centerupper}.
A related conductor estimate, with general squarefree
coefficient norms, is \cite[Proposition 8.1]{dF}.
\end{proof}

\subsection{Smooth conductor weights}

For $P\ge1$ put
\[
 \cA_H(P,X;\Phi)=\sum_{\substack{\Nm r\le P\\Hr\notin\cube}}
 \frac{\tau(r)}{\sqrt{\Nm r}}\,|A_{Hr}(X;\Phi)|.
\]
Let $\Phi_\Delta$ be one on $(0,1]$ and zero on $[1+\Delta,\infty)$,
with a smooth decreasing transition given by a fixed rescaled profile.

\begin{prop}\label{shortprop}
For fixed $\Phi\in C_c^\infty(0,\infty)$ we have
\begin{equation}\label{smoothforward}
 \cA_H(P,X;\Phi)\ll_{H,\Phi,\eps}(XP)^\eps X^{1/2}P^{1/2}.
\end{equation}
For $1\le P\ll X$ and $X^{-1}\le\Delta\le1$ we have
\begin{equation}\label{smoothsharp}
 \cA_H(P,X;\Phi_\Delta)\ll_{H,\eps}X^{1/2+\eps}
       (P^{1/2}\Delta^{-2/3}+P^{1/6}\Delta^{-1}).
\end{equation}
\end{prop}

\begin{proof}
Mellin inversion expresses $A_{Hr}(X;\Phi)$ as the integral of
$X^w\ph(w)\cD_{Hr}(w)\dd w/(2\pi i)$ on $\Rea w=2$. Since
$Hr\notin\cube$, we may move to $\Rea w=\half+\eta$ without crossing
a pole. Apply \eqref{Dmeanbd} on dyadic intervals in $\Nm r$.
For fixed $\Phi$ the rapid decay of $\ph$ gives \eqref{smoothforward}.
For $\Phi_\Delta$, integration by parts gives
$\widehat{\Phi_\Delta}(w)\ll_j T^{-1}(1+\Delta T)^{-j}$,
where $T=1+|\Ima w|$. Integration of the two terms in
\eqref{Dmeanbd} gives the factors $\Delta^{-2/3}$ and $\Delta^{-1}$
in \eqref{smoothsharp}, on taking $\eta$ and the auxiliary exponents
sufficiently small.
\end{proof}

\subsection{Divisor coefficients and short conductor intervals}\label{sec:edgeweight}

To pass from $\Phi_\Delta$ to the sharp cutoff we must estimate the
transition interval. Keeping the factorization $r=mn$ allows us to
sum over both divisors before taking absolute values.

\begin{lem}\label{thin}
Let $\mathcal I$ be an interval in $[Q/2,2Q]$ of length at most
$Q\Delta$, where $Q^{-1/4}\le\Delta\le1$. Let $1\le P\le Q$
and let $W$ be smooth on a fixed compact support in $(0,\infty)$.
For a fixed $k$ we have
\begin{equation}\label{thinbd}
 \sum_{q_\chi\in\mathcal I}
 \left|\sum_r \frac{\tau(r)\chi(r)}{\sqrt{\Nm r}} W(\Nm r/P)\right|
 \ll_\eps Q^{1+\eps}\|W\|_k
     \left(\Delta+\frac{\sqrt{P/Q}}{\Delta}\right)^{1/2}.
\end{equation}
Here and below $\|W\|_k=\max_{i\le k}\sup_y|(y\partial_y)^iW(y)|$,
including $i=0$. The conjugate character is allowed.
\end{lem}
\begin{proof}
Write $r=mn$ and partition smoothly at dyadic scales $M,N$ with
$MN\asymp P$ and, by symmetry, $N\le M$. Mellin inversion of $W$
on the imaginary axis gives two polynomials of the form
\[
 P_L(\chi,t)=\sum_n\frac{\chi(n)}{\sqrt{\Nm n}}\,
       \omega_0(\Nm n/L)(\Nm n/L)^{it}
\]
with fixed smooth cutoffs $\omega_0$. The longer polynomial
satisfies, for every $M$,
\[
 \sum_{Q/2\le q_\chi\le2Q}|P_M(\chi,t)|^2
   \ll_\eps Q^{1+\eps}(1+|t|)^2 .
\]
In fact Mellin inversion of $\omega_0$ against the entire Hecke
function permits a shift to the central line, where
\eqref{centerupper} applies by Minkowski's inequality.

For the shorter polynomial majorize the conductor interval by
a nonnegative smooth cutoff of relative width $O(\Delta)$ and
Mellin transform $\ll_j\Delta(1+\Delta |v|)^{-j}$ on
$\Rea w=1/2+\eta$, $v=\Ima w$. Expanding the square gives
$\chi(ln^2)$ with $\Nm l,\Nm n\asymp N$. Cube pairs have
$l=u l_1^3$, $n=u n_1^3$ with $u$ cubefree. Summing
$(N/\Nm u)^{2/3}$ gives $O(N)$ pairs, contributing
$O_\eps(Q^{1+\eps}\Delta)$ since each conductor norm supports
$O_\eps(Q^\eps)$ characters.

For the other pairs a useful consequence of \eqref{projexact} is
\begin{equation}\label{twopairmean}
 \sum_{\substack{\Nm l,\Nm n\asymp N\\ln^2\notin\cube}}
     |\cD_{ln^2}(1/2+\eta+iv)|
 \ll_{\eta,\eps} (N(1+|v|))^\eps N^2(1+|v|).
\end{equation}
The primitive Kummer conductor outside $3$ divides $ln$. A fixed
character of conductor norm $F$ thus arises from
$O_\eps(N^{2+\eps}/F)$ pairs by counting multiples of the tame
conductor and using the divisor bound. With the weights of
\eqref{Kblock}, the proof of \eqref{centerupper} at $1/2+\eta+iv$
gives $\ll_{\eta,\eps}(F(1+|v|))^{1+\eps}$ per conductor block
before absorbing the small power of the height. Apply this to
both Hecke factors and sum over dyadic $F\ll N^2$. The remaining
absolutely convergent product is $O_{\eta,\eps}(N^\eps)$, proving
\eqref{twopairmean}.

For $ln^2\notin\cube$ we move the conductor line to
$\Rea w=\half+\eta$ and apply \eqref{twopairmean}. The two
polynomial coefficients contribute $O(N^{-1})$, and the integral
of $(1+|v|)^{1+\eps}\Delta(1+\Delta |v|)^{-j}$ is
$O_\eps(\Delta^{-1-\eps})$ for $j$ sufficiently large. Taking
$\eta$ sufficiently small and using $\Delta\ge Q^{-1/4}$ gives
\[
 \sum_{q_\chi\in\mathcal I}|P_N(\chi,t)|^2
 \ll_\eps Q^\eps\big(Q\Delta+Q^{1/2}N\Delta^{-1}\big)
\]
uniformly in $t$ since the short coefficient bounds are independent
of $t$. Cauchy--Schwarz and $N\ll\sqrt P$ give \eqref{thinbd}, with
finitely many derivatives of $W$ absorbing the growth in $t$.
\end{proof}

\begin{prop}\label{retained}
For $1\le P\le X$ and the same kind of $W$,
\begin{equation}\label{retainedbd}
 \left|\sum_{Hr\notin\cube}\frac{\tau(r)A_{Hr}(X)}{\sqrt{\Nm r}}
                          W(\Nm r/P)\right|
       \ll_{H,\eps} X^{1+\eps}\|W\|_k(P/X)^{1/8}.
\end{equation}
\end{prop}
\begin{proof}
We take $\Delta=(P/X)^{1/4}$ in \eqref{smoothsharp}, using the same
bound for $P$ multiplied by a fixed support constant. It gives
$\ll X^{1+\eps}\|W\|_0(P/X)^{1/8}$, since
$X^{1/2}P^{1/2}\Delta^{-2/3}=X(P/X)^{1/3}$ and
$X^{1/2}P^{1/6}\Delta^{-1}=X^{3/4}P^{-1/12}$.
Lemma~\ref{thin} restores the sharp endpoint for the full polynomial.
The cube terms in the transition interval contribute
$\ll_{H,\eps} X^{1+\eps}\Delta\|W\|_0$ by \eqref{sumcub}.
\end{proof}

Varying the transition width improves \eqref{retainedbd} for shorter
polynomials. For $1\le P\le X$ we obtain
\begin{equation}\label{retainedtwo}
 \left|\sum_{Hr\notin\cube}
  \frac{\tau(r) A_{Hr}(X)}{\sqrt{\Nm r}}W(\Nm r/P)\right|
 \ll_{H,\eps} X^\eps\|W\|_k
        \min\{X^{3/4}P^{1/3}, X^{7/8}P^{1/8}\}.
\end{equation}
It suffices to prove the first bound for $P\le X^{3/5}$.
For $X^{-1}\le\Delta\le1$, the error in replacing the sharp cutoff
by $\Phi_\Delta$ is
\[
  \ll X^\eps\|W\|_0\min\{X\Delta\sqrt P,\,
           (X\Delta)^{1/2}(X+\sqrt X P)^{1/2}\}.
\]
Indeed, the transition interval contains $O_\eps(X^{1+\eps}\Delta)$
characters by Section~\ref{sec:count}. The first bound is trivial,
and the second follows by Cauchy--Schwarz and \eqref{dirpoly}
with the noncube restriction included in the coefficients.
We choose
\[
 \Delta=
 \begin{cases}
   X^{-1/4}P^{-1/6}, & 1\le P\le X^{3/10},\\
   X^{-1/2}P^{2/3}, & X^{3/10}\le P\le X^{1/2},\\
   P^{-1/3}, & X^{1/2}\le P\le X^{3/5}.
 \end{cases}
\]
The trivial bound in the first range and the mean square in the
other two give $O(X^{3/4+\eps}P^{1/3}\|W\|_0)$ at the endpoint.
Both terms of \eqref{smoothsharp} satisfy the same bound, since
$\Delta\ge X^{-3/8}P^{1/4}$ and $\Delta\ge X^{-1/4}P^{-1/6}$.

Equations~\eqref{retainedbd} and \eqref{retainedtwo}
hold also for $\tau_{\boldsymbol\nu}$ with the extra
factor $P^{-\min_j\Rea\nu_j}$, where
$\tau_{\boldsymbol\nu}(r)=\sum_{mn=r}
(\Nm m)^{-\nu_1}(\Nm n)^{-\nu_2}$ for bounded shifts.
Indeed, on the block $\Nm m\asymp M,\Nm n\asymp N$ in the proof
of \eqref{thinbd} we extract $M^{-\nu_1}N^{-\nu_2}$, whose
absolute value is $\ll P^{-\min_j\Rea\nu_j}$. The remaining
powers of the normalized variables change only the fixed seminorms.
The same factor follows directly from the divisor bound wherever
we take absolute values.

\section{Separation of the main terms}\label{sec:afe}

We now apply the estimate for squared root numbers to the dual
sum. By making this sum short we can estimate it term by term.
In the first sum the cubes give the residue computed in
Section~\ref{sec:raw}. We keep all the noncubes together, since
the appropriate estimate depends on the length of the product.

\subsection{An asymmetric approximate functional equation}
With $\ga$ and $V$ as in \eqref{V}, let $Y>0$. For
$\chi\in\cX$ put $\cL_\chi(v)=q_\chi^{v/2}\ga(v)L(\half+v,\chi)$,
so $\cL_\chi(v)=\epsilon_\chi\cL_{\bar\chi}(-v)$. Shift the line in
\[
 \av1 e^{v^2}\left(\frac{Y}{q_\chi}\right)^v\cL_\chi(v)^2\frac{\dd v}{v}
\]
to $\Rea v=-1$, crossing only the pole at zero of residue
$L(\half,\chi)^2$. Apply the functional equation on the new line
and replace $v$ by $-v$. Expanding both series gives
\begin{equation}\label{afe}
 \begin{aligned}
 L(\half,\chi)^2
 &=
 \sum_r\frac{\tau(r)\chi(r)}{\sqrt{\Nm r}}V\!\left(\frac{\Nm r}{Y}\right)\\
 &\quad+\epsilon_\chi^2
 \sum_r\frac{\tau(r)\bar\chi(r)}{\sqrt{\Nm r}}
 V\!\left(\frac{Y\Nm r}{q_\chi^2}\right).
 \end{aligned}
\end{equation}
The lengths are $Y$ and $q_\chi^2/Y$, with the first weight
independent of the conductor. Shifting in \eqref{V} for $0<\delta<1/2$ gives
\begin{align}
 V(y)&=1+O_\delta(y^\delta),\qquad yV'(y)\ll_\delta y^\delta\quad(0<y\le1),\notag\\
 |V(y)|+|yV'(y)|&\ll_A y^{-A}\qquad(y\ge1,\ A>0).
 \label{decay}
\end{align}

\subsection{The dual sum}
Sum \eqref{afe} against $\chi(H)\Phi(q_\chi/X)$ and let
$Z_0=X^2/Y\ge1$. Since $\chi(H)\bar\chi(r)=\chi(Hr^2)$,
Proposition~\ref{rootprop} with $I=Hr^2$, partial summation in
$q_\chi$ and \eqref{decay} give
\begin{equation}\label{oneterm}
 \left|\sum_\chi\epsilon_\chi^2\chi(Hr^2)\Phi(q_\chi/X)
 V\!\left(\frac{Y\Nm r}{q_\chi^2}\right)\right|
 \ll_{H,\Phi,A,\eps} X^{49/50+\eps}(\Nm r)^{1/2}
 \left(1+\frac{\Nm r}{Z_0}\right)^{-A}.
\end{equation}
Indeed $q_\chi\ll_\Phi X$ on the support, and the supremum norm
and total variation are $O_{\Phi,A}((1+\Nm r/Z_0)^{-A})$, including
the single jump for the sharp cutoff. Summing \eqref{oneterm} against
$\tau(r)/\sqrt{\Nm r}$ with $\sum_{\Nm r\le Z}\tau(r)\ll Z\log(2Z)$
bounds the dual contribution by
\begin{equation}\label{dualtotal}
 \ll_{H,\Phi,\eps} X^{49/50+\eps}Z_0\log(2Z_0).
\end{equation}
At $Y=X$ Corollary~\ref{dualcube} saves a power on dual cubes,
but \eqref{dualtotal} does not suffice for the other terms.
We therefore take $Y$ close to $X^2$ in the following proposition.

\subsection{The full noncube sum}
For $Y>0$ write
\begin{equation}\label{noncubes}
 \rH(X;\Phi,Y)=
 \sum_{Hr\notin\cube}\frac{\tau(r)A_{Hr}(X;\Phi)}{\sqrt{\Nm r}}\,
                       V\!\left(\frac{\Nm r}{Y}\right).
\end{equation}

\begin{prop}\label{separation}
For $Y_0=X^{199/100}$ and either choice of $\Phi$ we have
\begin{equation}\label{split}
 S_H(X;\Phi)=\cJ_H(X;\Phi)+\rH(X;\Phi,Y_0)
                       +O_{H,\Phi,\eps}(X^{99/100+\eps}).
\end{equation}
\end{prop}
\begin{proof}
After averaging \eqref{afe}, the noncube terms of the first sum
give \eqref{noncubes}. For the cubes we first keep $Y\ge1$ arbitrary.
Lemma~\ref{counting} gives $O_\Phi(X\log(2X))$ characters with
$q_\chi\ll_\Phi X$. Taking $\delta=1/8$ in \eqref{decay} and
\eqref{sumcub}, replacing $V$ by one costs
$O_{H,\Phi}(X\log(2X)Y^{-1/8})$ on cubes. Applying
Lemma~\ref{counting} to $A_{Hr}(X;\Phi)$ now gives
\begin{align}
 &\sum_{Hr\in\cube}\frac{\tau(r)A_{Hr}(X;\Phi)}{\sqrt{\Nm r}}\,
                    V\!\left(\frac{\Nm r}{Y}\right)\notag\\
 &\quad=\Res_{w=1}\left[X^w\ph(w)
 \sum_{Hr\in\cube}\frac{\tau(r)\Lambda_{Hr}(w)}{\sqrt{\Nm r}}\right]
 +O_{H,\Phi,\eps}\big(X^{3/4+\eps}+X^{1+\eps}Y^{-1/8}\big)\notag\\
 &\quad=\cJ_H(X;\Phi)+
 O_{H,\Phi,\eps}\big(X^{3/4+\eps}+X^{1+\eps}Y^{-1/8}\big).
 \label{ordinary}
\end{align}
We may interchange sum and residue by \eqref{sumcub} and
$\Lambda_{Hr}(w)\ll_{H,\rho,\eps}(\Nm r)^\eps$ on a sufficiently
small circle $|w-1|=\rho$. The last equality follows from
\eqref{Bdef} and \eqref{pole}.

At $Y=Y_0$ we have $Z_0=X^{1/100}$. Combining \eqref{ordinary}
with \eqref{dualtotal} and absorbing the logarithm into $X^\eps$
proves \eqref{split}.
\end{proof}

\section{Mean squares of two cubic Gauss polynomials}\label{sec:iteration}

On a block $\Nm r\asymp P$ with $P$ larger than the conductor,
the functional equations turn the sum in \eqref{noncubes}, after
restoring the cubes, into a shorter sum with the factor
$\epsilon_\chi^2$. We need cancellation even when the dual length
is too large for \eqref{oneterm}. We therefore average over the
dual index as well, using the factorization \eqref{rootfac}.

For conductor factors $A_0$ and $B_0$,
the squared root number contributes $\GG(A_0)^2$ and
$\overline{\GG(B_0)^2}$ up to local factors at $3$.
We keep two arguments $d,e$ in the mean square to allow for the
common divisor introduced when separating the two factors in
Section~\ref{sec:localize}. For comparison with a cubic large
sieve over two outer variables, see \cite[Proposition~8.1]{dF}.
Here the coefficients contain a specific power of the Gauss sum.
Poisson summation interchanges the two powers in the mean square.
We sum over primary generators, write $|a|_K=\Nm a$ and extend
residue symbols by zero at primes dividing the denominator.
Let $W$ be smooth with support in $[1/2,2]$ and $|\theta|\le1$
on the primary classes modulo $9$. For $i=1,2$ put
\begin{align}
 P_i(d,e;A,b)&=\frac1{\sqrt A}\sum_{(u,b)=1}
  \theta(u)\GG(u)^i \chi_u(d)^i\overline{\chi_u(e)^i}\,
                                     W(|u|_K/A),\label{wrongP}\\
 J_i(A,D,E;b)&=\sum_{\substack{|d|_K\le D\\|e|_K\le E}}
                  |P_i(d,e;A,b)|^2.\label{wrongJ}
\end{align}
Here $b$ is an integral ideal prime to $3$ and $A,D,E\ge1$
up to fixed factors. Neither $d$ nor $e$ is required to be squarefree.

\begin{thm}\label{wrongthm}
For every $\eps>0$ there is $k=k(\eps)$ such that
\begin{equation}\label{wrongbound}
 J_i(A,D,E;b)\ll_\eps
   (ADE |b|_K)^\eps\|W\|_k^2 |b|_K E(D+A),\qquad i=1,2 .
\end{equation}
\end{thm}

The dependence on $A$ in \eqref{wrongbound} is linear up to $A^\eps$.
Indeed, $\chi_u(d)$ in $P_1(d,1;A,b)$ gives the Gauss series
with argument $d^2$ up to cubes and a factor at $3$. Its residue
vanishes if a prime away from $3$ occurs twice in the cubefree
part of the argument. This allows us to enlarge the $d$-range
in $J_2$ while controlling the pole after Poisson summation.

\subsection{A relation between the two mean squares}

We let $\ll_*$ absorb an arbitrarily small power of $2ADE|b|_K$
and a fixed smooth seminorm of the weight to the appropriate power.
Finite Fourier inversion and Cauchy--Schwarz reduce $\theta$ to a
character. By dyadic subdivision we may replace $[1/2,2]$ by any
fixed compact subinterval of $(0,\infty)$.

\begin{lem}\label{pairtrans}
Let $D\le P\le D+A^2$. Then $J_i(A,D,E;b)$ is bounded by
$O_*(E(P+A))$ plus a sum over $O(\log^3(2A))$ dyadic
ranges, each contributing
\begin{equation}\label{pairrec}
 \ll_* \frac{P}{A}
 \sup_{|b'|_K\ll |b|_K F L}
       J_{3-i}\left(\frac A{FL},\frac{C A^2 E}{P F L},1;b'\right)
\end{equation}
with $FL\ll A$. Here we take a uniform upper bound for the
mean square on the right over the class characters and the
transformed weights of bounded seminorms. We also allow
the second argument to be multiplied by $2^j$ for $j\ge0$,
with a corresponding factor $O_B(2^{-Bj})$ for any fixed $B$.
We interpret a sum over an empty range as zero.
\end{lem}
\begin{proof}
Choose $\Psi\in C_c^\infty([0,\infty))$ nonnegative with
$\Psi\ge1$ on $[0,1]$. For fixed $e$ the contribution to
\eqref{wrongJ} is at most
\begin{align}
 \frac1A\sum_{\substack{l\ {\rm sf}\\(l,be)=1}}
 |l|_K\sum_{d\in\OO}\Psi\left(\frac{|l|_K^2\Nm d}{P}\right)
 \left|\sum_{(n,b)=1}\theta(n)\GG(n)^i
   \chi_n(ld)^i\overline{\chi_n(e)^i}
   W\left(\frac{|ln|_K}{A}\right)\right|^2.
 \label{inflated}
\end{align}
Here $l,n$ are primary, $d$ runs over $\OO$ and $\chi_1(0)=1$.
The term $l=1$ gives the inequality. The remaining terms allow
the M\"obius summation in \eqref{qsplits}.

The diagonal contributes
\[
 \ll\frac1A\sum_{|l|_K\ll A}
 |l|_K(1+P/|l|_K^2)\frac{A}{|l|_K}\ll A+P.
\]
For $n_1\ne n_2$ write $n_a=fu_a$, $a=1,2$, with $(u_1,u_2)=1$.
Then $lfu_1u_2$ is squarefree and prime to $be$. To remove
$(d,f)=1$ write $d=rx$ and sum over $r\mid f$ with weight
$\mu(r)$, an identity valid also at $d=0$. The character
$\chi_{u_1}^i\bar\chi_{u_2}^i$ of $x$ is primitive modulo $u_1u_2$,
so the zero frequency vanishes.

We apply Poisson summation for the pairing $\mathcal E(xy)$,
where $\mathcal E(z)=\et(z/\lambda)$, and put
\[
  \Psi^\natural(v)=\frac2{\sqrt3}\int_{\bbC}
          \Psi(|x|^2)\mathcal E(-x\sqrt v)
                         \dd(\Rea x)\dd(\Ima x).
\]
This measure makes $\OO$ self-dual of covolume one, and $v$
is the squared absolute value of the dual variable. For $h\ne0$
the weight, including $|l|_K/A$, is
\begin{equation}\label{pairscl}
 \frac{P}{A |l r|_K\sqrt{|u_1u_2|_K}}\,
 \Psi^\natural\left(\frac{P\Nm h}
    {|l|_K^2 |r u_1u_2|_K}\right).
\end{equation}
By the Chinese remainder theorem the normalized Fourier transform
at $u_1$ gives $\bar\chi_{u_1}(h/\lambda)^i$ times $\GG(u_1)$
for $i=1$ and $\overline{\GG(u_1)}$ for $i=2$, with $\lambda$
inverted modulo $u_1$. The factor at $u_2$ is conjugate in form.
Cubic reciprocity cancels $\chi_{u_1}(u_2)^i\bar\chi_{u_2}(u_1)^i$,
and the character involving $\lambda$ is absorbed into $\theta$.

Multiplying by $\GG(u_1)^i$ gives $\GG(u_1)^{i'}$ with $i'=3-i$.
The remaining original twist at $u_1$ is
$\bar\chi_{u_1}(f)^i\chi_{u_1}(lr)^i\bar\chi_{u_1}(e)^i$.
Thus the full factor, up to a class character, is
\begin{equation}\label{pairphase}
 \GG(u_1)^{i'}\chi_{u_1}\big((f/r)e h\big)^{i'}
                           \overline{\chi_{u_1}(l)^{i'}}.
\end{equation}
All coprimality conditions remain in force even when opposite
powers of a symbol cancel.

We have applied Poisson summation only to coprime pairs. We now
extend the product of \eqref{pairphase} and its conjugate to all
pairs and impose $(u_1,u_2)=1$ by M\"obius inversion. We must
subtract the nonzero frequencies at $u_1=u_2=1$. Here the sum
of $|\Psi^\natural|$ in \eqref{pairscl} over $h\ne0$ is
$O(|l|_K^2|r|_K/P)$, giving $O(|l|_K/A)$ for each $l,f,r$
with $|lf|_K\asymp A$ and $O_*(A)$ in total for each $e$.

Write $u_a=km_a$ in the M\"obius sum and put $q=lk$, squarefree
and prime to $fbe$. The restrictions $(m_a,qfbe)=1$ are retained.
The $k$-factors in the two copies of
\eqref{pairphase} give $\ind_{(k,h)=1}$. In \eqref{pairscl} we
can replace $(l,u_1,u_2)$ by $(q,m_1,m_2)$, and the weights now
depend on $qfm_1,qfm_2$. By \eqref{twistmult} the factor at $m_1$ is
\[
   \GG(m_1)^{i'}\chi_{m_1}\big((f/r)e h\big)^{i'}
                        \overline{\chi_{m_1}(q)^{i'}} .
\]
All other factors depend on $l,k$ only through $q$, so summing
over $q=lk$ gives
\begin{equation}\label{qsplits}
             \sum_{k\mid q}\mu(k)\ind_{(k,h)=1}=\ind_{q\mid h}.
\end{equation}
This uses both $|l|_K$ and the scale $P/|l|_K^2$ in \eqref{inflated}.
With $h=qh'$ the symbol has argument $(f/r)eh'$ and we retain
$(m_1,q)=1$. It enforces $(m_1,f/r)=1$ but we must still exclude
primes dividing $r$. Thus $(m_a,b')=1$ with $b'=brq$ for $a=1,2$.

Fix $|f|_K\asymp F$, $|q|_K\asymp L$, $|r|_K\asymp R$.
Then $|m_i|_K\asymp U=A/(FL)$ and \eqref{pairscl} gives the
effective ranges
\[
       \Nm h'\ll \frac{A^2 R}{P F^2 L},\qquad
       \Nm\big((f/r)e h'\big)\ll\frac{A^2 E}{P F L}.
\]
The unit and $\lambda$-power in $h'$ give only finitely many class
characters modulo $9$, with logarithmically many possible powers.
For fixed $q,r$ let $z$ be the primary part of $(f/r)eh'$.
There are at most $\tau(z)^2$ choices for $f/r$, $e$ and the
primary part of $h'$.

To use this multiplicity bound, insert smooth cutoffs on a slightly
larger rectangle and separate the weights by Fourier inversion in
$\log(|m_i|_K/U)$, $i=1,2$. In the initial range of $\Nm h'$
or its $j$-th dyadic enlargement, the rapid decay of $\Psi^\natural$
and its derivatives bounds the Fourier density by
$\ll_{B,K}2^{-Bj}(1+|t_1|+|t_2|)^{-K}$. Taking absolute values
and applying Cauchy--Schwarz gives mean squares whose weights
depend on $z$ only through the class characters. The seminorms
of the modulated cutoffs grow polynomially, so we choose $K$
after fixing their order. This also covers complex $W$.

The prefactor in \eqref{pairscl} is $\ll P/(ALRU)$. Normalizing
the two polynomials costs $U$ and summing over $q,r$ costs $O(LR)$,
which proves \eqref{pairrec} with the stated decay in $j$.
\end{proof}

For $0\le\alpha\le1$ let $\mathcal P_i(\alpha)$ denote the
estimate
\begin{equation}\label{pairprop}
       J_i(A,D,E;b)\ll_* |b|_K E (D+A) A^\alpha.
\end{equation}
By Lemma~\ref{pairtrans} with $P=D$, $\mathcal P_{3-i}(\alpha)$
at $E=1$ implies $\mathcal P_i(\alpha)$ for all $E$, since
apart from $|b|_K$ the transformed terms satisfy
\[
 \frac D A FL
 \left(\frac{A^2 E}{D F L}+\frac A{FL}\right)
 \left(\frac A{FL}\right)^\alpha
             \ll (AE+D)A^\alpha.
\]

\subsection{The functional equation of the cubic Gauss series}

\begin{lem}\label{pairshort}
Assume $\mathcal P_1(\alpha)$ for $0\le\alpha\le1$.
Then for all $A,D$ we have
\begin{equation}\label{onedshort}
 J_1(A,D,1;b)\ll_*
       |b|_K D^{1+\alpha}+ A^{2/3} D^{1/3}.
\end{equation}
\end{lem}
\begin{proof}
For $g(x,c)=\sum_{y\bmod c}\chi_c(y)\et(xy/c)$ put
\[
 \psi_b(x,s)=\sum_{(c,b)=1} g(x,c)|c|_K^{-s},\qquad
 Z(x,s)=\zeta_K^{(3)}(3s-2)\psi_1(x,s).
\]
Here $\zeta_K^{(3)}$ omits the factor at $\la$. We use Patterson's
results \cite{Pat} in the normalization of David, de Faveri, Dunn
and Stucky \cite[Lemma~6.1, Corollary~6.2, Lemma~6.3 and (6.11)--(6.16)]{DFDS}.
In $\Rea s>1$ the only possible pole of $\psi_1$ is simple
at $4/3$. At $x=\xi c^2 v$, with $cv$ squarefree and
$\xi$ a unit times a bounded power of $\lambda$, the residue
vanishes unless $c=1$, and is then $O(|v|_K^{-1/6})$.
Moreover, $p(s)Z(x,s)$, where $p(s)=(s-4/3)(s-2/3)$, is
holomorphic and of polynomial growth in the strip
$1/4\le\Rea s\le7/4$. For $\Rea s<1$, the functional equation
expresses $Z(x,s)$ as a finite linear combination of
$(\Nm x)^{1-s}Z(\xi' x,2-s)$, with coefficients given by a
gamma quotient and local factors at $3$.
For bounded $v_\la(x)$ these are holomorphic of polynomial growth
on closed substrips of $1/4\le\Rea s<1$. The quotient is
$G_\infty(2-s)/G_\infty(s)$, where
\[
            G_\infty(s)=(2\pi)^{-2s}
                         \Gamma(s-1/3)\Gamma(s-2/3).
\]
The local denominator $1-3^{3s-4}$ stays away from zero there.
By \cite[(6.11)--(6.13)]{DFDS}, the local combination has bounded
coefficients for bounded $v_\la(x)$ and involves only $x$ and
$\nu\lambda^j x$ with $\nu^6=1$, $2\le j\le v_\la(x)+5$.
Thus no prime away from $3$ changes.

By \eqref{supplement} every primary class character modulo $9$
is $\bar\chi_u(\xi)$ for a unit times a bounded power of $\lambda$.
Write
\[
 d=c v^2 t^3,\qquad cv\ {\rm squarefree},\qquad
 |c|_K\asymp C,\quad |v|_K\asymp V,\quad |t|_K\asymp T.
\]
We allow $(t,cv)\ne1$. For $(u,cvt)=1$ we have
$\chi_u(d)=\bar\chi_u(c^2v)$, so Mellin inversion expresses
$P_1(d,1;A,b)$ as the integral of $\psi_{bcvt}(\xi c^2v,s)$
against $A^{s-1}\wh W(s-1/2)$. We shift to $s=1+\eta+i\tau$
with $0<\eta<1/12$ sufficiently small in terms of $\eps$.

Only the radical of the subscript on $\psi$ matters.
Apply \cite[Corollary~6.2]{DFDS} to express $\psi_{bcvt}$ through unrestricted
series with argument $x=\xi c^2(v/w)y$, where $w\mid v$ and
$y\mid bt$ is squarefree and prime to $cv$. On $\Rea s\ge1+\eta$
the multiplier is $\ll_* |wy|_K^{-1/2}$. Indeed the choices at
primes of $v$ cost at most $|w|_K^{3/2-2\Rea s}$ and those at the
other omitted primes at most $|y|_K^{1/2-\Rea s}$. The inverse
factors cost at most $\prod_{\pp\mid bcvt}(1-(\Nm\pp)^{-1})^{-1}$.
At $\Rea s=4/3$ the respective exponents are $-7/6$ and $-5/6$.
Hence the residue is $\ll_*\ind_{c=1} A^{1/3} V^{-1/6}$, with
total squared contribution
\[
 \ll_* A^{2/3}\sum_{V^2T^3\ll D}^{\rm dyadic} T V^{2/3}
                    \ll_* A^{2/3}D^{1/3}.
\]

Put $W_0=|w|_K$, $Y_0=|y|_K$ and
$Z_0=C\sqrt{VY_0/W_0}\asymp\sqrt{\Nm x}$. To shorten $Z(x,s)$
on the new line, shift the contour in
\[
  \frac{1}{2\pi i}\int_{\Rea z=7/4}
     \frac{p(z)Z(x,z)}{p(s)}
     \frac{Z_0^{z-s}e^{(z-s)^2}}{z-s}\dd z
\]
to $\Rea z=1/4$, picking up only $Z(x,s)$ at $z=s$. Apply the
functional equation on the new line and expand both integrals
absolutely. On each dyadic block of moduli shift to
$\Rea z=1+2\eta$ in the first integral and $\Rea(2-z)=1+2\eta$
in the second. The dyadic partition is on the Gauss sum modulus alone.
The zeta factor is left intact and neither shift crosses $z=s$.
The finite sums introduce no poles. The zeta factors
and $1/\zeta_K^{(3)}(3s-2)$ are bounded absolutely, and the Gaussian
absorbs the vertical growth in \cite[(6.11)--(6.13)]{DFDS}.
We take $\eta$ small enough in terms of $\eps$ to absorb
$Z_0^\eta$ in the allowed loss. Apart from a polynomial in $1+|\tau|$, the factors outside the
sums are $O_*(1)$ uniformly in the norm and class of $x$.

Put $v'=(v/w)y$. By \cite[Lemmas 3.1--3.2]{DFDS}, in both series
the moduli away from $3$ with nonzero Gauss sum have the form
\[
     h^3 j^2 n,\qquad h\mid c,\quad j\mid v',\quad
               (n,cv')=1,\quad n\ {\rm squarefree}.
\]
With $H_0=|h|_K$, $J_0=|j|_K$, the unnormalized local size is
$H_0^2 J_0^{3/2}$. Up to class factors at $3$, the argument coupled
to $n$ is $c^2v'h^3j^2$, giving the factor
$\sqrt{|n|_K}\GG(n)\chi_n(c)\bar\chi_n(v'/j)$.
On the block $|n|_K\asymp N$ the two weights are a smooth
cutoff in $|n|_K/N$ multiplied by the powers $1/2-z$ and
$1/2-(2-z)$ of this ratio, respectively. Only the class characters
can depend on $c,v$ in the resulting weights.
Removing $j$ leaves the condition $(n,j)=1$. Thus $n\sim N$
gives $P_1(c,v'/j;N,j)$ in \eqref{wrongP} with multiplier
$\ll_* H_0^{-1}J_0^{-1/2}$ and weight seminorms polynomial in the
height. We may restrict to
\begin{equation}\label{Nineq}
        N\ll Z_0/(H_0^3 J_0^2)
\end{equation}
with rapid decay beyond this range. In the reflected integral we have
$(\Nm x)^{1-z}Z_0^{z-s}\ll Z_0^{\Rea(2-z)-\Rea s}$.
In the direct integral replace $2-z$ by $z$. Shifting each finite sum
farther right in the respective variable gives the decay.

For each $d$, Cauchy--Schwarz over divisors costs a divisor bound.
For fixed $t,y,w,h,j$ the map $v\mapsto v'/j$ is injective with
$|v'/j|_K\ll VY_0/(W_0J_0)$. Enlarging the ranges of $c,v'/j$
and applying $\mathcal P_1(\alpha)$ gives
\begin{equation}\label{localsaving}
 \ll_*
 \frac{1}{W_0Y_0 H_0^2 J_0}
 \cdot J_0\frac{VY_0}{W_0 J_0}(C+N)N^\alpha .
\end{equation}
The numerator $J_0$ comes from $(n,j)=1$ in \eqref{pairprop}.
Minkowski's inequality and the decay of $\wh W$ justify the
integrations over the heights.

Since $VY_0/W_0\gg1$, \eqref{Nineq} bounds \eqref{localsaving}
by
\[
 \ll_* \frac{C^{1+\alpha}
             V^{1+(1+\alpha)/2}Y_0^{(1+\alpha)/2}}
      {W_0^{2+(1+\alpha)/2}H_0^2 J_0}.
\]
The sums over $h,w$ converge absolutely, and the sum of
$|j|_K^{-1}$ contributes at most a logarithm. Since $y\mid bt$,
the sum of $Y_0^{(1+\alpha)/2}$ is
$O_*((|b|_K T)^{(1+\alpha)/2})$. Summing over $t$, we obtain
\[
 \ll_* |b|_K^{(1+\alpha)/2} C^{1+\alpha}
                    (V T)^{1+(1+\alpha)/2}
       \ll_* |b|_K D^{1+\alpha}
\]
since $CV^2 T^3\ll D$ and $0\le\alpha\le1$.
Summing the dyadic ranges proves \eqref{onedshort}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Proof of the mean square estimate}

\begin{proof}[Proof of Theorem~\ref{wrongthm}]
We have $\mathcal P_2(1)$ trivially. Given $\mathcal P_2(\alpha)$
at $E=1$, Lemma~\ref{pairtrans} gives $\mathcal P_1(\alpha)$ for
all $E$. Apply the lemma to $J_2$ at $E=1$ and use
Lemma~\ref{pairshort} for $J_1$ in \eqref{pairrec}. This gives
\begin{align*}
 &\frac P A\left[
 |b|_K FL\left(\frac{A^2}{PFL}\right)^{1+\alpha}
   +\left(\frac A{FL}\right)^{2/3}
              \left(\frac{A^2}{PFL}\right)^{1/3}
 \right]\\
 &\hspace{18mm}\ll |b|_K A(A^2/P)^\alpha
                          + A^{1/3}P^{2/3},
\end{align*}
up to the factors in $\ll_*$. Balancing the first term against
the diagonal, we take $P=\max(D,A^{1+\beta})$ with
$\beta=\alpha/(1+\alpha)$. Including the diagonal gives
\[
          J_2(A,D,1;b)\ll_* |b|_K(D+A^{1+\beta}).
\]
Thus $\mathcal P_2(\beta)$ holds at $E=1$. Starting at $\alpha=1$
gives the exponents $1/2,1/3,\ldots$, so finitely many steps suffice
for each $\eps$. Apart from rapidly decreasing dyadic tails, the
parameters at each step are bounded by fixed powers of the preceding
ones. We can therefore choose the intermediate losses and seminorm
orders backwards. One more application of Lemma~\ref{pairtrans}
in each direction gives \eqref{wrongbound} for all $E$.
\end{proof}

\subsection{Averaging over prime cubes}

\begin{cor}\label{boostthm}
In the notation of Theorem~\ref{wrongthm},
\begin{equation}\label{boostj}
       J_i(A,D,E;b)\ll_* |b|_K E\big(D+A^{2/3}D^{1/3}\big),
                       \qquad i=1,2.
\end{equation}
\end{cor}
\begin{proof}
By Theorem~\ref{wrongthm} we may assume $L=(A/D)^{1/3}$ is large.
The prime ideal theorem gives $\gg L/\log(2L)$ primary primes
with $L\le|p|_K\le2L$. Replacing $d$ by $dp^3$ changes only
terms with $p\mid u$, which disappear. They are absent if $p\mid b$.
Otherwise writing $u=pv$ and using \eqref{twistmult} gives
$|p|_K^{-1/2} P_i(d,ep;A/|p|_K,b)$ up to a factor of absolute
value at most one. The weight on $v$ is $\theta(pv)$ and $ep$
enforces $(v,p)=1$. To use the common length $A/L$, apply Fourier
inversion in $\log(|p|_K/L)$ to the dilated weight on a slightly
larger interval. The $p$-factors have modulus one, the resulting
weight seminorms are integrable in the Fourier variable, and the
class weight takes only finitely many forms.

Both $(d,p)\mapsto dp^3$ and $(e,p)\mapsto ep$ have multiplicities
bounded by divisor functions. Squaring, summing over $d,e$ and
averaging over $p$ gives
\[
 J_i(A,D,E;b)
 \ll_* L^{-1}J_i(A,8DL^3,E;b)
              +L^{-2}J_i(A/L,D,2EL;b)
\]
with the corresponding uniform bounds on the right. By
\eqref{wrongbound} this is
\[
 \ll_* |b|_K E\{DL^2+A/L+D/L+A/L^2\}.
\]
Our choice of $L$ proves \eqref{boostj}.
\end{proof}

\section{Products away from the conductor}\label{sec:localize}

For a long product the functional equations reduce the problem to
a short dual sum. We first work on a conductor rectangle of size $Q$,
using $P$ for the length of the dual sum in this subsection.

\subsection{The dual sum on a conductor rectangle}

The next estimate also covers a unit conductor factor.
\begin{lem}\label{JtoS}
Let $M\ge J$ and $MJ\asymp Q$. On a smooth conductor
rectangle of dimensions $M,J$, we have, for $1\le P\le Q$
and $|c_r|\le\tau(r)$,
\begin{align}
 &\left|\sum_{\chi\ {\rm in\ the\ rectangle}}
 \Omega_\chi\epsilon_\chi^2\chi(H)
       \sum_{r\sim P}\frac{c_r\bar\chi(r)}{\sqrt{\Nm r}}\right|
 \ll_{H,\eps} Q^{1+\eps}(P/Q)^{1/6}. \label{JtoSeq}
\end{align}
Here $\Omega_\chi$ is a smooth function of the two normalized
conductor factors. The implied constant depends on finitely
many of its seminorms. We may also fix the local type at $3$.
\end{lem}
\begin{proof}
Apply the unit projection and \eqref{rootfac}, then separate the
weights by Fourier inversion. In the M\"obius inversion for
$(A,B)=1$ write $A=gu$, $B=gv$ with $g\sim G$. For $r=\la^h d$
with $d$ primary, terms with $(g,Hr)\ne1$ vanish. Up to class
characters at $3$, \eqref{twistmult} gives the factors
\[
    \GG(u)^2\bar\chi_u(d)\chi_u(gH'),\qquad
    \overline{\GG(v)^2}\chi_v(d)\bar\chi_v(gH'),
\]
where $H'$ is the primary part of $H$ away from $3$. We retain
all zeros at common primes. Applying \eqref{rootfac} before
M\"obius inversion uses root numbers only for primitive characters.

Apply Cauchy--Schwarz in $d,g$. Since $g\mapsto gH'$ is injective,
each mean square can be enlarged to all primary elements of norm
$O_H(G)$ in the second argument, with $|d|_K\ll P/3^h$ in the
first. Fourier inversion in $\log(|g|_K/G)$ fixes the lengths
at $M/G$ and $J/G$. Applying \eqref{boostj} with $b=1$ now gives,
up to $O_{H,\eps}(Q^\eps)$,
\[
 \frac{\sqrt Q}{G\sqrt P}\,G
  \sqrt{\big(P+(M/G)^{2/3}P^{1/3}\big)
             \big(P+(J/G)^{2/3}P^{1/3}\big)}.
\]
Dividing by $Q$, squaring and using $G\ge1$ gives the bound
\begin{equation}\label{finaldualerror}
  \frac P Q+\frac{(M^{2/3}+J^{2/3})P^{1/3}}Q+
        (QP)^{-1/3}\ll (P/Q)^{1/3}.
\end{equation}
Here $M,J\ll Q$ and $1\le P\le Q$. Summing over $G,h$ costs
at most a power of $\log(2Q)$, proving \eqref{JtoSeq}.
\end{proof}

\begin{thm}\label{dualone}
Let $H$ be fixed and $0<\rho<1$. For $W,\Omega\in
C_c^\infty(0,\infty)$, there exists $\delta=\delta(\rho)>0$
such that, uniformly for $1\le P\le Q^\rho$ and intervals
$\mathcal I\subset[Q/2,2Q]$, we have
\begin{equation}\label{dualcoeff}
 \sum_{q_\chi\in\mathcal I}\epsilon_\chi^2\chi(H)\Omega(q_\chi/Q)
 \sum_r\frac{\tau(r)\bar\chi(r)}{\sqrt{\Nm r}}W(\Nm r/P)
       \ll_{H,\rho,W,\Omega} Q^{1-\delta}.
\end{equation}
The same estimate holds for a smooth weight in both normalized
variables, with the implied constant depending on finitely
many seminorms.
\end{thm}
\begin{proof}
Smooth the endpoints of $\mathcal I$ over $\Delta Q$, where
$\Delta=Q^{-\eta}$. A smooth dyadic partition of the conductor
factors and Lemma~\ref{JtoS} give
$O_{H,\eps}(Q^{1+\eps-(1-\rho)/6}\Delta^{-C})$. If $B$ has the
longer range, conjugate the sum and replace $\chi$ by $\bar\chi$.
This interchanges $A,B$ and conjugates the local type, coefficients
and weights, preserving the bound since
$\epsilon_{\bar\chi}=\overline{\epsilon_\chi}$.
By Lemma~\ref{thin} the endpoint error is
\[
 \ll Q^{1+\eps}
       (Q^{-\eta}+Q^{-(1-\rho)/2+\eta})^{1/2}.
\]
Taking $\eps=(1-\rho)/24$ in the smooth estimate fixes $C$.
Choose $0<\eta<\min(1/4,(1-\rho)/(24(C+1)))$ and use
$\eps<\eta/4$ at the endpoints. Both estimates save a fixed power
of $Q$. For a joint weight, Fourier inversion in the logarithms
separates the variables, and Fourier decay absorbs the polynomial
growth in the frequencies.
\end{proof}

\subsection{The two outer ranges}\label{sec:outer}

We return to the original product $r=mn$ and write $\Nm r\asymp P$.
We allow the shifted divisor coefficients of Section~\ref{sec:edgeweight}
so that the same estimates will apply to the moment with two shifts.
For $\boldsymbol\nu=(\nu_1,\nu_2)$ write $s_i=\half+\nu_i$,
$h=(\nu_1+\nu_2)/2$ and recall that
\[
 \tau_{\boldsymbol\nu}(r)=
    \sum_{mn=r}(\Nm m)^{-\nu_1}(\Nm n)^{-\nu_2}.
\]
For $P\ge1$ and $W\in C_c^\infty(0,\infty)$, put
\begin{equation}\label{annulardef}
 \mathscr N_H(P,X;\boldsymbol\nu,W,\Phi)=
 \sum_{Hr\notin\cube}
   \frac{\tau_{\boldsymbol\nu}(r) A_{Hr}(X;\Phi)}{\sqrt{\Nm r}}
                     W(\Nm r/P).
\end{equation}

\begin{prop}\label{outer}
Fix $0<a<1/6$. There are $\eta,\delta>0$ and an integer $k$ such that
for $|\Rea\nu_i|\le\eta$ and either choice of $\Phi$,
\begin{equation}\label{outerbound}
 P^{\Rea h}|\mathscr N_H(P,X;\boldsymbol\nu,W,\Phi)|
 \ll \|W\|_k X^{1-\delta}\min(P/X,X/P)^\delta
\end{equation}
whenever $1\le P\le X^{1-a}$ or $P\ge X^{1+a}$. The implied constant
may depend on $a,H,\Phi$, a fixed compact support for $W$ and
a compact range for the imaginary parts of the shifts.
\end{prop}
\begin{proof}
Suppress $\|W\|_k$ and take $\eta\le1/48$ initially. For $1\le P\le X^3$
we have $\min(P/X,X/P)\ge X^{-2}$, so any fixed power saving over $X$
on the left suffices on reducing $\delta$.

\smallskip\noindent\emph{Short products.}
For $P\le X^{1-a}$ apply \eqref{smoothforward} with
$|\tau_{\boldsymbol\nu}(r)|\le\tau(r)(\Nm r)^\eta$ in the smooth
case and the shifted estimate following \eqref{retainedtwo} in the
sharp case. The shifts and normalization cost $O(P^{2\eta})$, giving
$P^{\Rea h}|\mathscr N_H|\ll_\eps X^{1-a/8+2\eta+\eps}$.
Take $\eta,\eps$ sufficiently small in terms of $a$.

\smallskip\noindent\emph{Long products.}
For $P\ge X^{1+a}$ restore the cubes at a cost of
$O_{H,\Phi}(X\log(3X)P^{-1/8+2\eta})$ after normalization,
by \eqref{sumcub}. Mellin inversion of $W$, a shift from
$\Rea z=1$ to $-1$ and the two functional equations give
\begin{align}
 \sum_r\frac{\tau_{\boldsymbol\nu}(r)\chi(r)}{\sqrt{\Nm r}}
                     W(\Nm r/P)
  &=\epsilon_\chi^2 q_\chi^{-2h}
      \sum_r\frac{\tau_{-\boldsymbol\nu}(r)\bar\chi(r)}{\sqrt{\Nm r}}
                  W_{\boldsymbol\nu}^\vee(P\Nm r/q_\chi^2),
                                                    \label{Wshift}\\
 W_{\boldsymbol\nu}^\vee(y)
  &=\av1 \wh W(-z)
       \prod_{j=1}^2\frac{\ga(z-\nu_j)}{\ga(\nu_j-z)}
                      y^{-z}\dd z ,\notag
\end{align}
since both $L$-functions are entire. Moving the last line to
$\Rea z=-1/4$ for $y\le1$ and to the right otherwise, we obtain
by Stirling's formula
\[
 (y\partial_y)^i W_{\boldsymbol\nu}^\vee(y)
       \ll_{i,j} \|W\|_{k(i,j)} y^{1/4}(1+y)^{-j}
       \qquad(i,j\ge0).
\]

For $X^{1+a}\le P\le X^3$ and $q_\chi\asymp Q\ll_\Phi X$ the dual
length is $Q^2/P\ll_\Phi Q^{1-a}$. Take $\rho=1-a/2$ in
Theorem~\ref{dualone}. Before normalization each dyadic interval
of length $P'\le Q^\rho$ contributes $O(Q^{1-\delta_0+2\eta}(P')^\eta)$
for some fixed $0<\delta_0<1/2$. Indeed $q_\chi^{-2h}\ll Q^{2\eta}$,
\eqref{JtoSeq} needs only a divisor bound, and in Lemma~\ref{thin}
we extract $O((P')^\eta)$ from the powers of the lengths as after
\eqref{retainedtwo}. The remaining normalized powers have bounded
seminorms, so $\delta_0$ is independent of $\eta$. For $P'>Q^\rho$
the argument of $W_{\boldsymbol\nu}^\vee$ is
$\gg_\Phi Q^{a/2}(P'/Q^\rho)$. Its rapid decay and the trivial
character count give $O(Q^{-2})$ for the whole tail. Summing over
$P'$ and $Q$ and using $P^{\Rea h}\le X^{3\eta}$ gives
$O(X^{1-\delta_0+6\eta}\log(3X))$, sufficient for small $\eta$.

For $P>X^3$ we take absolute values in \eqref{Wshift}
and use $W_{\boldsymbol\nu}^\vee(y)\ll y^{-2}$.
Including the factor $P^{\Rea h}$, we bound the contribution by
\[
  O\big(X\log(3X) X^{2\eta}P^\eta(X^2/P)^2\big)
                 \ll X\log(3X)P^{-2/3+5\eta/3}.
\]
Together with the cube bound this gives \eqref{outerbound} for
$P>X^3$ on choosing $\delta$ sufficiently small.
\end{proof}

\subsection{Localization of the noncube sum}
Choose $\Omega_0\in C^\infty([0,\infty))$ equal to one on $[0,1]$
and zero on $[2,\infty)$, with $0\le\Omega_0\le1$. Set
\[
 \phi(y)=\Omega_0(y)-\Omega_0(2y),\qquad
 W_{P,Y}(y)=\phi(y)V(Py/Y).
\]
Then $\sum_{j\ge0}\phi(y/2^j)=1$ for $y\ge1$. The functions
$W_{P,Y}$ have support in $[1/2,2]$ and uniformly bounded
seminorms for all $P,Y>0$, by the line shifts in \eqref{decay}.
Consequently \eqref{noncubes} gives
\begin{equation}\label{partition}
 \rH(X;\Phi,Y)=
 \sum_{P=2^j,\,j\ge0}\mathscr N_H(P,X;\mathbf0,W_{P,Y},\Phi).
\end{equation}
The sum converges absolutely for fixed $Y$ by the decay of $V$.
Fix $0<a<1/6$. By Proposition~\ref{outer}, the terms with $P\le X^{1-a}$ or
$P\ge X^{1+a}$ contribute $O_{H,\Phi,a}(X^{1-\delta})$ uniformly
in $Y$, since the factor $\min(P/X,X/P)^\delta$ is summable
over dyadic $P$. It remains to obtain cancellation for
$X^{1-a}<P<X^{1+a}$.

\section{Estimates involving one cubic Gauss sum}\label{sec:skew}

We now write $r=mn$ and separate the lengths of the two factors.
When one length is sufficiently large we apply the functional
equation in that variable alone. The resulting single root number
leads to a Gauss sum with the conjugate twist. This estimate will
provide the starting point for the integration in
Section~\ref{sec:newrect}.

\subsection{A mean square with the conjugate twist}

We conjugate $\chi_u(z)$ in \eqref{wrongP} for $i=e=1$.
The estimate below occurs up to factors $(UZ|b|_K)^\eps$
in \cite[Section 18]{fusion}. We give the proof to exhibit
the change in the residue.

\begin{lem}\label{rightmean}
For $U,Z\ge1$, any $b$ prime to $3$ and any bounded class
function $\theta$ as in \eqref{wrongP}, put
\[
  F_U(z;b)=\frac1{\sqrt U}\sum_{(u,b)=1}
        \theta(u)\GG(u)\bar\chi_u(z)W(|u|_K/U).
\]
Then, for some $k=k(\eps)$,
\begin{equation}\label{rightmeanbd}
  \sum_{|z|_K\le Z}|F_U(z;b)|^2
  \ll_\eps (UZ|b|_K)^\eps\|W\|_k^2
                    \big[Z+(UZ)^{2/3}\big].
\end{equation}
Here $z$ runs over primary elements. We may replace $z$ by
$a z$ for fixed primary $a$, at the expense of a fixed
power of $|a|_K$.
\end{lem}
\begin{proof}
Write $z=c^2vt^3$ with $cv$ squarefree and dyadic lengths
$C,V,T$, so $C^2VT^3\ll Z$. Expand $\theta$ in class characters
$u\mapsto\bar\chi_u(\xi)$, where $\xi$ is a unit times a bounded
power of $\lambda$. For each such character the Gauss series has
argument $\xi c^2v$, with the moduli restricted to be prime to $bcvt$. By the local calculation in the proof of Lemma~\ref{pairshort}
the residue vanishes unless $c=1$, when its contribution to the
mean square is $\ll_* U^{2/3}V^{2/3}T\ll_* (UZ)^{2/3}$.

For the integrals use the notation of \eqref{Nineq}.
Fix $c,t$, $w\mid v$, squarefree $y\mid bt$ prime to $cv$,
$h\mid c$ and $j\mid(v/w)y$. Write $W_0,Y_0,H_0,J_0$ for the
norms of $w,y,h,j$, respectively, and put $L=VY_0/W_0\gg1$. The map $v\mapsto(v/w)y/j$ is injective
with squarefree values of norm $O(L/J_0)$. Apart from a rapidly
decreasing tail, the normalized modulus sum has length
$N\ll C\sqrt L/(H_0^3J_0^2)$. Apply Heath-Brown's cubic large
sieve in $(v/w)y/j$, including $\chi_n(c)$ and $(n,j)=1$ in the
coefficients. Their squared norm is bounded up to small powers
and polynomial growth in the height. In place of
\eqref{localsaving} this gives
\[
 \ll_* \frac{L/J_0+N+(LN/J_0)^{2/3}}{W_0Y_0H_0^2 J_0}
       \ll_* \frac{CV}{W_0^2 H_0^2 J_0^2}.
\]
The sums over $w,h,j$ converge absolutely and $y$ has at most
$\tau(bt)$ choices. Summing over $c,t$ gives $O_*(C^2VT)=O_*(Z)$.
For the last assertion enlarge the range using injectivity
of $z\mapsto az$.
\end{proof}

\subsection{Conductor and polynomial lengths}

Fix the local type at $\la$ and order the conductor lengths
$M\ge J\ge1$, allowing either orientation of $A,B$. Then
$q_\chi\asymp Q=MJ$. For $U,V\ge1$ put
\begin{equation}\label{defbox}
  S_+(M,J;U,V)=\sum_{\chi}\sum_{Hmn\notin\cube}
       \frac{\chi(Hmn)}{\sqrt{\Nm(mn)}}
       \mathcal W\left(\frac{\Nm A}{M},\frac{\Nm B}{J},
                        \frac{\Nm m}U,\frac{\Nm n}V\right)
\end{equation}
where $\mathcal W$ is smooth with support on a fixed compact
rectangle in $(0,\infty)^4$ and $\chi$ runs over primitive characters
of the given local type. We suppress $H$, $\mathcal W$ and the
orientation, and write $S_{\rm all}$ when the cubes are included.

\subsection{Reflection of the longer polynomial}

\begin{prop}\label{polyimb}
Let $U\ge V\ge 1$, with $U$ bounded by a fixed power of $Q$.
With the notation of \eqref{defbox},
\begin{equation}\label{singlepoly}
 |S_{\rm all}|\ll_{H,\eps}\|\mathcal W\|_k \frac{Q^{1+\eps}}{\sqrt{UV}}
       \big(V+Q^{1/3}V^{1/3}+M^{1/3}V^{2/3}\big).
\end{equation}
\end{prop}

\begin{proof}
Applying \eqref{rawFE} to the $m$-sum gives $\epsilon_\chi$ and a
dual sum of effective length $U_0\asymp Q/U$. For a smooth dyadic
weight $W$ we retain $(\Nm m')^{-1/2}$ and get the dual weight
\[
     \av1 \wh W(-z)
        \frac{\Gamma(1/2+z)}{\Gamma(1/2-z)}
        \left(\frac{\Nm m'\,U}{c_K q_\chi}\right)^{-z}
                    \dd z
\]
with $c_K=3/(2\pi)^2$. In $y=\Nm m'\,U/(c_Kq_\chi)$ the integral
and its logarithmic derivatives are $O(y^{1/4})$ at zero and decay
rapidly at infinity. On dyadic intervals of length $E_0\ge1$ we
can thus normalize by $E_0^{-1/2}$ and separate all variables by
Fourier inversion. The original weight seminorms absorb polynomial
growth in the frequencies.

As in Lemma~\ref{JtoS}, apply \eqref{rootfac}, expand the unit
condition and impose $(A,B)=1$ by M\"obius inversion. Write
$A=gu$, $B=gv$ with $|g|_K\asymp G$, and let $d,e$ be the primary
parts of $n,m'$. Up to fixed class characters and bounded factors
independent of $u,v$, the coefficients are
\[
     \GG(u)\chi_u(H'd)\bar\chi_u(ge),\qquad
     \overline{\GG(v)}\bar\chi_v(H'd)\chi_v(ge),
\]
where $H'$ is the primary part of $H$. By \eqref{twistmult}
the argument $g$ retains the zeros at primes dividing $g$.
Terms with $(g,Hnm')\ne1$ vanish before separation. The other
orientation interchanges the polynomials.

Apply Cauchy--Schwarz in $g,d,e$. Since $(g,e)\mapsto ge$ has
multiplicity at most $\tau(ge)$ and $d\mapsto H'd$ is injective,
\eqref{boostj} with outer lengths $O_H(V)$ and $O(GE_0)$ gives,
up to $O_{H,\eps}(Q^\eps)$ and the weight seminorms,
\[
 \frac{\sqrt Q}{G\sqrt{V E_0}}\,G E_0
   \sqrt{\big(V+(M/G)^{2/3}V^{1/3}\big)
         \big(V+(J/G)^{2/3}V^{1/3}\big)}.
 \]
Summing the factor $\sqrt{E_0/V}$ against the dual weight
gives $O(\sqrt{Q/(UV)})$, also when $U_0<1$ by rapid decay.
Expanding the product under the square root and using $J\le M$
gives \eqref{singlepoly}. The powers of $\la$ and the remaining
dyadic intervals contribute at most a factor $O_\eps(Q^\eps)$.
\end{proof}

For $UV\asymp Q$ write $M=Q^{1/2}e^x$, $V=Q^{1/2}e^{-y}$,
so $x,y\ge-O(1)$. After division by $Q$ the three terms in
\eqref{singlepoly} are $e^{-y}$, $e^{-y/3}$ and $e^{(x-2y)/3}$
up to $O(Q^\eps)$ and the weight seminorm. Hence we save a power
when $2y-x\ge\delta\log Q$ for fixed $\delta>0$. We use this
initial bound when integrating in the logarithm of the length ratio.

\section{A fourth moment and weights of mean zero}\label{sec:fourth}

To reach comparable lengths from Proposition~\ref{polyimb}, we vary
their ratio at fixed product. The differentiated weight has mean
zero on each curve of constant product, cancelling a double residue
in the mean square. We prove a fourth moment bound with logarithmic
loss by two applications of Poisson summation, retaining a fixed
Gauss sum twist in the first and restricting the ordinary sum to
multiples of a fixed square in the second. An exact functional
equation gives uniformity in the length.

\subsection{Statement of the estimates}

For primary $d$ and a primary class character $\theta$ modulo $9$
put $\xi_{d,\theta}(n)=\theta(n)\chi_n(d)$. This ray class character
on ideals prime to $3d$ is extended by zero at primes dividing $d$.
The inducing primitive character $\xi_{d,\theta}^*$ has conductor
away from $3$ equal to the product of primes $\pp$ with
$3\nmid v_\pp(d)$. For cubefree $d$ the two characters thus agree
on all ideals prime to $3$. A superscript $\circ$ excludes the
principal primitive character. For smooth $w$ of fixed compact
support in $(0,\infty)$ write
\[
     P(w;L,\xi)=L^{-1/2}\sum_n \xi(n)w(|n|_K/L)
\]
where $n$ runs over primary generators. For
$W\in C_c^\infty((0,\infty)^2)$ we consider the condition
\begin{equation}\label{ratiozero}
             \int_0^\infty W(y,t/y)\frac{\dd y}{y}=0
                    \qquad(t>0).
\end{equation}
Independent dilations in the two variables and multiplication
by a smooth function of their product preserve \eqref{ratiozero}.
Let $R=MN$, where $M\ge N\ge1$ up to fixed factors. We define
\begin{align}
 \mathfrak A(d)&=\frac1{\sqrt R}
    \sum_{(mn,b)=1}\mu^2(mn)\theta(mn)\chi_{mn}(d)
          W(|m|_K/M,|n|_K/N),\notag\\
 \mathfrak B(d)&=\frac1{\sqrt R}
    \sum_{(mn,b)=1}\GG(mn)\theta(mn)\bar\chi_{mn}(d)
          W(|m|_K/M,|n|_K/N).\label{ABfour}
\end{align}
Here $m,n$ are primary and $(b,3)=1$. Write $A(R,M,D)$ and
$B(R,M,D)$ for the sums of $|\mathfrak A(d)|^2$ and
$|\mathfrak B(d)|^2$ over $|d|_K\le D$, including principal
characters and suppressing $W,b,\theta$.

For an ideal $v$ write $v_{[2]}=\prod_{\pp}\pp^{\lfloor
v_\pp(v)/2\rfloor}$, and put
\[
 \mathcal H_a(v)=\prod_{\pp\mid v}(1+a/\sqrt{\Nm\pp})^a,
 \qquad \mathcal L(x)=\log(3x)\quad (x\ge1).
\]
The constants $a,C$ may increase from line to line. We often use
\begin{equation}\label{logcost}
 \sum_{|v|_K\le V}\tau(v)^a\mathcal H_a(v)
                     \ll_a V\mathcal L(V)^{C_a}.
\end{equation}
At $s=1+1/\mathcal L(V)$ the linear Euler terms are
$O_a((\Nm\pp)^{-s})$ and the higher terms are absolutely summable.
The bound also covers ordered factorizations of any fixed length.

\begin{thm}\label{logfour}
Fix $a_0\ge0$ and the compact supports of the weights.
There exist constants $a,C,k$ such that
\begin{equation}\label{fourlog}
 \sum_{\substack{|d|_K\le D\\d\ {\rm cubefree}}}^{\circ}
   \tau(d_{[2]})^{a_0}|P(w;L,\xi_{d,\theta})|^4
    \ll \|w\|_k^4 D\mathcal L(D)^C
                         \qquad(L>0).
\end{equation}
For $W$ satisfying \eqref{ratiozero}, let the symbol
$\ll_\circ$ absorb a factor
$\|W\|_k^2\mathcal H_a(b)\mathcal L(RD)^C$.
Then
\begin{align}
 \sum_{|d|_K\le D}\tau(d_{[2]})^{a_0}|\mathfrak A(d)|^2
     &\ll_\circ D+M D^{1/3},\label{Afinal}\\
 B(R,M,D)&\ll_\circ D+R^{2/3}D^{1/3}
       +M D^{1/3}+M D^{2/3}R^{-1/3} .\label{Bfinal}
\end{align}
\end{thm}

\subsection{Weights adapted to the functional equation}

For $t\in\R$ we put $T=2+|t|$, $c_K=3/(2\pi)^2$ and define
\begin{align*}
 K_t(z)&=e^{(z-it)^2}T^{-z}
                  \frac{\Gamma(1/2+z)}{|\Gamma(1/2+it)|},
 &w_t(y)&=\av0 K_t(z)y^{-z}\dd z,\\
 \mathcal P_\xi(L,t)&=\sum_{\mathfrak n}
       \frac{\xi(\mathfrak n)}{\sqrt{\Nm\mathfrak n}}\,
                          w_t(\Nm\mathfrak n/L).
\end{align*}
The last sum runs over all nonzero integral ideals. For
a nonprincipal primitive character $\xi$ of conductor norm $q$,
the functional equation gives
\begin{equation}\label{exactreflect}
 \mathcal P_\xi(L,t)=\epsilon_\xi\,
              \overline{\mathcal P_\xi(c_K q T^2/L,t)} .
\end{equation}
Indeed, applying the functional equation to
$\Gamma(1/2+z)L(1/2+z,\xi)$ and replacing $z$ by $-z$ gives
$K_{-t}(z)$ and the length in \eqref{exactreflect}. The Gaussian
justifies the shifts. Moving to $\Rea z=-1/4$ and $\Rea z=B$
and applying Stirling's formula near height $t$ bounds
$y^{it}w_t(y)$ and each fixed logarithmic derivative by
$O_B(\min(y^{1/4},y^{-B}))$ uniformly in $t$.

Increasing $a_0$ if necessary, assume $a_0\ge10$. For $b_1,b_2\ge3$
to be chosen later and $0<\rho<1$ put
\begin{align*}
 \mathcal E(D,T)&=\mathcal L(D)^{b_1}
                      T^{b_2}(1+\rho D)^2,\\
 \mathcal K&=\sup_{\substack{D\ge1,\ x\ge0\\t\in\R,\ \theta}}
 \frac{1}{D\mathcal E(D,T)}
 \sum_{\substack{|d|_K\le D\\d\ {\rm cubefree}}}^{\circ}
   \tau(d_{[2]})^{a_0}
 \left|\mathcal P_{\xi_{d,\theta}^*}
               (\sqrt{c_Kq}\,T e^{-x},t)\right|^4 .
\end{align*}
Here $q$ is the conductor norm of $\xi_{d,\theta}^*$.
By \eqref{exactreflect} allowing all $x\in\R$ leaves the supremum
unchanged. For $x\ge0$ we have length $O(\sqrt D T)$ since
$q\ll D$. The bounds for $w_t$ give $\mathcal P_\xi(L,t)\ll\sqrt L$
for all $L>0$, so \eqref{logcost} and the factor $(1+\rho D)^2$
make $\mathcal K$ finite for fixed $\rho$. We seek a uniform bound.

For smooth $V$ supported on a fixed compact subinterval of
$(0,\infty)$ we claim
\begin{equation}\label{mellinframe}
 \begin{aligned}
    y^{-it}V(y)&=\int_{\R^2}c(s,v)w_s(ye^{-v})\,\dd s\dd v,\\
    |c(s,v)|&\ll_N \|V\|_{k(N)}(1+|s-t|)^{-N}e^{-|v|}.
 \end{aligned}
\end{equation}
We define $c(s,v)$ by its Fourier transform in $v$,
\[
    \int_\R c(s,v)e^{iuv}\dd v=
    \frac{\widehat V(i(u-t))e^{-2(u-s)^2}}
                {K_s(iu)\int_{\R}e^{-2r^2}\dd r}.
\]
To obtain the decay needed for summation over ideals, shift the
inverse Fourier integral to $\Ima u=-\operatorname{sgn}(v)$.
We cross no poles since $1/K_s(iu)$ is entire. For $u=r+i\sigma$,
$|\sigma|\le1$, Stirling's formula gives
\[
  (2+|s|)^{-\sigma}
  \frac{|\Gamma(1/2+is)|}{|\Gamma(1/2-\sigma+ir)|}
  \ll (1+|r-s|)e^{\pi|r-s|/2},
\]
using the entire reciprocal gamma function at poles of the
denominator. The remaining Gaussian is $O(e^{-(r-s)^2})$ and
$\widehat V(i(u-t))$ decays rapidly in $r-t$ throughout the strip.
Since $|e^{-iuv}|=e^{-|v|}$ on the shifted line, integration
in $r$ gives the asserted bound.

Inserting the integral for $w_s$ and integrating first in $v$,
then in $s$, recovers $\widehat V(i(u-t))$ on $\Rea z=0$.
The preceding bounds and the Gaussian in $K_s(iu)$ justify the
interchanges. Mellin inversion gives \eqref{mellinframe}. Moreover,
\[
  \sum_{\mathfrak n}(\Nm\mathfrak n)^{-1/2}
   |w_s(\Nm\mathfrak n/(Le^v))|\ll \sqrt L e^{v/2}
\]
uniformly in $s$. The integrability of $e^{v/2-|v|}$ thus permits
absolute interchange of the ideal sum and \eqref{mellinframe}.

For $L>0$ and $w(y)=y^{-it}V(y)$ we deduce
\begin{equation}\label{framebd}
 \sum_{\substack{|d|_K\le D\\ d\ {\rm cubefree}}}^{\circ}
   \tau(d_{[2]})^{a_0}|P(w;L,\xi_{d,\theta})|^4
      \ll \|V\|_k^4\mathcal K D\mathcal E(D,T)\mathcal L(D)^C .
\end{equation}
Apply \eqref{mellinframe} to $y^{1/2}V(y)$ to match the
normalization of $P$. For cubefree $d$ only the Euler factor
at $\la$ may need removal. With $\xi=\xi_{d,\theta}^*$ we get
\[
 \mathcal P_\xi(Le^v,s)
 -\frac{\xi(\la)}{\sqrt3}\mathcal P_\xi(Le^v/3,s).
\]
For $q\asymp q_0$ substitute $v=v'+\tfrac12\log(q/q_0)$.
Both lengths are now multiples of $\sqrt{c_Kq}(2+|s|)$ with
multipliers independent of $d$. The bounded translation preserves
the density bound in \eqref{mellinframe} with $v'$ in place of $v$.
Minkowski's inequality and the definition of $\mathcal K$ give
\eqref{framebd} after summing the $O(\mathcal L(D))$ dyadic
$q$-ranges. For large $N$ the decay absorbs
$((2+|s|)/T)^{b_2}\le(1+|s-t|)^{b_2}$.

For $1\le Z\le C_1 2^iD$, $i\ge0$, we also use
\[
    \mathcal E(Z,T)\ll_{C_1,b_1}
           2^{2i}(1+i)^{b_1}\mathcal E(D,T)
\]
uniformly in $\rho$. No derivative order or exponent of
a logarithmic loss will depend on $\rho$.

\subsection{A weighted mean square of the ordinary polynomial}

In the next three subsections the weights are $(xy)^{-it}W(x,y)$,
with $W$ satisfying \eqref{ratiozero} and of bounded seminorms on
a fixed compact rectangle. We let $\ll_{\log}$ absorb a fixed
power of the logarithm of three times the largest of $R,D,T$ and
the other lengths, independently of $b$. This exponent and $C_0$
in $T^{C_0}$ are independent of $b_1,b_2,\rho$, though implied
constants may depend on $b_1,b_2$.

We first deduce from \eqref{framebd} that
\begin{align}
 \sum_{|z|_K\le Z}\tau(z_{[2]})^{a_0}|\mathfrak A(z)|^2
 &\ll_{\log}\mathcal H_a(b)
  \left\{\mathcal K\mathcal E(Z,T) Z
                       +T^{C_0} M Z^{1/3}\right\}.
 \label{Awithw}
\end{align}
Write $z=du^3$ with $d$ cubefree, so
$\tau(z_{[2]})\le\tau(d_{[2]})\tau(u)^2$. For nonprincipal
characters we impose squarefreeness of $mn$ by multiplying the
two Dirichlet series of $\xi_{d,\theta}$ over primary ideals
by the Euler product with factors $(1+X+Y)(1-X)(1-Y)$ at
$\pp\nmid3bu$ and $(1-X)(1-Y)$ at $\pp\mid bu$, where
$X=\xi_{d,\theta}(\pp)(\Nm\pp)^{-s_1}$ and
$Y=\xi_{d,\theta}(\pp)(\Nm\pp)^{-s_2}$. There are no linear
terms away from $3bu$. Hence for
$\Rea s_1=\Rea s_2=1/2+1/\mathcal L(2R)$ the sum of absolute
convolution coefficients with their norm weights is
$\ll\mathcal H_a(bu)\mathcal L(2R)^{C_0}$. On the support of
$W$ returning to real parts $1/2$ costs a bounded factor.

Each convolution term dilates both lengths and its $d$-factors
have modulus at most one. Separate $W$ by Fourier inversion,
apply Cauchy--Schwarz to the two polynomials and use \eqref{framebd}
with $D=Z/|u|_K^3$. Fourier decay absorbs polynomial growth in the
shifts of $t$, and $|u|_K^{-3}$ gives absolute convergence over $u$.

For the principal character $d=1$ and $\theta=1$. In the double
Mellin integral for the two zeta functions and the Euler product,
shift both lines to real part $1/2+1/(10\mathcal L(2R))$.
The double residue at $(1,1)$ vanishes by
$\widehat W(1-it,1-it)=0$ from \eqref{ratiozero}. After normalization
the length factors are $O(\sqrt M)$ in the single residues and
bounded in the remaining integral. Polynomial growth of $\zeta_K$
gives the individual bound $\ll_{\log}T^{C_0}\mathcal H_a(bu)\sqrt M$.
Squaring and applying \eqref{logcost} for $|u|_K\le Z^{1/3}$
proves \eqref{Awithw}.

\subsection{A fixed twist in the Gauss polynomial}

For primary $c$ of norm $C$ let $B_c(Y,M',H)$ be the sum of
$|\mathfrak B(c^2d)|^2$ over $|d|_K\le H$ for lengths $M'$ and
$Y/M'$, with $M'\ge Y/M'$.
Here $H$ is real. Fix $D\ge1$ and put $E_*=\mathcal K\mathcal E(D,T)$.
For $\Lambda\ge1$ and $Y/\Lambda\ll D$ we claim
\begin{align}
 B_c(Y,M',H)\ll_{\log}\mathcal H_a(b)\big\{&
 H+(\Lambda^{2/3}+E_*\Lambda^{-1/3})(YC)^{2/3}H^{1/3}
 \notag\\[-1mm]
 &+T^{C_0} M'\big(\Lambda^{1/3}H^{1/3}C^{2/3}
                         +H^{2/3}Y^{-1/3}C^{1/3}\big)\big\}.
 \label{Bcbd}
\end{align}
If more generally $Y/\Lambda\ll 2^iD$, $i\ge0$, we allow an
additional factor $O(2^{2i}(1+i)^{b_1})$ in the term containing
$E_*$.

We first prove that for $P\ge\max(H,\Lambda YC)$,
\begin{align}
 B_c(Y,M',H)
 \ll_{\log}\mathcal H_a(b)\big\{P+E_* YC
                    + T^{C_0}M' P^{2/3}Y^{-1/3} C^{1/3}\big\}.
 \label{Bcraw}
\end{align}
As in the proof of Lemma~\ref{pairtrans}, majorize by a full lattice sum with
nonnegative radial weight $\Psi(\Nm d/P)$. Expanding the square,
write the squarefree products as $fu_1,fu_2$ with $(u_1,u_2)=1$.
Both must be prime to $c$. For each product $v$ the sum of the
coefficients over its factorizations is $O(\tau(v))$, so the
diagonal contributes $O_{\log}(P)$ by \eqref{logcost}.

Off the diagonal the character away from $f$ is primitive modulo
$u_1u_2$. Remove $(d,f)=1$ by writing $d=lx$ and summing over
$l\mid f$ with weight $\mu(l)$. In Poisson summation over $x$
the zero frequency vanishes and $h\ne0$ gives the factor
\begin{equation}\label{fourthscalar}
     \frac{P}{Y |l|_K \sqrt{|u_1u_2|_K}}\,
       \Psi^\natural\!\left(\frac{P\Nm h}{|l u_1u_2|_K}\right).
\end{equation}
At $u_1$ the original factor $\bar\chi_{u_1}(f)\GG(u_1)$
combines with $\overline{\GG(u_1)}$ from the transform.
As in \eqref{pairscl}, up to class characters at $3$ this leaves
\begin{equation}\label{BAphase}
 \chi_{u_1}(c h f^2 l^2)=\chi_{u_1}\big(c h l(f/l)^2\big).
\end{equation}
The conjugate factor at $u_2$ likewise retains the zeros at
primes dividing $c$.

Impose $(u_1,u_2)=1$ by M\"obius inversion as in
the proof of Lemma~\ref{pairtrans}, writing $u_i=kv_i$. The extra pair
$u_1=u_2=1$ contributes $O_{\log}(1)$ since $|f|_K\asymp Y$
and the radial transform has absolute sum $O(|l|_K/P)$ over
$h\ne0$. The $k$-factor in the product of the two symbols
in \eqref{BAphase} has modulus at most one. For $|f|_K\asymp F$,
$|l|_K\asymp L$, $|k|_K\asymp K$ the new product lengths are
comparable to $Y'=Y/(FK)$. Normalization introduces $Y'$, leaving
$O(P/(YLK))$ from \eqref{fourthscalar}.

Fix $l,k$ and let $z$ be the primary part of $chl(f/l)^2$.
Then $\Nm h\ll LY^2/(PF^2)$ and $|z|_K\ll Y^2C/P$, with rapid
decay on dyadic enlargements by $2^j$. The unit and $\lambda$-power
in $h$ give finitely many class characters, with logarithmically
many possible powers in the enlarged range.

Distribute the primes of $fk$ between the factors of each product.
The weight is a dilate of $W$ and the larger length is $O(M')$.
The zeros in \eqref{BAphase} enforce coprimality with $f$, leaving
only $(v_i,bk)=1$ to impose. For fixed $l,k$ the number of
representations of $z$, including both factorizations, is
\[
             \ll_{\log} \tau(lk)^2\tau(z_{[2]})^3.
\]
Indeed $f/l\mid z_{[2]}$, and each such divisor admits at most
$\tau(z_{[2]})$ factorizations on each side of the square.

We separate weights preserving \eqref{ratiozero} as follows,
also for use in the next subsection. First extract $(xy)^{-it}$,
which dilation changes only by a scalar of modulus one. Group
the two new lengths on each side dyadically. Within each group
apply Fourier inversion in the \emph{dilation parameters}, with
a smooth cutoff on a slightly larger rectangle. Each Fourier
coefficient is an integral of dilates of $W$, hence satisfies
\eqref{ratiozero}. For the radial weight and norm factors in
\eqref{fourthscalar}, invert in the logarithms of the normalized
product norms. The new factors depend only on the product on
each side, again preserving \eqref{ratiozero}.

With the oscillation removed, the Fourier densities decay rapidly
even after any fixed number of weight derivatives. Cauchy--Schwarz
thus gives mean squares with weights independent of the representation
of $z$, and all polynomial growth in the frequencies is integrable.
Radial decay absorbs the factor $O(2^{3j}(1+j)^{b_1})$ in
\eqref{Awithw} for the enlarged $z$-range. If the initial range
is empty, start at the first nonempty dyadic interval.

Multiply \eqref{Awithw} by $P/(YLK)$ and sum over $l,k$ by
\eqref{logcost}. Since $Y^2C/P\le Y/\Lambda$, the $\mathcal K$-term
is $O_{\log}(\mathcal H_a(b)E_*YC)$ and the other term is
$O_{\log}(\mathcal H_a(b)T^{C_0}M'P^{2/3}Y^{-1/3}C^{1/3})$.
Adding the diagonal proves \eqref{Bcraw}.

For \eqref{Bcbd} take $P=\max(H,\Lambda YC)$ and $U_1=(P/H)^{1/3}$.
For large $U_1$ average over primes of norm in $[U_1,2U_1]$ as in
the proof of Corollary~\ref{boostthm}. Replacing $d$ by $dp^3$ removes precisely
the terms with $p$ dividing the squarefree product, hence exactly
one factor. Extracting $p$ introduces $|p|_K^{-1/2}$ and changes
the argument to $c^2dp$ by \eqref{twistmult}. The new symbol enforces
coprimality with $p$. The product length is comparable to $Y/U_1$
and the larger length is $O(M')$. Separate the dilation as above.
Both multiplicities count prime divisors and are at most logarithmic.

Squaring and averaging gives $U_1^{-1}$ times \eqref{Bcraw} and
$U_1^{-2}$ times the same estimate at the shorter lengths, with
a fixed enlargement of $P$ in both. The former dominates since
$U_1^{1/3}\le U_1$. For bounded $U_1$ use \eqref{Bcraw} directly.
Finally,
\begin{align*}
 P/U_1&=P^{2/3}H^{1/3}
          \le H+\Lambda^{2/3}(YC)^{2/3}H^{1/3},\\
 YC/U_1&\le\Lambda^{-1/3}(YC)^{2/3}H^{1/3},\\
 P^{2/3}Y^{-1/3}C^{1/3}/U_1
    &\le \Lambda^{1/3}H^{1/3}C^{2/3}
                        +H^{2/3}Y^{-1/3}C^{1/3}.
\end{align*}
This proves \eqref{Bcbd}. In particular, only the second
of the three bounds involves $\mathcal E(D,T)$.

\subsection{The ordinary polynomial on multiples of a square}

Let $j$ be primary with $J=|j|_K\le\sqrt D$, and put
$D'=D/J^2$. We shall prove that for $R/\Lambda\ll D$,
\begin{align}
 \sum_{|x|_K\le D'}|\mathfrak A(j^2x)|^2
 \ll_{\log}\mathcal H_a(b)\big\{&
 D'+R+(\Lambda^{2/3}+E_*\Lambda^{-1/3})D^{2/3}R^{1/3}
 \notag\\
 &+T^{C_0}(\Lambda^{1/3}D^{2/3}M^{2/3}+D^{1/3}M)\big\}.
 \label{Ajbd}
\end{align}
As in \eqref{Bcbd}, if $R/\Lambda\ll2^iD$ we allow an
extra factor $O(2^{2i}(1+i)^{b_1})$ in the term involving
$E_*$. The estimate also holds when we omit $\mu^2(mn)$
in the definition of $\mathfrak A$.

For squarefree $mn$ let $a(v)$ be the sum of the modulated weight
over $mn=v$. As in \eqref{inflated}, the left side of \eqref{Ajbd}
is at most
\begin{align}
 \frac1R\sum_{\substack{l_0\ {\rm sf}\\(l_0,jb)=1}}
 |l_0|_K\sum_{x\in\OO}\Psi\left(\frac{|l_0|_K^2\Nm x}{D'}\right)
 \left|\sum_{(n,b)=1}\mu^2(l_0 n)a(l_0 n)\theta(n)
           \chi_n(x)\bar\chi_n(j l_0)\right|^2 .
 \label{Ajaux}
\end{align}
Indeed $l_0=1$ suffices. Since $|a(v)|\ll\tau(v)$, summing
$1+D'/|l_0|_K^2$ with a divisor weight over $|l_0|_K\ll R$
gives $O_{\log}(D'+R)$ for the diagonal by \eqref{logcost}.

Off the diagonal write $n_i=fu_i$ with $(u_1,u_2)=1$. Remove
$(x,f)=1$ by setting $x=ly$ and summing over $l\mid f$ with
weight $\mu(l)$. Poisson summation gives \eqref{fourthscalar}
with $Y=R$, $P=D'/|l_0|_K^2$ and an extra factor $|l_0|_K$.
At $u_1$ we get $\GG(u_1)\bar\chi_{u_1}(j l_0 l^2 h)$ and at
$u_2$ the conjugate expression. The extra pair $u_1=u_2=1$
contributes $O_{\log}(R)$ by the estimate after \eqref{pairphase}
and \eqref{logcost} for the divisor factors in $a$.

In the M\"obius inversion for $(u_1,u_2)=1$ write $u_i=kv_i$
and $q_0=l_0k$. By \eqref{twistmult} the new argument on each side
is $j q_0 l^2h$. The conditions $(q_0,jbfv_1v_2)=1$, coefficients
$a(q_0fv_i)$, radial weight and prefactor are independent of the
split $q_0=l_0k$. Summing over the splits gives \eqref{qsplits}.
Thus $h=q_0h'$ and
\[
       \bar\chi_{v_i}\big(j(q_0 l)^2h'\big)
           =\bar\chi_{v_i}\big((j^2 q_0 l)^2h'\big).
\]
Multiplication by $j^3$ preserves the zeros at $j$. For
$|f|_K\asymp F$, $|l|_K\asymp L$, $|q_0|_K\asymp K$ take
\[
 Y=R/(FK),\qquad H=R^2L/(D'F^2 K),\qquad C\asymp J^2 KL
\]
in \eqref{Bcbd} with fixed square $(j^2q_0l)^2$ and $(v_i,bf)=1$.
Distributing the primes of $q_0f$ between the factors leaves
$M'\ll\min(M,Y)$ and the normalized prefactor is $O(D'/(RLK))$.
By \eqref{logcost} summing over $f,l,q_0$, including factorizations
and $\mathcal H_a(f)$, costs $O_{\log}(FK)$. For the four terms
of \eqref{Bcbd} we use
\begin{align*}
 \frac{D'F}{RL}H&=\frac R{FK},
 &
 \frac{D'F}{RL}(YC)^{2/3}H^{1/3}
       &\ll D^{2/3}(R/(FK))^{1/3},\\
 \frac{D'F}{RL}M'H^{1/3}C^{2/3}
       &\ll D^{2/3}M^{2/3},
 &
 \frac{D'F}{RL}M'H^{2/3}Y^{-1/3}C^{1/3}
       &\ll D^{1/3}M .
\end{align*}
The third bound uses $M'Y^{-1/3}\ll M^{2/3}$. Rapid decay sums
the dyadic enlargements, proving \eqref{Ajbd} for squarefree $mn$.

To remove squarefreeness use the inverse convolution with local
factor $1/((1-X)(1-Y)(1+X+Y))$ at $\pp\nmid3b$. Its expansion
has no linear term. At real parts $1/2+1/\mathcal L(2R)$ the
geometric series bounds its absolute majorant at the prime of norm
four by $O(\mathcal L(2R))$. The remaining product costs a fixed
power of $\mathcal L(2R)$ as in \eqref{logcost}. On the support
of the weight we may return to $1/2$ at bounded cost. The convolution
introduces character values of modulus at most one and shortens
the lengths by dilation, preserving \eqref{ratiozero}. Minkowski's
inequality gives the unrestricted estimate.

\subsection{Differentiation with the product of the lengths fixed}

\begin{proof}[Proof of Theorem~\ref{logfour}]
We fix $D,t,\theta$ in the definition of $\mathcal K$ and
put $\Lambda=A_0 T^m\mathcal L(D)^m$, where $m\ge2$ and
$A_0\ge1$ will be chosen later. Let $L_d=\sqrt{c_K q}\,T$
and $P_d(v)=\mathcal P_{\xi_{d,\theta}^*}(L_de^v,t)$.
We use the weighted norm
\[
   \|a\|_2^2=\sum_{\substack{|d|_K\le D\\d\ {\rm cubefree}}}^{\circ}
                       \tau(d_{[2]})^{a_0}|a(d)|^2 .
\]
The two lengths in $P_d(v)P_d(-2x-v)$ have product
$L_d^2e^{-2x}$ independent of $v$. We claim that uniformly
for $x\ge0$ and $-x\le v\le1$,
\begin{align}
 \left\|\frac{\dd}{\dd v}\big(P_d(v)P_d(-2x-v)\big)\right\|_2^2
 &\ll D\,\mathcal L(DT A_0)^{C_1}
       \big\{\Lambda^{2/3}T^{C_1}
                      +\Lambda^{-1/3}T^{2/3}E_*\big\}
                   =:\mathcal D_0 .\label{Pderiv}
\end{align}
The exponent $C_1$ is independent of $m,b_1,b_2$ and $\rho$.
The implied constant may depend on $m,b_1,b_2$.

Divide $|d|_K$ and $|d_{[2]}|_K$ dyadically. For
$|d_{[2]}|_K\asymp J_1$ we have $q\asymp |d|_K/J_1$ by cubefreeness.
For squarefree $u$ with $|u|_K\le2J_1$ we use the divisor bound
\begin{equation}\label{smalltau}
    \tau(u)^{a_0}\ll_{a_0}
    \sum_{\substack{j\mid u\\|j|_K\le (2J_1)^{1/20}}}
                               \tau(j)^{20a_0}.
\end{equation}
Take $j$ to be the product of the $\lfloor\omega(u)/20\rfloor$
prime divisors of smallest norm. Then $|j|_K\le |u|_K^{1/20}$
and $\omega(u)<20(\omega(j)+1)$, proving \eqref{smalltau}.
We apply it with $u=d_{[2]}$.

Separate powers of $\la$ and partition each argument of $w_t$
smoothly into dyadic intervals before differentiating. On each
pair of intervals the derivative in $v$ acts as
$-y_1\partial_{y_1}+y_2\partial_{y_2}$, annihilating $(y_1y_2)^{-it}$.
On $(y_1,y_2)=(y,r/y)$ its action on a smooth compactly supported
$W_0$ is $-y\,\frac{\dd}{\dd y}W_0(y,r/y)$, giving \eqref{ratiozero}.
Changing the normalization introduces only a function of the product.
For the bounded variation of $q$ on its dyadic interval, extract the
unimodular scalar from the modulation and invert in the common
dilation. Each Fourier coefficient still satisfies \eqref{ratiozero}.

With rapid decay $O_B(2^{-Bi})$ for enlargements indexed by $i\ge0$,
the lengths satisfy
\[
 R\ll 2^i D T^2/J_1,\qquad M\ll 2^i \sqrt{D/J_1}\,T .
\]
The shorter intervals and powers of $\la$ give convergent geometric
sums by the bounds on $w_t$. For cubefree $d$ the coefficients on
primary ideals agree with $\xi_{d,\theta}$. Once the weights are
separated, for each $j$ in \eqref{smalltau} we may therefore extend
the squares to all multiples of $j^2$ of norm at most $D$ and use
\eqref{Ajbd} with $b=1$ and unrestricted $mn$. The term $D'$ is
summable since $\sum_j\tau(j)^{20a_0}/|j|_K^2<\infty$. For the
other terms we have
\begin{align*}
 R&\ll 2^i DT^2/J_1,
 &D^{2/3}R^{1/3}&\ll 2^{i/3}DT^{2/3}J_1^{-1/3},\\
 D^{2/3}M^{2/3}&\ll 2^{2i/3}DT^{2/3}J_1^{-1/3},
 &D^{1/3}M&\ll 2^i D^{5/6}T J_1^{-1/2}.
\end{align*}
Each bound saves at least $J_1^{1/3}$, while by \eqref{logcost}
the sum over $j$ in \eqref{smalltau} costs
$O(J_1^{1/20}\mathcal L(2J_1)^{C_0})$ independently of the exponents
in $\mathcal E$. Since $m\ge2$, $R/(\Lambda D)\ll2^i$ and the decay
in $i$ absorbs $2^{2i}(1+i)^{b_1}$. Summing norms and squaring costs
at most a fixed logarithmic power. Only $D^{2/3}R^{1/3}$ carries
$E_*\Lambda^{-1/3}$, giving $DT^{2/3}$ in \eqref{Pderiv}.

Put $F(x)=\|P_d(-x)^2\|_2$ and integrate \eqref{Pderiv} from
$v=-x$ to $v=1$. The lower endpoint gives $P_d(-x)^2$. At the
upper endpoint \eqref{exactreflect} gives $|P_d(1)|=|P_d(-1)|$,
so Cauchy--Schwarz bounds the product norm by
$\sqrt{F(1)F(2x+1)}$. Hence
\begin{equation}\label{Frec}
 F(x)\le \tfrac12 F(1)+\tfrac12 F(2x+1)
                         +O\big((x+1)\mathcal D_0^{1/2}\big).
\end{equation}
For $x\ge C_2\mathcal L(DT)$ the rapid decay of $w_t$ and
the trivial divisor bound give $F(x)\ll1$, with $C_2$ depending
only on $a_0$. Iterating \eqref{Frec} $k$ times, we obtain
\[
 F(x)\le (1-2^{-k})F(1)+2^{-k}F(2^k(x+1)-1)
               +O\big(k(x+1)\mathcal D_0^{1/2}\big).
\]
At step $j$ the multiplier $2^{-j}$ cancels the growth $2^j$ in
$x+1$. For $x=1$ choose $2^k\asymp C_2\mathcal L(DT)$ large enough
to reach the bounded range. Moving $(1-2^{-k})F(1)$ to the left gives
$F(1)\ll1+\mathcal L(DT)^2\mathcal D_0^{1/2}$. For
$0\le x<C_2\mathcal L(DT)$ the least $k$ with
$2^k(x+1)-1\ge C_2\mathcal L(DT)$ gives the same uniform bound.

Squaring and dividing by $D\mathcal E(D,T)$ gives
\[
 \frac{F(x)^2}{D\mathcal E(D,T)}
 \ll 1+\mathcal L(DT A_0)^{C_3}
  \left\{\frac{\Lambda^{2/3}T^{C_3}}{\mathcal E(D,T)}
                     +\Lambda^{-1/3}T^{2/3}\mathcal K\right\}.
\]
Choose $m>6(C_3+2)$, then $b_1,b_2>2m+2C_3+10$. Including the
logarithm, the first term in braces is bounded in terms of $A_0$ and
the coefficient of $\mathcal K$ is $O(A_0^{-1/3}\mathcal L(A_0)^{C_3})$.
Take $A_0$ large enough to make this coefficient at most $1/2$.
Taking the supremum gives $\mathcal K\ll1$ uniformly in $\rho$,
so we may let $\rho$ tend to zero in each estimate.

At $t=0$, \eqref{framebd} gives \eqref{fourlog}, \eqref{Awithw}
gives \eqref{Afinal}, and \eqref{Bcbd} with $c=\Lambda=1$ and
reference scale $D=Y$ gives \eqref{Bfinal}. The Fourier inversions
require only finitely many seminorms.
\end{proof}

\section{Logarithmic bounds for the Gauss polynomials}\label{sec:longJ}

We replace $Q^\eps$ in two applications of \eqref{boostj}
by a power of $\log Q$. The $d$-range exceeds the polynomial length
by a fixed power of $Q$, directly in the first case and after
Poisson summation in the second. We use $Q^\eps$ only on terms
already saving a power.

Let $Q\ge2$ and bound all lengths and $|b|_K$ by $Q^{C_*}$ with
$C_*$ fixed. We let $\ll_{\mathcal L}$ absorb a fixed power of
$\mathcal L(Q)$ and a fixed smooth weight seminorm to the appropriate
power. Exponents and implied constants may depend on $C_*$,
$\kappa$ below and the divisor exponents. Put
\[
 J_i^{a,c}(A,D,E;b)=\sum_{|d|_K\le D,\,|e|_K\le E}
       \tau(d)^a\tau(e)^c |P_i(d,e;A,b)|^2
\]
for fixed nonnegative integers $a,c$.

\begin{lem}\label{longone}
For $\kappa>0$ fixed, if $D/A\ge Q^\kappa$ and
$|b|_K\le Q^{\kappa/10}$, then
\begin{equation}\label{longonebd}
                  J_i^{a,c}(A,D,E;b)\ll_{\mathcal L} DE .
\end{equation}
The estimate also holds with arbitrary $b$ when
$D/A^2\ge Q^\kappa$.
\end{lem}

\begin{proof}
First restrict to $j\mid d$ with $J=|j|_K\le Q^{\kappa/50}$,
retaining only the divisor weight on $e$. For $D/A^2\ge Q^\kappa$
majorize the $d/j$-sum by a smooth radial weight of length $D/J$.
The diagonal is $O_{\mathcal L}(DE/J)$ by \eqref{logcost}.
Off the diagonal write $n_i=fu_i$ as in the proof of Lemma~\ref{pairtrans}.
For each $r\mid f$ in M\"obius inversion the effective range of
$\Nm h$ is $\ll A^2|r|_KJ/(D|f|_K^2)\ll Q^{-49\kappa/50}$.
The zero frequency vanishes and rapid decay makes the others
negligible uniformly in $b$.

For $D/A\ge Q^\kappa$, $|b|_K\le Q^{\kappa/10}$, use
\eqref{inflated} with $P=D/J$, inserting $\chi_n(j)^i$ and
imposing $(l,j)=1$. By \eqref{logcost} the diagonal contributes
$O_{\mathcal L}(E(P+A))$ and the extra pair $u_1=u_2=1$ contributes
$O_{\mathcal L}(EA)$. In \eqref{pairphase} we get the extra factor
$\overline{\chi_{u_1}(j)^{i'}}$. Both $l,k$ are prime to $j$, so
\eqref{qsplits} still holds and $j$ becomes the second argument.
For nonzero frequencies bound the multiplicities and $\tau(e)^c$
by $O_\eps(Q^\eps)$ and enlarge the second range to all primary
elements of norm at most $J$. Up to this loss and the weight
seminorm, \eqref{pairrec} and \eqref{boostj} bound each block by
\begin{align*}
 \frac P A |b|_K FL J
 \left\{\frac{A^2 E}{P FL}
     +\left(\frac A{FL}\right)^{2/3}
                    \left(\frac{A^2 E}{P FL}\right)^{1/3}\right\}
      = |b|_K J\big(AE+A^{1/3}P^{2/3}E^{1/3}\big).
\end{align*}
Radial decay gives the same bound after summing the dyadic tails.

To restore $\tau(d)^a$ use
\[
  \tau(d)^a\ll_{a,\kappa,C_*}
    \sum_{\substack{j\mid d\\ |j|_K\le Q^{\kappa/50}}}\tau(j)^{C}.
\]
Group the prime factors of $d$ with multiplicity into successive
products of norm at most $Q^{\kappa/50}$. Start a new group when
the next prime would exceed the limit, leaving each larger prime
alone. Adjacent groups have product of norm exceeding $Q^{\kappa/50}$,
so there are $O(1+C_*/\kappa)$ groups. Apply submultiplicativity
of $\tau$ and take a group of maximal divisor weight, absorbing
the individual larger primes into the constant.

By \eqref{logcost} the diagonal term with $1/J$ sums to
$O_{\mathcal L}(DE)$. For $D/A\ge Q^\kappa$ and
$|b|_K\le Q^{\kappa/10}$ the remaining terms, including $EA$,
divided by $DE$ are
\[
  \ll_\eps Q^{\eps+2\kappa/50+\kappa/10}
            \big(Q^{-\kappa}+Q^{-\kappa/3}\big).
\]
Choosing $\eps$ sufficiently small proves the lemma.
\end{proof}

\begin{lem}\label{longtwo}
Let $\kappa>0$ and $|b|_K\le Q^{\kappa/200}$. If
\[
               E\ge Q^\kappa,\qquad AE/D\ge Q^\kappa,\qquad A\le Q^{16\kappa/15},
\]
then for either $i$ one has
\begin{equation}\label{longtwobd}
         J_i^{0,c}(A,D,E;b)
             \ll_{\mathcal L} E(D+A^{2/3}D^{1/3}).
\end{equation}
\end{lem}
\begin{proof}
For the weaker bound $O_{\mathcal L}(E(D+A))$ take $P=\max(D,A)$
in Lemma~\ref{pairtrans}. By \eqref{logcost} this covers the diagonal
and extra pair $u_1=u_2=1$ even with $\tau(e)^c$. In \eqref{pairrec}
put $U=A/(FL)$ and $Z=A^2E/(PFL)$. Then $Z/U=\min(AE/D,E)\ge Q^\kappa$.
Let $z$ be the primary part of $(f/r)eh'$. Since $e\mid z$,
the weighted multiplicity of $z$ is bounded by a fixed power
of $\tau(z)$ times a logarithm. It suffices to show
\[
                    J_{3-i}^{c',0}(U,C Z,1;b')
                               \ll_{\mathcal L} Z,\qquad
                               |b'|_K\ll |b|_K FL
\]
for a sufficiently large fixed $c'$. If $FL\le Q^{\kappa/12}$,
then $|b'|_K\ll Q^{\kappa/200+\kappa/12}$ and the first part of
Lemma~\ref{longone} applies with slightly smaller $\kappa$.
Otherwise $U\ll Q^{59\kappa/60}$ and $Z/U^2\gg Q^{\kappa/60}$,
so the second part applies. Summing the enlarged $Z$-ranges by
radial decay gives $O_{\mathcal L}(AE)$ in \eqref{pairrec}.

For large $A/D$ average over prime cubes as in the proof of Corollary~\ref{boostthm}
with prime norms $\asymp Y=(A/D)^{1/3}$. Both multiplicities count
prime divisors and are at most logarithmic, and $\tau(e)^c\le\tau(ep)^c$.
The triples $(A,8A,E)$ and $(A/Y,D,2YE)$ satisfy the hypotheses
up to absolute factors absorbed by the strict inequalities above.
The weaker bound applied to both proves \eqref{longtwobd}, which
it already gives for $A\ll D$.
\end{proof}

\begin{cor}\label{longrect}
For $M,J\in[Q^{1/2-1/500},Q^{1/2+1/500}]$ we have the
following bounds on smooth rectangles.
\begin{enumerate}
\item In \eqref{JtoSeq}, if $Q^{1-1/100}\le P\le Q$,
the right hand side can be replaced by
$O_{\mathcal L}(\sqrt{QP})$.
\item In \eqref{singlepoly}, if
$U,V\in[Q^{1/2-1/200},Q^{1/2+1/200}]$, the factor
$Q^\eps$ can be replaced by a fixed power of
$\mathcal L(Q)$.
\end{enumerate}
The constants may depend on $H$.
\end{cor}
\begin{proof}
In Lemma~\ref{JtoS} fix the exponent $h$ of $\la$, extend the first
range to length $O(P)$ and keep $\tau(d)$ in both mean squares.
Each is $O_{\mathcal L}(GP)$ by Lemma~\ref{longone}. Both $h+1$
and the number of choices of $h$ are logarithmic. Multiplying by
$\sqrt Q/(G\sqrt P)$ gives the first assertion.

For the second we follow Proposition~\ref{polyimb} with $U_0=Q/U$.
On each dual interval of length $E_0$ enlarge the two ranges to
lengths comparable to $V$ and $G\max(E_0,U_0)$, with constants
depending on $H$. The multiplicity of $ge$ is at most $\tau(ge)$.
For either inner length $M/G$ or $J/G$, Lemma~\ref{longtwo} applies
with $\kappa=12/25$. Indeed the second length is $\gg Q^{1/2-1/200}$,
its product with the inner length divided by the first is
$\gg Q^{1/2-1/500-2/200}$ and the inner length is $\ll Q^{1/2+1/500}$.

For $E_0<U_0$ shift the Mellin integral in Proposition~\ref{polyimb}
to $\Rea z=-3/4$. The simple pole at $z=-1/2$ gives $O(y^{1/2})$
at zero also for the logarithmic derivatives. Thus $(E_0/U_0)^{1/2}$
changes $E_0^{-1/2}$ to $U_0^{-1/2}$, justifying the enlargement.
There are at most logarithmically many such intervals. For
$E_0\ge U_0$ rapid decay permits truncation at a sufficiently large
fixed power of $Q$.
\end{proof}

\section{Mean squares on multiples of an ideal}\label{sec:ordlevel}

We isolate the diagonal with an error summable over the level $d$.
For $T\ge2$ put $\ell=\log(3T)$ and $\ell_2=\log(3\ell)$, keeping
their powers distinct. Fix $B_0>0$, on which all implied constants
and fixed exponents in this section may depend. Consider
\begin{align}
 P^{(0)}(r;A)&=A^{-1/2}\sum_{(u,b)=1}
    \mu^2(u)\theta(u)\chi_u(r)\bar\chi_u(c) W(|u|_K/A),
 \notag\\
 P^{(2)}(r;A)&=A^{-1/2}\sum_{(u,b)=1}
    \GG(u)^2\theta(u)\bar\chi_u(r)\chi_u(c) W(|u|_K/A).
 \label{levP}
\end{align}
Here $u,r,b,c$ are primary, $T\ell^{-B_0}\le A\le T\ell^{B_0}$,
$|bc|_K\le\ell^{B_0}$ and $W$ is smooth with fixed compact support
in $(0,\infty)$. We may vary the class character $\theta$ of
Section~\ref{sec:fourth} and conjugate either polynomial.

\begin{thm}\label{levelthm}
Let $P$ be either polynomial in \eqref{levP} and let $d$
range over primary generators. Denote by
$a_u$ the coefficient of $\chi_u(r)$ or $\bar\chi_u(r)$
in $\sqrt{A}P(r;A)$, respectively. For a smooth weight
$\Psi$ of fixed compact support in $(0,\infty)$, put
\begin{align*}
 M_d&=\frac1{T^2}\sum_{d\mid r}\Psi(|r|_K/T^2)|P(r;A)|^2,\\
 C_d&=\frac{\kappa_K\int_0^\infty\Psi(t)\dd t}{A|d|_K}
               \sum_{(u,d)=1}|a_u|^2\prod_{\pp\mid u}
                              (1-1/\Nm\pp),
\end{align*}
where $\kappa_K=(1-1/3)\rho_K=2\pi/(9\sqrt3)$ is the
density of primary generators ordered by norm. There
exist constants $\delta,C>0$ such that
\begin{equation}\label{levelbd}
   \sum_{|d|_K\le D}|M_d-C_d|
                \ll \ell^C(D/T)^\delta,\qquad 1\le D\le T .
\end{equation}
The implied constant depends on finitely many seminorms of
the weights, and $C_d\ll1/|d|_K$. Taking $b=1$ or $c=1$
removes the additional coprimality condition or the fixed
twist, respectively.
\end{thm}

\begin{proof}
Work on $d\sim D$ with $Z=T^2$, absorbing fixed powers of $A/T$,
$T/A$ and $|bc|_K$ into $\ell^C$. The diagonal of $|P(r;A)|^2$
gives $C_d$ by the primary lattice count and M\"obius inversion
for $(r/d,u)=1$. By \eqref{logcost} the lattice error sums to
$O(\ell^C\sqrt{D/Z})$ over $d\sim D$.

\smallskip\noindent\emph{The common divisor of the moduli.}
Off the diagonal write the squarefree moduli as $fu_1,fu_2$
with $(u_1,u_2)=1$, $u_1\ne u_2$ and $(d,f)=1$. Remove
$(r/d,f)=1$ by writing $r=dlx$ and summing over $l\mid f$
with weight $\mu(l)$. Put $F=|f|_K$, $L=|l|_K$ and $U=A/F$.
For $P_0\ge1$ we first bound the terms with $F>P_0$ by
$O(\ell^C P_0^{-1/4})$.

To sum absolute values over $d$, insert arbitrary coefficients
of modulus at most one in the $d$-sum. Separate $d,x$ by Fourier
inversion and put $B=Z/(DL)$. The $\ell^2$ norm of the $x$-sum
over distinct squarefree $u_1,u_2$ is $O(U\sqrt B)$ by \eqref{atomin}
since $u_1u_2^2$ cannot be a cube. The corresponding norm of the $d$-sum is
$O(U\sqrt D\sqrt{1+D/U})$ by \eqref{rectin}. For fixed $f,l$
Cauchy--Schwarz thus gives
\[
   \ll\frac{U^2\sqrt{BD}}{ZA}\sqrt{1+D/U}
             \ll\frac{\ell^C}{F^2\sqrt L}\sqrt{1+DF/A}.
\]
This remains summable over $f$ and $l\mid f$ after multiplication
by $F^{1/4}$. Fourier decay absorbs the modulated weight seminorms.

\smallskip\noindent\emph{Poisson summation.}
For $F\le P_0$ apply Poisson summation to $x\equiv1\bmod3$.
The zero frequency vanishes since the coprime pair is nontrivial.
At $h\in\OO\setminus\{0\}$ the transform of
$\chi_{u_1}(x)\bar\chi_{u_2}(x)$ gives
$\GG(u_1)\overline{\GG(u_2)}\bar\chi_{u_1}(h)\chi_{u_2}(h)$
up to the additive phase at $3$, with the product conjugated
for the conjugate character.

Indeed, use representatives $u_1u_2+3u_2x_1+3u_1x_2$ modulo
$3u_1u_2$ for the primary class. Cubic reciprocity cancels the
cross factors. In the trace convention for $\GG$ the multiplier
of $h$ in the symbol is $(3\lambda)^{-1}$, a cube since
$3\lambda=(-\lambda)^3$. With the negative exponential in the
Fourier transform the additive phase is $\mathcal E(h/3)$, where
$\mathcal E(z)=\et(z/\lambda)$. It is constant for fixed unit and
power of $\lambda$ in $h$, since the primary part is $1\bmod3$.
As in \eqref{pairscl} the prefactor and effective range of $\Nm h$ are
\begin{equation}\label{levscalar}
        O\left(\frac1{D L A U}\right),\qquad
        H_0=\frac{A^2 D L}{Z F^2}.
\end{equation}
As in \eqref{fourthscalar}, separation in the normalized norms
preserves rapid decay in $\Nm h/H_0$ for all fixed derivatives.

\smallskip\noindent\emph{Removing the coprimality condition.}
Impose $(u_1,u_2)=1$ by M\"obius inversion in the separated
expression, writing $u_i=kv_i$, $K=|k|_K$. Retain $v_1\ne v_2$
for now. To separate the polynomials for $K\le P_0$ we will add
the terms $v_1=v_2$. We bound all such pairs absolutely.
For each $f,l$ there are $O(\ell^C U)$ choices of $k,v_1$ by
\eqref{logcost}. Including $d,h$ and the prefactor in
\eqref{levscalar} gives
\[
 \ll\ell^C U\frac{DH_0}{DLAU}
   =\ell^C\frac{AD}{ZF^2}\ll \ell^C\frac{D}{TF^2}.
\]
Summing over $f$ and $l\mid f$ gives $O(\ell^C D/T)$.
For $P_0<T^{1/4}$ and $T$ sufficiently large, the pair
$u_1=u_2=1$ is outside the support.

For $K>P_0$ and $v_1\ne v_2$ apply Cauchy--Schwarz over the
squarefree moduli, using \eqref{atomin} for the smooth $h$-sum
and \eqref{rectin} for the $d$-sum. M\"obius inversion for
$(h,k)=1$ costs at most $\tau(k)$ in the $\ell^2$ norm. Splitting
$h$ by unit, power of $\lambda$ and dyadic range of the primary
part gives a convergent geometric sum at the square root scale.
By \eqref{levscalar} the contribution for fixed $f,l,k$ is
\[
 \ll \frac{\tau(k) (U/K)^2\sqrt{D H_0}}{D L A U}
                  \sqrt{1+DK/U}
 \ll\frac{\ell^C\tau(k)}{F^2 K^2\sqrt L}\sqrt{1+DFK/A}.
\]
Up to the stated power of $\ell$, the sum over $f,l,k$ converges
even with a factor $K^{1/4}$. We may thus replace the off-diagonal
sum by the complete double sum over $v_1,v_2$ for $F,K\le P_0$
with error $O(\ell^C(P_0^{-1/4}+D/T))$. The first term accounts
for discarded unequal pairs and the second for equal pairs added
after transformation, distinct from the original diagonal $C_d$.

\smallskip\noindent\emph{The transformed polynomials.}
We fix $f,l,k$ and suppress class characters and bounded
factors independent of $v_1$. The factors at $v_1$ for
$P^{(0)}$ and $P^{(2)}$ are then, respectively,
\begin{align*}
 &\GG(v_1)\chi_{v_1}(dl)\bar\chi_{v_1}(c k h),\\
 &\GG(v_1)\chi_{v_1}((f/l)c h)\bar\chi_{v_1}(dk).
\end{align*}
The second identity uses $\GG(u_1)^2\overline{\GG(u_1)}=\GG(u_1)$
and $\bar\chi_{u_1}(f)^2=\chi_{u_1}(f)$. In both cases impose
$(v_1,bfk)=1$. The unit and power of $\lambda$ in $h$ give only
finitely many class characters. For each fixed unit and power,
$d$ and the primary part of $h$ map injectively to the arguments.

Separate the two normalized polynomial variables. The Fourier
densities have uniform integrable majorants, allowing Cauchy--Schwarz
with fixed weights before summing over the arguments. By positivity
and \eqref{levscalar} we obtain at most a fixed power of $P_0\ell$
times
\begin{equation}\label{levJ}
   \frac1{D T} J_1(A',D_1,E_1;b'),\qquad
   A'=A/(F K),\quad |b'|_K\ll |b|_K P_0^2 ,
\end{equation}
where both outer ranges are enlarged to $D_1=E_1=CD(P_0\ell)^{C'}$
for sufficiently large fixed $C,C'$. This includes the choices of
the fixed parameters and the normalization $U/K$ of both polynomials.
On the $i$-th dyadic enlargement of the $h$-range multiply both
lengths by $2^i$ with weight $O_N(2^{-Ni})$. The trivial bound makes
$2^i>T^{1/1000}$ negligible to any prescribed order.

For $D\le T^{1-1/1000}$ we apply \eqref{boostj} to \eqref{levJ}
and sum the retained parameters to obtain
\[
       \ll_\eps T^\eps (P_0\ell)^{C_4}
                            \big((D/T)+(D/T)^{1/3}\big)
\]
with $C_4$ independent of $\eps$. For $D>T^{1-1/1000}$
we use Lemma~\ref{longtwo} with $Q=T$ and $\kappa=24/25$.
Indeed, for $P_0\le T^{1/1000}$ and $T$ sufficiently large,
we have $|b'|_K\le T^{3/1000}$, $A'\ge T^{1-3/1000}$,
$E_1\gg D$ and $A'\ll T\ell^{B_0}$. Moreover $A'E_1/D_1=A'$.
Thus we obtain the same estimate without $T^\eps$, on
increasing the power of $\ell$.

Take $P_0=(T/D)^\gamma$ with $0<\gamma<\min(1/1000,1/(12C_4))$.
For sufficiently small $\eps$ we absorb $T^\eps$ into a small
power of $T/D$ in the first range. Including the completion error
leaves a fixed power of $D/T$ up to logarithms in both ranges.
Dyadic summation proves \eqref{levelbd}.
\end{proof}

\section{Mean squares over products of two variables}\label{sec:mass}

In applying Theorem~\ref{levelthm} to $P(mn;A)$, the divisor bound
for the multiplicity of $mn$ costs a power of $\ell$. Marking one
prime of $mn$ and sieving the complementary factors reduces this
loss to a power of $\ell_2$.

\subsection{Selberg's upper bound sieve}

For a set $\mathcal P$ of prime ideals and $z\ge1$, let $j,k$
range over squarefree ideals of norm at most $z$ supported on
$\mathcal P$. There are real coefficients $\lambda_j$ with
$|\lambda_j|\le1$ and $\lambda_1=1$ such that
\begin{align}
 \ind_{n\ {\rm avoids}\ \mathcal P}
  &\le\left(\sum_{j\mid n}\lambda_j\right)^2,
 &
 \sum_{j,k}\frac{\lambda_j\lambda_k}{|[j,k]|_K}
    &=G(z)^{-1},
 &
 G(z)&=\sum_j\frac1{\phi_K(j)}.
 \label{selbs}
\end{align}
Here $[j,k]$ is the least common multiple and $\phi_K$ the ideal
totient. Writing $y_h=\sum_{h\mid j}\lambda_j/|j|_K$, we have
$\sum_{j,k}\lambda_j\lambda_k/|[j,k]|_K=\sum_h\phi_K(h)y_h^2$
since $\sum_{h\mid(j,k)}\phi_K(h)=|(j,k)|_K$. Taking
$y_h=\mu(h)/(\phi_K(h)G(z))$ and applying M\"obius inversion gives
$\lambda_1=1$ and
\[
 |\lambda_j|=\frac{|j|_K}{\phi_K(j)G(z)}
             \sum_{\substack{|v|_K\le z/|j|_K\\(v,j)=1}}^{\rm supp}
                         \frac1{\phi_K(v)}
              \le1
\]
since $G(z)$ includes $ve$ for each $v$ in the last sum and
each $e\mid j$. We say that an element avoids $(B,P]$ if it is
divisible by no prime of norm in this interval. If $\mathcal P$
consists of the primes in this range, $B\ge2$ and $z\le P$, then
\begin{equation}\label{selbG}
                   G(z)^{-1}\ll \frac{\log(2B)}{\log(2z)} .
\end{equation}
For small fixed $\alpha>0$, the normalized weights in the
expansion of $\prod_{B<|\pp|_K\le z^\alpha}(1+1/\phi_K(\pp))$
give mean logarithmic norm at most
$\sum_{|\pp|_K\le z^\alpha}\log|\pp|_K/|\pp|_K\le C\alpha\log z$.
Thus at least half the mass lies below $z$, and Mertens' estimate
gives \eqref{selbG}. If $z^\alpha\le B$, use $G(z)\ge1$.

For $d\sim D$ we take $z=\min(P^\alpha,\max(1,D^{1/10}))$.
Since $|[j,k]|_K\le D$ for $D\ge1$, the total error from counting
primary multiples of $[j,k]$ is $O(z^2\sqrt D)$. By \eqref{selbs}
and \eqref{selbG}, the number of $d\sim D$ avoiding $(B,P]$ is
\begin{equation}\label{avoidd}
            \ll D\frac{\log(2B)}{\log(2+\min(P,D))}.
\end{equation}

\begin{prop}\label{mass2}
For $M N=T^2$, $M,N\gg1$, and either polynomial in
\eqref{levP}, we have
\begin{equation}\label{mass2eq}
      \sum_{m\sim M,n\sim N}|P(mn;A)|^2\ll T^2\ell_2^C .
\end{equation}
The implied constant depends on a fixed seminorm of $W$. We may
restrict the pairs $(m,n)$ arbitrarily or insert weights of modulus
at most one.
\end{prop}

\begin{proof}
Normalize \eqref{mass2eq} by $T^2$ and use a nonnegative majorant
for the product range in $M_d$ of Theorem~\ref{levelthm}. If
$\min(M,N)\le T\ell^{-B_2}$, sum $M_d$ over the shorter variable.
The diagonal is $O(1)$ by $C_d\ll1/|d|_K$, as is the error by
\eqref{levelbd} for $B_2$ sufficiently large. Henceforth
$T\ell^{-B_2}\le M,N\le T\ell^{B_2}$. Take $B=\ell^{B_3}$
with $B_3$ to be chosen in terms of $B_2$ and \eqref{levelbd}.

Suppose first that every prime divisor of $r=mn$ has norm at most
$B$. Multiplying these primes with multiplicity until the norm
first reaches $T^{1/100}$ gives a divisor $d$ with
$T^{1/100}\le |d|_K\le B T^{1/100}$. For $0<\alpha<1/(2B_3)$,
the sum of $1/|d|_K$ over all such divisors is at most
\[
 T^{-\alpha/100}
 \prod_{|p|_K\le B}(1-|p|_K^{-1+\alpha})^{-1}
 \le T^{-\alpha/100}\exp(O_\alpha(B^\alpha)).
\]
This gives a power saving in $T$, as does \eqref{levelbd} for
the sum of the errors. Both savings absorb the divisor bound
for the number of representations of $r$.

For each remaining $r$ let $p$ be its least prime divisor of
norm exceeding $B$, breaking ties in a fixed order. Remove $p$
from $m$ or $n$ according as it divides that factor, and denote
the quotient by $d$. Each $(r,d)$ comes from at most two ordered
pairs since $r$ determines $p$. If $P_1<|p|_K\le2P_1$,
$P_1=2^iB$, $i\ge0$, both $d$ and $r/d$ avoid $(B,P_1]$.
For $d=m/p$ we have $|d|_K\asymp M/P_1$. On each of the
boundedly many dyadic intervals $d\sim D$ in this range,
\eqref{selbs} applied to $r/d$ with $z=P_1^\alpha$ bounds the
contribution by
\begin{equation}\label{transferM}
     \sum_{\substack{d\sim D\\ d\ {\rm avoids}\ (B,P_1]}}
                      \sum_{j,k}\lambda_j\lambda_k M_{d[j,k]} .
\end{equation}
For fixed $j,k$ the map $d\mapsto d[j,k]$ is injective. Hence
the error on replacing $M_{d[j,k]}$ by $C_{d[j,k]}$ is
\[
       \ll z^2\ell^C\left(\frac{D z^2}{T}\right)^\delta
        \ll \ell^{C+B_2\delta}P_1^{-\delta/2}.
\]
Here we first choose $\alpha$ small enough that
$2\alpha(1+\delta)\le\delta/2$. We then take $B_3$ large enough
that $2D z^2\le T$ and the errors sum to $O(1)$.

For the main term we fix $u$ in the definition of $C_{d[j,k]}$.
The quadratic form in \eqref{selbs} now has the additional
restriction $([j,k],u)=1$. Omitting it changes the form by
\[
 \ll \sum_{\substack{p\mid u\\ |p|_K>B}}
         \frac{1}{|p|_K}
       \left(\sum_{|v|_K\le z}\frac1{|v|_K}\right)^3
                 \ll \ell^4/B .
\]
Indeed, we extract $p$ from $j$, $k$ or both and then group
the two remaining indices according to their greatest common
divisor. The error is negligible even after summing over the
intervals. By \eqref{selbG}, \eqref{avoidd} and
$A^{-1}\sum_u|a_u|^2\ll1$, the contribution for fixed $P_1$ is
\[
          \ll\frac{\log^2(2B)}
           {\log(2P_1)\log(2+\min(D,P_1))}.
\]
For $P_1\le\sqrt M$ the two logarithms in the denominator are
comparable. For $P_1>\sqrt M$ we have $\log(2P_1)\gg\log(2M)$,
and the sum of $1/\log(2+M/P_1)$ over these dyadic intervals is
$O(\log\log(3M))$. Since $\log(2B)\ll\ell_2$, summing the two
ranges and treating $p\mid n$ in the same way proves
\eqref{mass2eq}.
\end{proof}

\subsection{A mean square with one Gauss sum and two arguments}

For $P_1$ in \eqref{wrongP} and $c$ primary, put
\[
 \mathcal N(A,D,E;c)=\sum_{|d|_K\le D,\, |e|_K\le E}
                             |P_1(d,ce;A,1)|^2 .
\]
We say that a length is within logarithmic factors of $T$ if
it lies in $[T\ell^{-B_0},T\ell^{B_0}]$ for some fixed $B_0$.

\begin{prop}\label{N2log}
If $A,D,E$ are within logarithmic factors of $T$,
$|c|_K\le\ell^{B_0}$, and $D\le E$, then
\begin{equation}\label{N2logeq}
      \mathcal N(A,D,E;c)
            \ll \ell_2^C E\big(D+A^{2/3}D^{1/3}\big).
\end{equation}
\end{prop}
\begin{proof}
Without assuming $D\le E$, we first show that
$\mathcal N(A,D,E;c)\ll\ell_2^C E(D+A)$. Take $P=\max(A,D)$ in
\eqref{inflated}, replacing $e$ by $ce$ and imposing $(l,c)=1$.
The diagonal contributes $O(E(P+A))$, and the excluded pair
$u_1=u_2=1$ contributes $O(EA)$. Indeed, for each
$f$ the $O(A/|f|_K)$ choices of $l$ cost $O(1/|f|_K)$ each for
every $r\mid f$, and $\sum_f\tau(f)/|f|_K^2<\infty$.

The identity \eqref{qsplits} is unchanged by the factor $c$.
Writing $F=|f|_K$, $L=|q|_K$ and $R=|r|_K$ for individual norms,
we obtain the argument $c(f/r)e h'$ and the coprimality condition
with $rq$. After normalization, the prefactor and the lengths of
the polynomial and the dual sum are respectively
\[
     \frac P{A L R},\qquad U=\frac A{F L},\qquad
     H=\frac{A^2 R}{P F^2 L}.
\]
For fixed $f,q,r$ we therefore obtain $P^{(2)}(e h';U)$ with
twist $(cf/r)^2$, after taking the primary part of $h'$ and
adjusting the character modulo $9$. Fourier inversion as in
Lemma~\ref{pairtrans} allows us to apply \eqref{rectin} to $e$
and the primary part of $h'$ separately as the two outer variables.
The resulting mean square is $O(EH+U\sqrt{EH})$, uniformly in
$F,L$. The dyadic intervals below $H$ and the powers of $\lambda$
give convergent geometric sums, and the radial transform decays
rapidly above $H$. Multiplying by the prefactor, we obtain for
each $f,q,r$ a contribution
\begin{equation}\label{Ntail}
       \ll \frac{AE}{F^2 L^2}
            +\frac{A\sqrt{PE}}{F^2 L^{5/2}\sqrt R}.
\end{equation}
Since $P/E\ll\ell^{2B_0}$ and the sum over $r\mid f$ introduces
at most $\tau(f)$, the terms with $\max(F,L)>\ell^{B_4}$
contribute $O(AE)$ if $B_4$ is sufficiently large in terms of
$B_0$. For the remaining $F,L$ both $U$ and $H$ are within
logarithmic factors of $T$. Applying \eqref{Ntail} with the
actual dyadic lengths and summing the geometric tails, we may
likewise restrict both primary lengths to this range, allowing a
larger fixed exponent and an additional error $O(AE)$.

Apply Proposition~\ref{mass2} on the remaining rectangles, using
the geometric mean of their side lengths in place of $T$. This
changes the scale by at most a fixed power of $\ell$. Summing
gives the first term of \eqref{Ntail} times $O(\ell_2^C)$,
summable over $f,q,r$ as required.

When $D\le E$ the preliminary bound suffices for $A\ll D$.
Otherwise we put $Y=(A/D)^{1/3}$ and may assume that $Y$ is large.
The set of primes used in the proof of Corollary~\ref{boostthm} has cardinality
$\gg Y/\log(2Y)$. We first consider $d$ divisible by $p_1^3p_2^3$
for two distinct primes in this set. For fixed $p_1,p_2$ the cube
factor merely imposes additional zeros on the coefficients.
By \eqref{rectin}, the sum over these primes contributes
\[
                \ll DE/Y^4+A\sqrt{DE}/Y\ll DE+AE/Y .
\]
For each remaining $d$, at most one of the primes divides $d$
to order at least three, so $(d,p)\mapsto dp^3$ has multiplicity
at most two. Since $|dp^3|_K\le8A$, the preliminary bound
at $8A$ divided by the number of primes gives $O(\ell_2^C AE/Y)$. The omitted
terms at $p$ form a normalized polynomial of length $A/|p|_K$
with bounded coefficients and prefactor $\ll |p|_K^{-1/2}$.
By \eqref{rectin} their mean square is
$\ll DE/Y+A\sqrt{DE}/Y^2$, uniformly in $p$. Since $D\le E$
and $A/Y=A^{2/3}D^{1/3}$, this proves \eqref{N2logeq}.
\end{proof}

\section{Cube frequencies in the mean square of a Gauss sum}\label{sec:gexact}

Recall from Lemma~\ref{rightmean} that
\[
       F_A(r)=A^{-1/2}\sum_u
           \theta(u)\GG(u)\bar\chi_u(r) W(|u|_K/A),
\]
where $\theta$ is a character of the
primary classes modulo $9$. The upper bounds below extend to any
bounded function on these classes by finite Fourier inversion
before squaring. Replacing $r$ by $b^3r$ imposes $(u,b)=1$.

In this orientation Poisson summation cancels the Gauss sums
in the coefficients. Certain nonzero frequencies then contribute
a second main term on multiples of $d$. Following \cite{fusion},
we determine its local factors for the sieve.

We put $\phi^*(v)=\prod_{\pp\mid v}(1-t_\pp)$, where
$t_\pp=1/\Nm\pp$, and write $d=d_0d_3^3$ with $d_0$ cubefree.
For a smooth function $\Psi$ of fixed compact support in
$(0,\infty)$ we define
\begin{align*}
 B(v)&=\prod_{\pp\mid v}(1-t_\pp)^2
         \prod_{\pp\nmid3v}(1-t_\pp)^2(1+2t_\pp),\\
 \mathcal I(w)&=\int_0^\infty\!\!\int_0^\infty
      \frac{W(u)\overline{W(v)}}{\sqrt{uv}}
                         \Psi^\natural(w/(9uv))\dd u\dd v .
\end{align*}
We use the radial transform in the proof of Lemma~\ref{pairtrans}, with
$\mathcal E(z)=\et(z/\lambda)$ and the measure giving $\OO$
covolume one. Let $\xi$ run over the associates of $\lambda^h$
for $h\ge0$, and set $\eta_\xi(u)=\chi_u(\xi)$. We denote by
$C_d^{(0)}$ the diagonal term $C_d$ of Theorem~\ref{levelthm}
with $T=A$ and $a_u=\theta(u)\GG(u)W(|u|_K/A)$. We also put
\begin{align}
 C_d^{(1)}
  =\frac{\kappa_K^2}{9|d|_K}
       \sum_{\substack{f\ {\rm sf}\\(f,d)=1}}
          \frac{\phi^*(f)}{|f|_K}
       \sum_{\xi:\,\theta\eta_\xi=1}\mathcal E(\xi/3)
       \sum_a B(d f a)\,
       \mathcal I\left(\frac{|f a|_K^3\Nm\xi}{|d_3|_K^3}\right).
 \label{Gextra}
\end{align}
\begin{prop}[Distribution with a second main term]\label{Gdistribution}
Let $A\ge 2$ and $1\le D\le A$. For some absolute
$\delta>0$ we have
\begin{align}
 \sum_{|d|_K\le D}\left|\frac1{A^2}\sum_{d\mid r}
     \Psi(|r|_K/A^2)|F_A(r)|^2-C_d^{(0)}-C_d^{(1)}\right|
        &\ll (D/A)^\delta .\label{Gprecise}
\end{align}
If we replace $\Psi(t)$ by $\Psi(t/z)$, $z>0$, both in the sum
and in the main terms, the right side of \eqref{Gprecise} acquires
at most a factor $(2+z+1/z)^C$. The rescaled diagonal is
$O(z/|d|_K)$ and the sum of the absolute values in
\eqref{Gextra}, even with $\phi^*(f)$ replaced by one, is
\begin{equation}\label{Gextraabs}
                   \ll z^{2/3}|d_3|_K/|d|_K .
\end{equation}

All constants are uniform for tests on fixed compact
supports with bounded smooth seminorms of sufficiently
large fixed order. In particular \eqref{Gprecise} has
no logarithmic loss in $A$.
\end{prop}

\begin{proof}
Take $z=1$. The diagonal gives $C_d^{(0)}$ as in
Theorem~\ref{levelthm}, with a lattice error absorbed by decreasing
$\delta$. For $d\sim D$ write the distinct moduli as $fu_1,fu_2$
with $(u_1,u_2)=1$ and put $F=|f|_K$, $U=A/F$. Since $(d,f)=1$,
remove $(r,f)=1$ by writing $r=dlx$, $l\mid f$, with coefficient
$\mu(l)$, and put $L=|l|_K$. The first common divisor estimate
in Theorem~\ref{levelthm} bounds $F>P_0$ by $O(P_0^{-1/4})$,
without logarithmic loss since both scales equal $A$.

For $F\le P_0\le A^{1/4}$ we apply Poisson summation to $x$ on
the primary class. The symbol in $x$ is
$\bar\chi_{u_1}(x)\chi_{u_2}(x)$, so the zero frequency vanishes.
The two Gauss sums cancel those in the coefficients, leaving
$\mu(l)/(9 A |d|_K L\sqrt{|u_1u_2|_K})$.
For $h=\xi h'\ne0$ with $h'$ primary, the factor on $u_1$ is
\[
          \frac{\mu(l)}{9 A |d|_K L\sqrt{|u_1u_2|_K}} .
\]
At $h=\xi h'\ne0$ with $h'$ primary the new factor on
$u_1$ is
\[
       \theta(u_1)\eta_\xi(u_1)
                   \chi_{u_1}(h')\bar\chi_{u_1}(d f l).
\]
The factor on $u_2$ is its conjugate with $u_1$ replaced by $u_2$.
The remaining terms are the phase $\mathcal E(\xi/3)$ and the
radial transform at $A^2\Nm h/(9|d|_K L |u_1u_2|_K)$. These
identities follow from the representatives used in the proof of
\eqref{levscalar} and the congruence $h'\equiv1\bmod3$. The
symbols already impose $(u_1u_2,f)=1$.

Suppose first that $h'/(dfl)$ is not a cube in $K$. We keep
$u_1u_2$ squarefree, restrict $h'\sim H'$ and put
$H_0=DL/(F^2\Nm\xi)$. After extracting a factor $O(1/(ADLU))$,
the sum over $d,h'$ of the absolute values of the double sums
over $u_1,u_2$ is
\[
 \ll_j H'D F L\,U
       \log^C\left(3+\frac{U}{\sqrt{H'D F L}}\right)
                     (1+H'/H_0)^{-j}.
\]
Indeed, taking $b_1=h'$ and $b_2=dfl$, we enlarge the ranges of
these two variables after taking absolute values and apply
\eqref{tempdouble} with $\epsilon$ tending to zero. The uniform
version for smooth tests applies to the radial kernel and the
powers of the normalized norms. Since
$U/\sqrt{H_0DFL}\le (A/D)\sqrt{\Nm\xi}$, summing over the dyadic
$H'$ and then over $\xi$ gives, on restoring the prefactor,
\[
                  \ll \frac{D L}{A F}\log^C(3A/D).
\]
The sum of this bound over $l\mid f$, $F\le P_0$ is
$O((D/A)P_0^2\log^C(3A/D))$.

For the cube frequencies, $h'=d_0fl a^3$ with $a$ primary
since $f$ is squarefree, $l\mid f$ and $(d,f)=1$.
Writing $x_i=|u_i|_K/U$ and $t=|fa|_K^3\Nm\xi/|d_3|_K^3$, we
obtain $t/(9x_1x_2)$ as the argument of the radial transform.
The sum over squarefree products $u_1u_2$ with the class
characters, the condition $(u_1u_2,dfa)=1$ and the weight
$W(x_1)\overline{W(x_2)}\Psi^\natural(t/(9x_1x_2))/\sqrt{x_1x_2}$
is
\begin{align}
 &\ind_{\theta\eta_\xi=1}\kappa_K^2 U^2 B(d f a)\mathcal I(t)
           +O_{\epsilon,j}\big(|d f a|_K^\epsilon
                          U^{2-\delta_1}(1+t)^{-j}\big)
 \label{Gpaircount}
\end{align}
for some fixed $\delta_1>0$. To prove \eqref{Gpaircount}, we
factor out the two Hecke series for $\theta\eta_\xi$ and its
conjugate. If $X,Y$ denote their local character values times
the corresponding inverse powers of the norm, the remaining
Euler factors are $(1+X+Y)(1-X)(1-Y)$ away from $3dfa$ and
$(1-X)(1-Y)$ at the primes dividing $dfa$. The former have no
linear terms. We can therefore move both Mellin lines to $3/4$.
Only the trivial class character gives a double residue, whose
local factors are precisely those in $B(dfa)$. The single
residues and the integrals on the new lines satisfy the stated
error estimate by rapid decay of the transformed weight.

Multiplying by $\mu(l)/(9A|d|_K L U)$ and summing over $l\mid f$
gives the factor $\sum_{l\mid f}\mu(l)/L=\phi^*(f)$, and hence
\eqref{Gextra} with $|f|_K\le P_0$. The elementary count of primary elements gives
$\sum_a(1+(|a|_K/H)^3)^{-2}\ll H$ for all $H>0$. Taking
$H=|d_3|_K/(|f|_K(\Nm\xi)^{1/3})$ and summing $|f|_K^{-2}$
and $(\Nm\xi)^{-1/3}$ gives \eqref{Gextraabs} at $z=1$. The
tail $|f|_K>P_0$ has an additional factor $O(P_0^{-1})$.
Moreover, $\sum_{d\sim D}|d_3|_K/|d|_K\ll1$ since the sum over
$d_3$ has weight $|d_3|_K^{-2}$. In the same way the error in
\eqref{Gpaircount} contributes
\[
       \ll_\epsilon A^{-\delta_1}D^\epsilon
           \sum_{d\sim D}\frac{|d_3|_K^{1+\epsilon}}{|d|_K}
           \sum_f\frac{\tau(f)}{|f|_K^{2-\delta_1}}
       \ll_\epsilon A^{-\delta_1}D^\epsilon
\]
after decreasing $\delta_1$ if necessary. We take
$P_0=(A/D)^\alpha$ with a sufficiently small fixed $\alpha>0$.
Each error is then $O((D/A)^\delta)$ for some $\delta>0$,
and the sum over dyadic intervals converges geometrically.

Replacing $\Psi(t)$ by $\Psi(t/z)$ gives the transform
$z\Psi^\natural(zt)$. Taking $z^{-1/3}H$ in place of $H$
yields the factor $z^{2/3}$ in \eqref{Gextraabs}. The $r/d$-sum
and the frequency range scale by $z$ and $1/z$, respectively.
Thus the lattice error, the two mean squares and the Schwartz
seminorms after Poisson summation grow by at most fixed powers
of $2+z+1/z$, with $\delta$ unchanged.
\end{proof}

\subsection{The effect of the sieve on the two main terms}
For a finite set $\mathcal P$ of primes coprime to $3d$, use
\eqref{selbs} at cutoff $z_0$. With $\Psi(t)$ replaced by
$\Psi(t/z)$ we have
\begin{equation}\label{Gsel}
  \left|\sum_{j,k}\lambda_j\lambda_k
       (C^{(0)}_{d[j,k]}+C^{(1)}_{d[j,k]})\right|
    \ll\frac{z+z^{2/3}|d_3|_K}{|d|_K G(z_0)} .
\end{equation}
For $C_d$ of Theorem~\ref{levelthm} the bound holds at $z=1$
with only the first term in the numerator.

Select each $p\in\mathcal P$ independently with probability
$t_p=|p|_K^{-1}$ and let $n$ be the product of the selected primes. The square in
\eqref{selbs} has expectation $1/G(z_0)$. For fixed $u$ in the
diagonal, replacing $d$ by $d[j,k]$ multiplies the summand by
the probability of $[j,k]\mid n$ with selection probabilities
set to zero at $p\mid u$. Each configuration gains at most
$\phi^*(u)^{-1}$, as does the expectation by positivity. This
loss cancels the diagonal factor $\phi^*(u)$.

For each $f,\xi,a$ in \eqref{Gextra}, the same interpretation
holds with selection probabilities
\[
  0\quad(p\mid f),\qquad
  t_p\quad(p\nmid f,\ p\mid a),\qquad
  t_p/(1+2t_p)\quad(p\nmid fa).
\]
Indeed, $[j,k]$ is squarefree and prime to $d$, so the cube part
of $d$ is unchanged. In the last case the weight of a given
configuration increases at $p$ by at most $1+O(t_p^2)$, giving
a bounded factor upon multiplication. For $p\mid f$ the loss is
at most $\phi^*(f)^{-1}$, which cancels $\phi^*(f)$ in
\eqref{Gextra}. We can now take absolute values separately for
each $f,\xi,a$ and apply \eqref{Gextraabs}. This proves \eqref{Gsel}.

\subsection{Products at different scales}\label{sec:gvar}

\begin{lem}\label{Gmajor}
Let $\gamma$ be primary, $Z,A\ge2$, $M N=Z$,
$M,N\gg 1$ and $\ell=\log(3Z)$.
For some absolute $\rho_0>0$, if
\[
            2+A/\sqrt Z+\sqrt Z/A+|\gamma|_K\le Z^{\rho_0},
\]
then
\begin{align}
 \sum_{m\sim M,n\sim N}|F_A(\gamma mn)|^2
    &\ll |\gamma|_K^C\ell^C\{Z+(AZ)^{2/3}\}.
 \label{Gmaj1}
\end{align}
When the left side of the scale condition is at most
$\ell^{B_0}$ for fixed $B_0$, one may replace $\ell^C$
in \eqref{Gmaj1} by $(\log(3\ell))^{C'}$. Here $C'$
can depend on $B_0$. The power of $|\gamma|_K$ is absolute.
\end{lem}
\begin{proof}
Write $R_0=2+A/\sqrt Z+\sqrt Z/A+|\gamma|_K$ and let
$\Psi$ be a fixed smooth nonnegative majorant on the
product range. We claim
\begin{align}
 \frac1Z\sum_{d\mid r}\Psi(|r|_K/Z)|F_A(\gamma r)|^2
 &\ll \frac{1+|\gamma|_K^C(A^2/Z)^{1/3}|d_3|_K}{|d|_K}
                      +E_d,\notag\\
  \sum_{|d|_K\le D}E_d
 &\ll \{\log(3AZ)R_0\}^C(D/A)^{\delta_0},
          \qquad 1\le D\le A/|\gamma|_K,\quad E_d\ge0 .
 \label{Gmajorlevel}
\end{align}
Indeed, applying \eqref{Gprecise} to $\gamma d$ with
$z=|\gamma|_K Z/A^2$ and multiplying by $A^2/Z$ gives
\eqref{Gmajorlevel} by \eqref{Gextraabs}, the inequality
$|(\gamma d)_3|_K\le|\gamma|_K|d_3|_K$ and the injectivity of
$d\mapsto\gamma d$.

We have
\[
      \sum_{|d|_K\le D}\frac{\tau(d)^C |d_3|_K}{|d|_K}
                          \ll \log(3D)^{C'}
\]
by summing over $d_3$ with weight $\tau(d_3^3)^C/|d_3|_K^2$.
By the small divisor estimate of Lemma~\ref{longone}, we may
bound the multiplicity of $r=mn$ using divisors $d$ with
$|d|_K\le Z^{1/100}$. Applying the ordinary divisor bound to the
errors in \eqref{Gmajorlevel} and choosing $\rho_0$ sufficiently
small gives \eqref{Gmaj1}.

For the last assertion we follow Proposition~\ref{mass2}, sieving
only $d$. To account for $|d_3|_K$, we use
\[
 \sum_{\substack{d\sim D\\d\ {\rm avoids}\ (B,P_1]}}\frac{|d_3|_K}{|d|_K}
       \ll \frac{\log(2B)}{\log(2+\min(D,P_1))}.
\]
Indeed, for $|d_3|_K\le D^{1/6}$ we apply \eqref{avoidd} to
$d_0$ at a scale at least $\sqrt D$ and then sum $|d_3|_K^{-2}$.
The remaining terms contribute $O(D^{-1/6})$. For $r$ supported
on primes of norm at most $B$, the argument of
Proposition~\ref{mass2} still gives a power saving since
$\sum_{d_3}|d_3|_K^{-2+3\alpha}$ converges for $\alpha<1/3$.

If the shorter factor has length at most $\sqrt Z\,\ell^{-B_2}$,
we apply \eqref{Gmajorlevel} directly to this factor, taking $B_2$
sufficiently large. Otherwise we remove the first prime of norm
exceeding $B=\ell^{B_3}$ from one of the factors as in the proof
of Proposition~\ref{mass2}. For $B_3$ sufficiently large, the errors
sum to $O(1)$. Splitting at $\sqrt M$ or $\sqrt N$ according to
the factor from which we removed the prime, we see that the last
display sums to $O(\log(2B)\log(3\ell))$ over the dyadic $P_1$.
This proves the assertion.
\end{proof}

\section{A mean square over a sparse set}\label{sec:sparse}

To save a power of the density of one factor of $mn$, we follow
\cite{fusion} and use Proposition~\ref{Gdistribution} after
Poisson summation. Let $\ell=\log(3T)$, $B\ge2$ and let
$\mathcal I$ consist of the primary $u$ with $T/B\le |u|_K\le TB$.
\begin{prop}\label{qspthm}
If $S\subset\mathcal I$, $\Delta=\#S/T+\ell^{-1}$ and
$P_\beta(r)=T^{-1/2}\sum_{u\in\mathcal I}
\beta_u\bar\chi_u(r)$, $|\beta_u|\le1$, then
\begin{equation}\label{qspin}
       \frac1{T^2}\sum_{m\in S,n\in\mathcal I}
                   |P_\beta(mn)|^2\ll B^C\Delta^{c_0}
\end{equation}
for absolute $C,c_0>0$. The same holds with conjugate
symbols. Repeated prime factors are allowed in all
three variables.
\end{prop}

Throughout the proof, \eqref{atomin} or \eqref{rectin} on
dyadic rectangles and a separate count of cube pairs give
$O(B^C)$ without a saving. Increasing $C$, we may thus assume
$\Delta$ small and $B\le\Delta^{-\alpha}$ for any sufficiently
small fixed $\alpha>0$. We allow smooth weights supported on
$[B^{-1},B]$ in each normalized variable, with logarithmic
derivatives through a sufficiently large fixed order bounded
by one. Homogeneity restores these seminorms.

\subsection{Products missing an interval of primes}

For $2\le A_0\le\ell^{1/4}$ we claim
\begin{equation}\label{roughGshort}
 \frac1{T^2}\sum_{\substack{m,n\in\mathcal I\\
              mn\ {\rm avoids}\ (A_0,\exp A_0]}}
                   |F_T(mn)|^2\ll B^C A_0^{-c}.
\end{equation}
We may assume $B\le A_0^\alpha$. Enlarging the supports of
$\Psi,W$ costs at most $O(B^C)$ in \eqref{Gprecise} and
\eqref{Gsel}. Indeed, decompose the two copies of $W$ dyadically
after expanding the square. In the first common divisor estimate
and \eqref{tempdouble}, the two lengths $U$ change by factors in
$[(2B)^{-1},2B]$, adding $O(\log(2B))$ to the logarithm in
\eqref{tempdouble}. The Schwartz seminorms of the radial transform,
the dilations on both Mellin lines in \eqref{Gpaircount} and the
integrals in \eqref{Gextraabs} cost only fixed powers of $B$.

If every prime of $mn$ has norm at most $A_0$, each
index has at most
\[
        (BT)^{1/4}\prod_{|p|_K\le A_0}
                       (1-|p|_K^{-1/4})^{-1}
                   \le (BT)^{1/4}\exp(O(A_0))
\]
possibilities. Thus $|F_T|\ll B\sqrt T$ suffices in this case.
Otherwise remove the first prime of norm exceeding $A_0$ as
in Proposition~\ref{mass2}. Its norm exceeds $\exp A_0$, so take
$P_1=2^i\exp A_0$, $i\ge0$. The resulting $d\sim D$ satisfies
$T/(4BP_1)\le D\le 2BT/P_1$, and $mn$ avoids $(A_0,P_1]$.
Apply \eqref{transferM} with $z_0=P_1^\nu$ for sufficiently
small fixed $\nu>0$, replacing $P$ by $F_T$ in $M_d$ and using a
smooth nonnegative majorant on the product range. By
\eqref{Gprecise} and injectivity of $d\mapsto d[j,k]$ for fixed
$j,k$, the error is
\[
       \ll B^C z_0^2(D z_0^2/T)^\delta\ll B^{C'}P_1^{-c}.
\]
For large $A_0$ we have $|d[j,k]|_K\le T$. Also, $d$ is prime
to the sieving primes since it avoids $(A_0,P_1]$. Thus
\eqref{Gsel}, \eqref{selbG} and the weighted count in
Lemma~\ref{Gmajor} bound the main terms by
\[
       \ll B^C\frac{\log^2(2A_0)}
            {\log(2P_1)\log(2+\min(P_1,D))}.
\]
Up to $\sqrt T$ the two logarithms in the denominator
are comparable. Above $\sqrt T$ each dyadic $D$ occurs
for $O(\log(2B))$ values of $P_1$. Summing gives
$O(B^{C'}\log^2(2A_0)(A_0^{-1}+\ell^{-1}\log(3\ell)))$
for the main terms, proving \eqref{roughGshort}.

\subsection{A sparse polynomial paired with a Gauss polynomial}

Suppose temporarily that $\beta$ is supported on a
set $S$ of squarefree moduli. For $|\gamma|_K\le B$
we have
\begin{equation}\label{qcrossnew}
  \frac1{T^2}\sum_{m,n\in\mathcal I}
         |P_\beta(mn)F_T(\gamma mn)|\ll B^C\Delta^c .
\end{equation}
Allow the enlarged support above for the test in $F_T$.
Take $A_0=\Delta^{-1/4}\le\ell^{1/4}$ and assume $B<A_0$.
For products avoiding $(A_0,\exp A_0]$, multiplication of one
coordinate by $\gamma$ preserves this condition and enlarges
the support by at most a fixed power of $B$. Cauchy--Schwarz
with \eqref{roughGshort} for $F_T$ and \eqref{rectin} for
$P_\beta$ on the full rectangle gives the saving.

For each remaining product we move its first prime of norm in
$(A_0,\exp A_0]$ from one coordinate to the other. On a dyadic
prime interval of length $R$, the resulting lengths are $T/R$
and $TR$ up to factors of $2B$. Since the selected prime is
determined by the product, the multiplicity is at most two.
On these intervals the mean square of $P_\beta$ divided by
$T^2$ is
\begin{equation}\label{shortsp}
                \ll B^C(\Delta^{1/2}+R^{-1/4}).
\end{equation}
Indeed, for $N\le T$, in the notation
of \eqref{atomin},
\[
    \sum_{u\in S,v\in\mathcal I}|K_{u,v}(N)|^2
                   \ll B^C T^2 N(\Delta+\sqrt{N/T}).
\]
To see this, majorize the $v$-interval smoothly and expand.
The $O(B^C N)$ cube pairs of
polynomial indices contribute $O(B^C T^2 N\Delta)$ by counting
$u\in S$ directly. For the remaining pairs the smooth $v$-sum
has $\ell^2$ norm $O(B^C N\sqrt T)$ by \eqref{atomin}. By
reciprocity and \eqref{rectin}, the $u$-sum with the restriction
$u\in S$ has norm $O(B^C(N\sqrt T+T\sqrt N))$. Cauchy--Schwarz
gives the last display.

Now majorize both new intervals smoothly and expand
$|P_\beta|^2$. The diagonal contributes $O(B^C\Delta)$, and
distinct squarefree moduli give a noncube pair. Cauchy--Schwarz
with the preceding estimate at $T/R$ and \eqref{atomin} at $TR$
gives \eqref{shortsp}. Summing over dyadic $R$ costs
$O(B^C(A_0\Delta^{1/2}+A_0^{-1/4}))$. Cauchy--Schwarz and
\eqref{rectin} for $F_T$ on the original pairs now prove
\eqref{qcrossnew}.

\subsection{An ordinary square with restricted moduli}

For smooth compactly supported $W$, put
$K_{u,v}(T;W)=\sum_n\bar\chi_u(n)\chi_v(n)W(|n|_K/T)$.
Conjugating the symbols in \eqref{atomin} leaves its bounds
unchanged. For $S$ consisting of squarefree moduli we claim
\begin{equation}\label{qordnew}
 \frac1{T^3}\sum_{\substack{u\in S,\ v\in\mathcal I\\
                                  v\ {\rm sf}}}
                      |K_{u,v}(T;W)|^2\ll B^C\Delta^c .
\end{equation}
We majorize the $v$-interval smoothly, retaining the squarefree
condition. The diagonal contributes $O(B^C\Delta)$. For unequal
moduli we truncate their greatest common divisor $j$ at
$|j|_K\le D$. By \eqref{atomin} with the extra coprimality
condition at $j$, the error is
$O(B^C\sum_{|j|_K>D}\tau(j)^2/|j|_K^2)\ll B^C D^{-c}$.
For the remaining $j$ write the moduli as $ju,jv$, with
$(u,v)=1$ and $(uv,j)=1$, leaving at most $\#S$ choices for $u$.
Removing coprimality at $j$ in both polynomial variables by
inclusion and exclusion gives fixed numerators of norm at most
$D^C$. Enlarging supports and seminorms by at most $(BD)^C$
keeps both variables at scale $T$.

Applying the Poisson formula in \eqref{levscalar} to the first
polynomial variable, we obtain at frequency $\xi h$ with $h$
primary and second variable $y$ the phase
\[
        \mathcal E(\xi/3)\,
        \overline{\GG(u)}\GG(v)
        \eta_\xi(u)\overline{\eta_\xi(v)}
                           \chi_u(hy)\bar\chi_v(hy),
\]
up to fixed twists. After absorbing dilations in the weights,
the prefactor is $T/(9\sqrt{|uv|_K})$. The zero frequency
vanishes. For $\Nm h\asymp 2^i T/\Nm\xi$ each required seminorm
of the kernel is $O_j((BD)^{C_j}(1+2^i)^{-j})$ for any fixed
order of decay $j$. We insert smooth cutoffs and separate the
variables by Fourier inversion in the normalized logarithmic
coordinates. Since the character in $h,y$ is nonprincipal,
\eqref{atomin} and Cauchy--Schwarz bound the normalized sum by
\[
       \ll (BD)^C(1+2^i)^{-3}(2^i/\Nm\xi)^{1/2}.
\]
We may therefore restrict to $\Nm\xi\le R$ and
$R^{-1}\le2^i\le R$ with error $O((BD)^C R^{-c})$. We shall
choose $D,R$ and the next cutoff to be at most small powers of
$\ell$.

After separation, replace $\ind_{(u,v)=1}$ by
$\sum_{l\mid u,v,\ |l|_K\le D'}\mu(l)$, keeping squarefreeness.
For unequal pairs the discrepancy is bounded by $\tau(g)$ and
supported on $g=(u,v)$ with $|g|_K>D'$. Extracting $g$ imposes
coprimality at $g$ in both $h,y$-sums, so the same two mean
squares bound the error by
\[
       \ll (BDR)^C\sum_{|g|_K>D'}\frac{\tau(g)^3}{|g|_K^2}
       \ll (BDR)^C (D')^{-c}.
\]
Equal pairs cost $O((BDR)^C D'\Delta)$ since $ju\in S$. Both
estimates concern the extended sum after separation. Poisson
summation was applied only to the original coprime pairs.

For fixed $l$, normalizing the $u$-sum by $\sqrt T$ gives the
conjugate of a polynomial as in \eqref{qcrossnew}, with the
fixed factors and the restriction $l\mid u$ included in its
coefficients. In the $v$-sum we write $v=lv_0$ and use
\[
       \GG(lv_0)\bar\chi_{lv_0}(hy)
          =\GG(l)\bar\chi_l(hy)
                           \GG(v_0)\bar\chi_{v_0}(lhy).
\]
The remaining symbols, classes and coprimality conditions give
$F_T(\gamma hy)$ with parameters and support enlargements bounded
by $(BDRD')^C$. The smooth majorant for $v$ ensures a smooth
coefficient weight. Both arguments are now $hy$, with remaining
normalization $T^{-2}$. Thus \eqref{qcrossnew} bounds the retained
terms by $O((BDRD')^C\Delta^c)$. Sufficiently many derivatives
in the initial separation absorb all polynomial growth in the
Fourier variables. Taking $D'$, then $R$, then $D$ to be
successively smaller fixed positive powers of $\Delta^{-1}$
proves \eqref{qordnew}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{qspthm}]
For a smooth nonnegative majorant $W$ of the normalized
coefficient interval, set
$Q_T(S)=T^{-3}\sum_{m,n\in S}|K_{m,n}(T;W)|^2$.
We expand the square in \eqref{qspin}, apply Cauchy--Schwarz
in the two coefficient indices to the sums over $m$ and $n$,
and majorize the weights on the coefficient indices by $W$.
A second expansion and cubic reciprocity give the upper bound
$Q_T(S)^{1/2}Q_T(\mathcal I)^{1/2}$. The second factor is
$O(B^C)$ by \eqref{atomin} and the cube count. When $S$ consists
of squarefree elements, \eqref{qordnew} bounds the first factor.

It remains to remove the squarefree condition. Let
$S_1=\{m\in S:\Nm(m/\rad m)>D\}$. We claim
$Q_T(S_1)\ll B^C D^{-c}$. For noncube pairs this follows from
Lemma~\ref{freemean} since $\Nm w(m,n)>D$. For cube pairs we
write $m=da^3$, $n=db^3$ with $d$ cubefree. On $|a|_K\sim H$
there are $O(B^C T/H)$ such pairs, which suffices for
$H\gg D^{1/6}$. Otherwise $|d/\rad d|_K\gg D^{1/2}$. Writing
$d=d_1d_2^2$ with $d_1d_2$ squarefree gives a further saving
of $O(D^{-1/2})$ on summing $|d_2|_K^{-2}$.

For $m\in S\setminus S_1$ we extract the full part of $m$ at
primes occurring with multiplicity at least two. Its norm is
at most $D^2$. For each choice we absorb its character values
into the coefficients of $P_\beta$. The remaining coordinate
ranges over a squarefree set of cardinality at most $\#S$ in
an enlarged interval. The squarefree case of \eqref{qspin}
therefore bounds this contribution by $O((BD)^C\Delta^c)$.
Choosing $D$ to be a sufficiently small positive power of
$\Delta^{-1}$ completes the proof.
\end{proof}

\section{Cancellation in the ratio of the two lengths}\label{sec:transratio}

For fixed $r=mn$, moving a prime divisor between the factors
translates the logarithm of their ratio. Following \cite{fusion},
we exploit \eqref{ratiozero} by averaging over the assignments
of the small primes of $r$, allowing the lengths to differ by
a fixed power of $\log T$.

For $UV=T^2$ and $\ell=\log(3T)$ we put
\[
      d_W(r;U,V)=\sum_{mn=r}W(|m|_K/U,|n|_K/V),
\]
where $m,n$ are primary. Throughout this section $W$ satisfies
\eqref{ratiozero} and has fixed compact support in the normalized
variables unless specified otherwise.
\begin{thm}\label{trans0}
Let $U,V,A$ be within logarithmic factors of $T$ and let
$P$ be as in \eqref{levP}. There is an absolute $\eta_0>0$
such that, under either of the following conditions,
\begin{align}
  &\max(U,V,A,T^2/A)\le T\ell^{\eta_0},\label{trsmall}\\
  &A\max(U,V)\le T^2\ell^{-\eta_1}
                          \qquad(\eta_1>0\text{ fixed}),\label{trshort}
\end{align}
one has for some $\delta>0$
\begin{equation}\label{trans0eq}
  \frac1{T^2}\sum_r |d_W(r;U,V)|\,|P(r;A)|^2
                                \ll \ell^{-\delta}.
\end{equation}
In \eqref{trsmall} the saving exponent can be taken independent
of $B_0$. In \eqref{trshort} it may depend also on $\eta_1$.

In addition, when $U=V=T$ we have
\begin{equation}\label{Gtranslate}
   \frac1{T^2}\sum_r |d_W(r;T,T)|\,|F_A(\gamma r)|^2
       \ll B_1^C\ell^{-c_3}
\end{equation}
for some absolute $c_3>0$ if $A/T,T/A,|\gamma|_K\le B_1$,
$B_1\ge2$, and the support of $W$ is contained in
$[1/B_1,B_1]^2$. The coefficient test of $F_A$ has
fixed compact support. All the estimates use fixed
seminorms of the two tests.
\end{thm}

\subsection{Exceptional sets in one coordinate}

For \eqref{trsmall} and \eqref{Gtranslate} we use
Proposition~\ref{qspthm}. For \eqref{trshort} we need a bound
free of its factor $B^C$. If $S$ lies in the $m$-interval with
$\#S\le\Delta U$ and $P$ is as in \eqref{levP} with arbitrary
bounded coefficients on squarefree moduli, then
\begin{equation}\label{qspaway}
 \frac1{UV}\sum_{m\in S,n\sim V}|P(mn;A)|^2
      \ll \Delta+\frac A T\sqrt{1+U/A}.
\end{equation}
Indeed, we majorize the $n$-interval by a smooth weight and
expand the square. The diagonal contributes $O(\Delta)$.
For distinct moduli the $\ell^2$ norm of the $n$-sums is
$O(A\sqrt V)$ by \eqref{atomin}, and that of the $m$-sums
with the restriction $m\in S$ is $O(A\sqrt U\sqrt{1+U/A})$
by \eqref{rectin}. Cauchy--Schwarz and division by $AUV$
give the second term. The same argument applies with $m$ and
$n$ interchanged.

\subsection{Averaging over small prime divisors}

Fix $1/\log 2<b_*<2<b^*<4$. For a large parameter $L$ and
an integer $J\ge2$ to be chosen, we define, for $1\le j<J$,
\[
 \mathcal P_j=\{p:L^{j/J}<\log|p|_K\le L^{(j+1)/J}\},
 \quad \mathcal P=\bigcup_j\mathcal P_j,\quad
 \sigma_j=\sum_{p\in\mathcal P_j}|p|_K^{-1}.
\]
Here $p$ runs over primary primes, so
$\sigma_j=J^{-1}\log L+o(1)$. For a squarefree product $a$
of primes in $\mathcal P$, let $k_j$ denote the number of its
prime divisors in $\mathcal P_j$. We call $a$ admissible if
\[
   b_* J^{-1}\log L\le k_j\le b^* J^{-1}\log L
                        \qquad (1\le j<J).
\]
Let $h_z$ be a family of Schwartz functions on $\R$ indexed
by $z$ in a fixed compact interval. We use the convention
\[
 \widehat h_z(\tau)=\int_\R h_z(x)e^{-i\tau x}\dd x,\qquad
 h_z(x)=\frac1{2\pi}\int_\R\widehat h_z(\tau)e^{i\tau x}\dd\tau.
\]
Set
\[
 H_a=\sup_{x,z}\left|2^{-\omega(a)}\sum_{d\mid a}
         h_z\left(x+\log|d|_K-\tfrac12\log|a|_K\right)\right|.
\]
\Needspace{9\baselineskip}
\begin{lem}[Averaging the assignments of prime factors]\label{assignlem}
There exist an integer $J\ge2$ and $C_5,\eta>0$ depending
only on $b_*,b^*$ with the following property. Suppose
$1\le R\le L^{1/(2J)}$ and each $\widehat h_z$ is smooth,
supported on $R^{-1}\le|\tau|\le 2R$, and bounded by one
along with its first $z$ derivative. Then
\begin{equation}\label{orientation0}
 L^{-2(1-1/J)}\sum_{a\ {\rm admissible}}
           \frac{2^{\omega(a)}}{|a|_K} H_a
                     \ll R^{C_5}L^{-1-\eta}
\end{equation}
uniformly for such families on a fixed compact parameter
interval and all sufficiently large $L$.
\end{lem}

\begin{proof}
Fix admissible counts $(k_1,\ldots,k_{J-1})$. In each
$\mathcal P_j$ sample $k_j$ primes independently with replacement,
giving $p$ probability $1/(|p|_K\sigma_j)$. Assign each occurrence
independently to either factor with equal probability. Its
translation of $x$ by $\pm\tfrac12\log|p|_K$ gives the averaged
Fourier multiplier $\prod_p\cos(\tau\log|p|_K/2)$, with repetitions.

For even $q$ consider the expected $q$-th power of the
$L^q(\R)$ norm of this average, treating real and imaginary parts
separately. Fourier inversion gives an integral on $\sum_i t_i=0$,
$R^{-1}\le|t_i|\le2R$. Independence bounds the absolute value
of the expected integrand by a constant times
\[
  \prod_{j=1}^{J-1}
   \left|\frac1{\sigma_j}\sum_{p\in\mathcal P_j}
             |p|_K^{-1}\prod_{i=1}^q\cos(t_i\log|p|_K/2)
   \right|^{k_j}.
\]
Let $\mathcal S_j$ be the sign vectors
$\varepsilon\in\{\pm1\}^q$ with
$|\varepsilon\cdot t|\le L^{-j/J}$, and
$d_j=q-\dim\operatorname{span}\mathcal S_j$.
Expanding the cosines shows that the factor in absolute values
for the $j$-th interval is at most
$2^{-q}\#\mathcal S_j+O_q(1/\log L)$. Indeed, for a sign vector
outside $\mathcal S_j$ the prime harmonic sum is $O_q(1)$.
By partial summation and the prime ideal theorem for $K$ with
classical exponential error, the main term is the integral of
$e^{i\tau v}/v$ from $L^{j/J}$ to $L^{(j+1)/J}$, where
$|\tau|>L^{-j/J}/2$. Integration by parts suffices, and the
error is uniform for the stated $R$. The all-ones vector lies in
each $\mathcal S_j$ since $\sum_i t_i=0$. Thus raising the bound
to $k_j=O(\log L)$ costs at most a constant relative to its main
term.

We have $2^{-q}\#\mathcal S_j\le\min(2^{-d_j},C_*/\sqrt q)$
for some absolute $C_*$. The first bound follows by projecting
the span onto $q-d_j$ independent coordinates. For the second
we can make all $t_i$ positive by changing signs. If one set of
positive signs were properly contained in another, the two
signed sums would differ by at least $2/R>2L^{-1/J}$. Thus
these sets form an antichain, and the second bound follows
from Sperner's theorem.

For each fixed choice of the nested sets $\mathcal S_j$ the
volume on the hyperplane is
\[
          \ll_q (1+R)^q
                 L^{-\sum_{j=1}^{J-1}(q-1-d_j)/J}
\]
where the constant may also depend on $J$. Indeed, starting
with the all-ones vector, we successively extend a basis of
each span to one of the next span in decreasing order of $j$.
Each new linear form chosen at level $j$ is bounded by
$L^{-j/J}$. The rank on the hyperplane at that level is
$q-1-d_j$, giving the exponent in the display. Only finitely
many changes of coordinates occur for fixed $q,J$.

Since $b_*\log2>1$, we can choose $q$ even and sufficiently
large that
\[
 b_*\max(d\log2,\log(\sqrt q/C_*))\ge d+3\qquad (0\le d<q).
\]
We next choose $J$ with $(1-1/J)(q+2)\ge q+1$. The lower bound
on $k_j$ now gives $O(L^{-\sum_j(d_j+3)/J})$ for the integrand.
Multiplying by the volume and summing over the finitely many
choices of $\mathcal S_j$ bounds the expected moment by
$O(R^C L^{-q-1})$.

Convolving with a smooth kernel whose Fourier transform equals
one on the support of $\widehat h_z$ bounds the supremum in $x$
by $R^{O(1)}$ times the $L^q$ norm. The same moment bound holds
for the first $z$ derivative. The fundamental theorem of calculus
and H\"older's inequality thus bound the expected supremum in
$x,z$ by $O(R^{C_5}L^{-1-1/q})$. Restrict this nonnegative
average to samples of distinct primes. For each vector of counts,
multiplication by $\prod_j(2\sigma_j)^{k_j}/k_j!$ gives the weight
$2^{\omega(a)}/|a|_K$ after summing over orders. The multipliers
sum to at most $\exp(2\sum_j\sigma_j)\ll L^{2(1-1/J)}$, proving
\eqref{orientation0} with $\eta=1/q$.
\end{proof}

\subsection{The translation estimate}

\begin{proof}[Proof of Theorem~\ref{trans0}]
For \eqref{Gtranslate} write $P(r)=F_A(\gamma r)$ and assume
$B_1\le\ell^{\eta_0}$ with $\eta_0>0$ sufficiently small.
Otherwise the dyadic bound $O(B_1^C)$ from \eqref{rectin}
suffices on increasing $C$. In the other cases put $B_1=2$.

With $\eta$ as in Lemma~\ref{assignlem}, we fix
$0<3\epsilon<\eta$, put $L=\ell^{1/4}$, and consider the
additional interval of primes
\begin{equation}\label{largep0}
               L^{1+2\epsilon}<\log|p|_K\le L^{1+3\epsilon}.
\end{equation}
Require $r=mn$ to have a prime divisor in \eqref{largep0} and
admissible counts $k_j$, for now counted with multiplicity.
If either condition fails, at least one factor fails the
corresponding condition with count thresholds halved. Such
factors have proportion $O(L^{-c})$ in each interval. Indeed,
\[
 \sum_{|u|_K\le x}\prod_p z_p^{v_p(u)}
       \ll x\exp\left(\sum_{|p|_K\le x}\frac{z_p-1}{|p|_K}\right),
       \qquad 0<z_p\le z_+<2 .
\]
To prove this, bound the harmonic sum by its Euler product.
For $|u|_K\ge\sqrt x$ insert $\log|u|_K$, expand over prime
powers and divide by $\tfrac12\log x$, using
$\sum_{|p|_K^j\le x}z_p^j\log|p|_K\ll x$, summed over primes
$p$ and $j\ge1$. For bounded $j$ this follows from the prime ideal
estimate. For $j>j_0$ use $x^{1/j}\le x^{1/j_0}$ and sum
$z_+^j$ up to $\log x/\log 2$, taking
$1/j_0+\max(0,\log z_+/\log 2)<1$. The harmonic bound suffices
for $|u|_K<\sqrt x$.

In one interval $\mathcal P_j$ we choose $z_p=z$ with
$z=b_*/2$ or $b^*/2$ and put $z_p=1$ elsewhere. The resulting
exponent of $L$ in the exceptional proportion is
$-(1-z+z\log z)/J<0$. For the interval \eqref{largep0} we may
take any $0<z<1$ there. All primes used have norm $T^{o(1)}$.

We write the resulting proportion as $O(L^{-\nu})$ for a fixed
$\nu>0$. In \eqref{trsmall} and \eqref{Gtranslate} we apply
\eqref{qspin} to the exceptional coordinate. Including the
changes in the supports and the normalization, this gives
\[
    \ll \ell^{C\eta_0}
          \big(\ell^{C\eta_0-\nu/4}+\ell^{-1}\big)^{c_0}.
\]
Thus $\eta_0$ can be chosen independently of $B_0$. In
the remaining case \eqref{trshort} gives
$A/T+\sqrt{A\max(U,V)}/T\ll\ell^{-\eta_1/2}$,
so \eqref{qspaway} gives
$O(\ell^{-\nu/4}+\ell^{-\eta_1/2})$. These estimates
bound the exceptional pairs before combining their products.

We put $t=|mn|_K/T^2$ and
$x=\frac12\log(|m|_K/|n|_K)-\frac12\log(U/V)$.
By \eqref{ratiozero}, the function
$h_{\log t}(x)=W(\sqrt t\,e^x,\sqrt t\,e^{-x})$ has integral
zero in $x$. We choose $R=L^\beta$ with $\beta>0$ sufficiently
small and retain the frequencies $R^{-1}\le|\tau|\le2R$
using smooth cutoffs. The retained transforms are smooth, with their size and first
parameter derivative bounded by fixed seminorms, so after
normalization Lemma~\ref{assignlem} applies. For fixed supports
the suprema of the discarded functions over unit intervals in
$x$, uniformly in $t$, sum to $O(R^{-1})$. Indeed, the zero at
$\tau=0$ and integration by parts bound the low frequencies by
$O(R^{-2}(1+|x|/R)^{-2})$, while the high frequencies decay
rapidly.

Each unit interval in $x$ contributes $O(\ell_2^C)$ to the
normalized mean square by \eqref{mass2eq}, since the product range
is fixed. For $F_A$, dyadic subdivision of
$t\in[B_1^{-2},B_1^2]$ and \eqref{rectin} give $O(B_1^C)$.
The original $x,\log t$ ranges have length $O(\log(2B_1))$,
so the Fourier bounds and rescaling of the parameter to a fixed
interval in \eqref{orientation0}, including its first derivative,
cost at most $B_1^C$. Discarded frequencies thus contribute
$O(B_1^C\ell_2^C/R)$.

The retained functions satisfy
$O_j(B_1^{C_j}R^{j+1}(1+|x|)^{-j})$ for each required $j$.
For sufficiently small $\eta_0$, summing over unit intervals as
above makes the absolute contribution of $|x|>L^{1+\epsilon}$
negligible. We use this estimate for discarded products and for
whole groups of assignments lying in the tail. We impose no
cutoff on individual assignments of a retained group.

For each remaining $r$ we select its first prime $p$ in
\eqref{largep0}. For a pair with $|x|\le3L^{1+\epsilon}$,
dividing the factor containing $p$ by $p$ gives a divisor
$d$ of $r$. Its norm belongs to one of $O(L^{1+3\epsilon})$
dyadic intervals $d\sim D$, where $D=Te^{-s}$ and
\[
           \tfrac12 L^{1+2\epsilon}\le s\le 2L^{1+3\epsilon}.
\]
Indeed, the initial shift $\tfrac12\log(U/V)$ is
$O_{B_0}(\log\ell)$, which is smaller than the margins in
these inequalities. Each $(r,d)$ arises from at most two pairs.

For a smooth nonnegative majorant $\Psi$ of the product range
we put
\[
          w(r)=T^{-2}\Psi(|r|_K/T^2)|P(r;A)|^2 .
\]
We write $M_d=\sum_{d\mid r}w(r)$. For $P=F_A(\gamma\,\cdot)$
we apply \eqref{Gprecise} at $\gamma d$ with
$z=|\gamma|_K T^2/A^2$ and multiply by $A^2/T^2$. Decomposing
$\Psi$ into dyadic dilations if necessary introduces at most
$O(B_1^C)$ in the errors. After sieving with primes coprime to
$d\gamma$, \eqref{Gsel} bounds the main terms by
$O(B_1^C|d_3|_K/(|d|_K G(z_0)))$. Without the sieve the same
bound holds with $G=1$. For the two polynomials in \eqref{levP}
we use \eqref{levelbd} and the diagonal estimate in \eqref{Gsel}.

We next remove products divisible by $p'^2$ for some
$p'\in\mathcal P$. On each interval $d\sim D$ their contribution
is at most a constant times $\sum_{p'}\sum_{d\sim D}M_{[d,p'^2]}$.
For fixed $p'$ the map $d\mapsto[d,p'^2]$ has multiplicity at
most three. Thus the total error in \eqref{levelbd} or
\eqref{Gprecise} is $O(\ell^C\exp(O(L)-\delta s))$.
The main terms contribute $O(B_1^C\sum_{p'}|p'|_K^{-2})$.
Indeed, writing $d=(p')^h d'$ with $(d',p')=1$, we have
\[
 \sum_{h\ge0}|p'|_K^{\lfloor\max(h,2)/3\rfloor-\max(h,2)}
                      \ll |p'|_K^{-2},
\]
and $\sum_{d'\sim D'} |d'_3|_K/|d'|_K\ll1$ on every
nonempty scale. These two estimates are sufficient after summing
the intervals. We may now assume the entire $\mathcal P$-part
$a$ is admissible. In particular $\log |a|_K\ll L\log L$.

Let $r_{\mathcal P}$ denote the part of $r$ supported
on $\mathcal P$. For each fixed admissible $a$ and each of the
intervals $d\sim D$ above, we claim
\begin{align}
 \sum_{d\sim D}\ \sum_{\substack{d\mid r\\r_{\mathcal P}=a}} w(r)
  &\ll B_1^C\frac{2^{\omega(a)}}{|a|_K}L^{-2(1-1/J)}
             +\ell^C\exp(O(L\log L)-\delta s).
 \label{marked0}
\end{align}
Write $a=a_1a_2$ with $a_1=(a,d)$, and put $d=a_1d'$,
$r=ad'n'$. Both $d'$ and $n'$ avoid $\mathcal P$. We apply
\eqref{selbs} to $n'$ with $z_0=\exp(C_6L\log L)$ for fixed $C_6>0$, omitting
the primes dividing $a$ from the sieve. In the case of $F_A$
all primes in $\mathcal P$ have norm greater than $|\gamma|_K$.
As in the proof of \eqref{selbG}, the mean logarithm of the norm
is $O(L)$, and omitting the $O(\log L)$ primes dividing $a$
changes the product by a bounded factor. This gives
$1/G(z_0)\ll L^{-(1-1/J)}$.

For fixed $j,k$, the map $d'\mapsto ad'[j,k]$ is injective.
All indices in the distribution estimates are at most
$T\exp(-s+O(L\log L))$, so summing over $j,k$ and the divisors
$a_1$ gives the error in \eqref{marked0}. For the main terms
we apply \eqref{Gsel} and use $(ad')_3=d'_3$. We also have
\[
  \sum_{\substack{d'\sim D/|a_1|_K\\ d'\ {\rm avoids}\ \mathcal P}}
                      \frac{|d'_3|_K}{|d'|_K}
                       \ll L^{-(1-1/J)}.
\]
Indeed, $D/|a_1|_K=T^{1-o(1)}$. For $|d'_3|_K\le T^{1/8}$ the
cubefree part has scale exceeding $T^{1/2}$. Drop the
cubefree restriction and apply the same sieve with
$z_0=T^{o(1)}$, bounding the lattice error as in \eqref{avoidd}.
The weight $|d'_3|_K^{-2}$ gives a negligible tail. This provides
the second factor $L^{-(1-1/J)}$. Summing over $2^{\omega(a)}$
choices of $a_1$ proves \eqref{marked0}.

Finally, group the pairs by writing $r=am_0n_0$. For
$d_1\mid a$ the assignment $(d_1m_0,(a/d_1)n_0)$ gives
\[
 x=x(m_0,n_0)+\log|d_1|_K-\tfrac12\log|a|_K .
\]
Since $\tfrac12\log|a|_K\ll L\log L=o(L^{1+\epsilon})$, all
assignments with $|x(m_0,n_0)|\le2L^{1+\epsilon}$ lie in
$|x|\le3L^{1+\epsilon}$. Otherwise the entire group lies in
the negligible tail. For each retained group, the sum of the
Fourier weights is bounded by $2^{\omega(a)}H_a$. Equivalently,
each assigned pair can be counted with weight $H_a$ in the
majorant \eqref{marked0}. Since there are at most
$\exp(O(L\log L))$ possible $a$, the exponential errors remain
negligible. Summing the main terms by \eqref{orientation0}
and including the $O(L^{1+3\epsilon})$ intervals for $d$ gives
\[
                \ll B_1^C L^{1+3\epsilon} R^{C_5}L^{-1-\eta}.
\]
We choose $0<\beta<1/(2J)$ so that $\beta C_5<\eta-3\epsilon$.
Adding the Fourier error gives
\[
 \ll B_1^C\big\{\ell_2^C L^{-\beta}
                         +L^{-(\eta-3\epsilon-\beta C_5)}\big\}.
\]
Both terms save a fixed power of $\ell$ since $L=\ell^{1/4}$.
Together with the bounds for the exceptional products, this
proves both assertions.
\end{proof}

\section{A mean square on short conductor intervals}\label{sec:realstrip}

For the sharp cutoff we need a short interval estimate uniform
in the ratio of the conductor factors. The functional equation
in one factor converts a Mellin zero of the conductor weight
into \eqref{ratiozero}.

Use the normalized polynomials of Section~\ref{sec:tails} and
put $Q=MJ$, $M\ge J$, $N_0=\sqrt Q$,
\[
     x=\log(M/N_0),\qquad \ell=\log(3Q),\quad
                      \ell_2=\log(3\ell).
\]
We may fix or sum over the local types at $\la$ and interchange
the two orientations. Let $\mathcal I$ be any interval of length
at most $\Delta Q$, $0<\Delta\le1$, in the range $q_\chi\asymp Q$,
with either endpoint included or excluded.

\begin{prop}\label{realstrip}
There exist absolute constants $c,C>0$ and a positive integer
$k$ such that, for $L\ge1$ and $z=|\log(L/N_0)|$, the primitive
characters on the specified rectangle satisfy
\begin{align}
 \sum_{q_\chi\in\mathcal I}
   \left|\sum_n\frac{\chi(n)}{\sqrt{\Nm n}}
                         w_0(\Nm n/L)\right|^2
  &\ll \|w_0\|_k^2 Q\left(\Delta+
          \Delta^{-C}\min\{\ell^{-c},\ell^C e^{-c(x+z)}\}\right).
 \label{realstripbd}
\end{align}
\end{prop}

\subsection{The auxiliary smooth sum}

Use primary indices and the character $\theta\chi_a\bar\chi_b$,
extended by zero at primes dividing $ab$. Sum over all primary
$a,b$ with weight
\[
        f(\alpha,\beta)=\Phi(\alpha\beta)\Omega(\alpha/\beta),
            \qquad \alpha=|a|_K/M,\quad\beta=|b|_K/J .
\]
Write $\mathcal E_{M,J,L}(\Phi,\Omega)$ for the terms with
$mn^2\notin\cube$ in the expanded mean square. All weights are
smooth with fixed compact support. We suppress their fixed
seminorms, squared for the polynomial weight. With
$s=\log(N_0/L)$ and $s_\pm=\max(\pm s,0)$, we claim
\begin{align}
 |\mathcal E_{M,J,L}(\Phi,\Omega)|
       &\ll Q e^{-s},\label{Etriv}\\
 |\mathcal E_{M,J,L}(\Phi,\Omega)|
       &\ll Q \ell^C e^{C s_- -c(x+s_+)}, \label{Egap}\\
 |\mathcal E_{M,J,L}(\Phi,\Omega)|
       &\ll Q \ell^{-c} e^{C s_-}
                 \qquad\text{if }\ \ph(1/2)=0 ,\label{Ezero}
\end{align}
uniformly for $0\le x\le\tfrac12\log Q$.

Separate $f$ by Fourier inversion. Cauchy--Schwarz over $m,n$
applied to the two sums in $a,b$ and \eqref{atomin} give
$O(L\sqrt Q)=O(Qe^{-s})$, proving \eqref{Etriv}. Similarly,
\eqref{freemeanbd} bounds the part with $\Nm w(m,n)>D$ by
\begin{equation}\label{Eremoved}
                   \ll Q e^{-s}D^{-\delta}.
\end{equation}
We may assume $|s|\le\zeta\log Q$ for sufficiently small fixed
$\zeta>0$. Otherwise \eqref{Etriv} suffices upon decreasing $c$
and increasing $C$, since $x\le\tfrac12\log Q$.

\subsection{The functional equation and the vanishing condition}

As in Section~\ref{sec:tails}, write $m=s_1u$, $n=s_2v$ with
$s_1s_2=w(m,n)$, so $uv$ is squarefree and prime to $s_1s_2$.
By \eqref{Eremoved} take $|s_1s_2|_K\le D$. Choose all cutoffs
at most small fixed powers of $Q$, so $u,v$ are nonunits for
large $Q$ since $|m|_K,|n|_K\asymp L$.

The character in $a$ is induced by a primitive Kummer character
$\xi$, which is nonprincipal since $mn^2\notin\cube$. On fixing
the class at three, its conductor has norm $F=c_0|uv|_K$ with
$1\ll c_0\ll D^C$. The character in $b$ is the conjugate of that
in $a$. We remove the extra coprimality conditions in both sums
by inclusion and exclusion at divisors of $\rad(3s_1s_2)$.
In the $a$-sum we pass to the full ideal series, removing the
local Euler factor at $\la$ by two dilations if necessary. We
retain primary generators throughout the $b$-sum. There are
$O(D^C)$ choices of these data. The new lengths are
$M_1=M/D_1$, $J_1=J/D_2$, where $1\le D_i\ll D^C$ up to fixed
factors. The weight in the new normalized arguments is still $f$.

Applying \eqref{rawFE} in $a$ gives, with dual index $e'$,
\begin{equation}\label{strans}
 \widetilde f(y,z)=\av2 (\mathcal M_1 f)(1-\rho,z)
                    \frac{\Gamma(\rho)}{\Gamma(1-\rho)}y^{-\rho}\dd\rho,
 \qquad y=\frac{\Nm e'\,M_1}{c_K F},\quad z=\frac{\Nm b}{J_1}.
\end{equation}
Here $\mathcal M_1$ is the Mellin transform in the first
variable and $b$ the remaining second variable. The $z$-support
stays compact. Shifting past the simple pole at $\rho=0$ gives
boundedness as $y\to0$, and shifting right gives rapid decay as
$y\to\infty$, also for all required logarithmic derivatives.

The key identity for \eqref{Ezero} is
\begin{align}
       \widehat{\widetilde f}(\rho,\rho)
    &=\frac{\Gamma(\rho)}{\Gamma(1-\rho)}\widehat f(1-\rho,\rho)
      =\frac{\Gamma(\rho)}{2\Gamma(1-\rho)}
                    \ph(1/2)\widehat\Omega(1/2-\rho) .
 \label{stripzero}
\end{align}
The second equality uses product and quotient coordinates with
logarithmic Jacobian $1/2$. The left side is the Mellin transform
of $t\mapsto\int_0^\infty\widetilde f(y,t/y)\dd y/y$.
Thus $\ph(1/2)=0$ implies \eqref{ratiozero} for every $u,v$,
independently of $F$. A cutoff in $yz$ preserves this vanishing,
whereas one in $y$ alone need not.

Write $e'=\la^h e$ with $e$ primary. The natural length of $e'$ is
\[
                  E_*=c_K c_0 U V/M_1,\qquad
           U=L/|s_1|_K,\quad V=L/|s_2|_K .
\]
Both $E_*/J$ and $J/E_*$ are $O(D^C e^{2|s|})$. After division
by $Q$ and before normalizing the $u,v$-sums, the prefactor is
$O(M_1/(Q L\sqrt F))=O(D^C/(J L^2))$. We absorb the remaining
real powers into smooth weights of the normalized variables.
By cubic reciprocity and \eqref{rootfac}, the variable part of
the phase is
\[
                  \GG(u)\overline{\GG(v)}
                         \bar\chi_u(be)\chi_v(be).
\]
The remaining factors are fixed twists and coprimality conditions
on $u,v$ of norms $O(D^C)$ and a bounded function of $be$.
Indeed, after removing extra coprimality away from three, the
fixed primitive part of $\bar\xi$ occurs at $be$. Symbols at
the extracted divisors supply the twists of $u,v$. Separating
powers of $\la$ and classes of $u,v$ by finite Fourier inversion
leaves a bounded linear combination of ray characters of $be$
with conductor norms $O(D^C)$ and possible extra zeros.

For $B\ge2$ we restrict to $\Nm\la^h\le B$ and insert a smooth
cutoff in $yz$ to $[B^{-1},B]$, allowing fixed enlargements.
After division by $Q$, the discarded terms contribute
\begin{equation}\label{Edyadic}
                       \ll D^C e^{C|s|} B^{-c_1}.
\end{equation}
Indeed, when $y\asymp Y$ the primary variable $e$ has length
$\asymp E_*Y/3^h$. On each dyadic interval we separate the
four variables by Fourier inversion. For fixed frequencies,
applying \eqref{atomin} with fixed twists as explained after
Lemma~\ref{freemean}, followed by Cauchy--Schwarz over the
distinct coprime $u,v$, bounds the sum of the absolute values
of the products of the $b,e$-sums by
$O(D^C UV\sqrt{J_1 E_*Y/3^h})$, up to polynomial factors in
the frequencies. The Fourier densities decay rapidly. The
resulting factor $\sqrt{Y/3^h}$, together with arbitrary decay
as $Y\to\infty$, gives \eqref{Edyadic}.

In the retained sum we separate only the normalized $u,v$
variables, keeping the joint weight in $b,e$. Its seminorms
and the enlargement of its support are bounded by
$(D B e^{|s|})^C$, with rapid decay in the Fourier variables.
When $\ph(1/2)=0$, this weight still satisfies \eqref{ratiozero}
by linearity and invariance under independent dilations.

\subsection{The diagonal created by removing coprimality}

Keeping $u,v$ squarefree, replace $\ind_{(u,v)=1}$ in the
separated expression by $\sum_{k\mid(u,v),\ |k|_K\le K_0}\mu(k)$.
For unequal $u,v$ the error after division by $Q$ is
\begin{equation}\label{Egcd}
                  \ll (D B e^{|s|})^C K_0^{-c_2}.
\end{equation}
The discrepancy is bounded by $\tau(g)$ and supported on
$g=(u,v)$ with $|g|_K>K_0$. Write $u=gu'$, $v=gv'$. Since
$u'\ne v'$ and both are prime to $s_1s_2$, the characters in
$b,e$ remain nonprincipal away from the fixed twists. Repeat
the estimate for \eqref{Edyadic} with $UV/|g|_K^2$ in place of
$UV$. Coprimality at $g$ costs at most $\tau(g)^2$, so summing
over $g$ gives \eqref{Egcd}.

For each $k$ the truncation introduces $O(L/|k|_K)$ pairs
with $u=v$. Trivial bounds in $b,e$ give a total normalized
contribution
\begin{equation}\label{Eequal}
             \ll (D B e^{|s|})^C e^{-x}\log(2K_0).
\end{equation}
If $\ph(1/2)=0$, this is also
$\ll_\eps(D B e^{|s|})^C Q^\eps J^{1/2}/L$.
Indeed, only the fixed character of $be$ with $(be,u)=1$
remains. Remove this condition by inclusion and exclusion and
count both variables by residue classes. The simultaneous main
term vanishes since \eqref{ratiozero} forces the joint Mellin
transform at $(1,1)$ to vanish after dilations and product
cutoffs. The two single errors and their product cost
$O_\eps((D B e^{|s|})^C Q^\eps J^{3/2})$ per pair. Summing
with prefactor $O(D^C/(J L^2))$ proves the claim, absorbing
divisor factors in $Q^\eps$. This saves a power for the small
displacements under consideration. Equal pairs occur only in
the extended sum, so the primitive root number formula was
applied solely to coprime moduli.

\subsection{Bounds with and without the vanishing condition}

For each retained $k$ we extract $k$ from both $u,v$ and apply
\eqref{twistmult}. We obtain the product
\[
     F_{U/|k|_K}(\gamma_1 be)
           \overline{F_{V/|k|_K}(\gamma_2 be)},
 \qquad |\gamma_i|_K\ll(D K_0)^C,
\]
possibly with different weights and class characters in the two
polynomials. All other symbols and coprimality conditions involving
$b,e$ depend only on $be$. After normalizing the polynomials and
dividing by $Q$, the prefactor is $O(D^C/(J L |k|_K))$.

Taking absolute values before grouping by $be$, we have
$\max(Z/J^2,J^2/Z)\ll(D B e^{|s|})^C$ for the product $Z$ of
the lengths on each dyadic rectangle. Cauchy--Schwarz and
Lemma~\ref{Gmajor} bound the total by
\begin{align}
  &\ll (D B K_0 e^{|s|})^C \ell^C
                     \frac{J^2+(LJ^2)^{2/3}}{J L}
    \ll (D B K_0 e^{|s|})^{C'}\ell^C e^{-x/3}.
 \label{Evert}
\end{align}
Here we apply Lemma~\ref{Gmajor} for $x\le\zeta\log Q$, choosing
$\zeta$ and the exponents of $Q$ in the three cutoffs sufficiently
small. For $x>\zeta\log Q$ we group $b,e$ by product with
multiplicity $O_\eps(Q^\eps)$. Lemma~\ref{rightmean} then gives
the same estimate with $Q^\eps$ in place of $\ell^C$, on taking
a smaller initial $\eps$ if necessary. It also covers bounded
$Z$ after a fixed enlargement. Taking $\eps<\zeta/12$ absorbs
this factor on replacing $e^{-x/3}$ by $e^{-x/4}$. When
$x,|s|\le C_8\ell_2$ and the cutoffs are bounded by fixed powers
of $\ell$, the second assertion of Lemma~\ref{Gmajor} allows us
to replace $\ell^C$ in \eqref{Evert} by $\ell_2^C$.

For $\ph(1/2)=0$ group by $be$ before taking absolute values,
since all factors outside the joint weight are constant on
each set of factorizations. By \eqref{stripzero} the joint
weight satisfies \eqref{ratiozero}. Applying \eqref{Gtranslate}
of Theorem~\ref{trans0} with
$2|F_1F_2|\le|F_1|^2+|F_2|^2$ gives
\begin{equation}\label{Ehoriz}
           \ll (D B K_0 e^{|s|+x})^C \ell^{-c_3}.
\end{equation}
This includes the enlarged supports and the ratio $J/L$.
The two coefficient seminorms grow at most polynomially in the
Fourier variables.

In \eqref{Evert} we take
$K_0=2e^{\alpha_3 x}$, $B=2e^{\alpha_2 x}$ and $D=2e^{\alpha_1 x}$.
We first choose $\alpha_3>0$ small enough to preserve a saving
in \eqref{Evert} and \eqref{Eequal}, then $\alpha_2$ small
enough for \eqref{Egcd}, and finally $\alpha_1$ small enough
for \eqref{Edyadic}. Combining these estimates with
\eqref{Eremoved} gives $O(Q\ell^C e^{-c x+C|s|})$.
Interpolating this bound with \eqref{Etriv}, giving the former
a sufficiently small positive exponent, yields \eqref{Egap}.
For $x,|s|\le C_8\ell_2$ the same argument gives \eqref{Egap}
with $\ell^C$ replaced by $\ell_2^C$.

For \eqref{Ehoriz} we choose $K_0,B,D$ in the same order as
successively smaller positive powers of $\ell$ and use the
improved estimate for equal pairs. This proves \eqref{Ezero}
when $x,|s|\le\alpha_0\ell_2$ for sufficiently small fixed
$\alpha_0>0$. For $x+s_+\ge\alpha_0\ell_2$ we use the version
of \eqref{Egap} with loss $\ell_2^C$ up to a sufficiently large
fixed multiple of $\ell_2$, and \eqref{Egap} itself beyond that
range. For $s_-\ge\alpha_0\ell_2$, \eqref{Etriv} suffices after
increasing $C$ in \eqref{Ezero}.
\begin{proof}[Proof of Proposition~\ref{realstrip}]
For primary indices and fixed local type, majorize the conductor
interval and rectangle by the nonnegative weight $f$ above.
Take $\Omega$ fixed and $\Phi$ bounded on a support of length
$O(\Delta)$ with seminorms $O(\Delta^{-C})$. The fixed conductor
factor $3^e$ changes only the location and implied constants.
By positivity we may sum over all primary pairs.

The terms with $mn^2\in\cube$ contribute
$O(Q(\Delta+M^{-1/2}))$. Indeed, there are $O(L)$ such pairs
$m,n$ on this scale, and for each $b$ the lattice estimate
counts $O(M\Delta+\sqrt M)$ admissible $a$. For the remaining
terms, \eqref{Egap} gives the estimate with exponential decay.
For the logarithmic saving take a fixed smooth $\Phi_0$ with
$\widehat\Phi_0(1/2)=1$. Apply \eqref{Ezero} to
$\Phi-\ph(1/2)\Phi_0$ and \eqref{Etriv} to $\ph(1/2)\Phi_0$,
using $\ph(1/2)\ll\Delta$. For $1\le L\le N_0$
we have $s=z$, so this gives \eqref{realstripbd}. The error
$M^{-1/2}$ is absorbed on decreasing $c$, since $M\ge\sqrt Q$
and $x+z\le\log Q$. For $L>N_0$ the argument so far gives
the same bound with $z$ set to zero and an additional factor
$(L/N_0)^C$.

For the full polynomial, separate the powers $\la^h$ at each
character. The preceding bounds apply at lengths $L/3^h$ with
no larger loss. Nonempty lengths below one can be rescaled to
one with bounded seminorms by the fixed support. Minkowski's
inequality then sums the weights $3^{-h/2}$.

For $L>N_0$ apply the functional equation to the full
polynomial before enlarging the sum over the characters.
On a nonempty interval of length $L'=e^u Q/L$ the transformed
weight decays geometrically as $u\to-\infty$ and faster than
any fixed exponential as $u\to+\infty$. Fourier inversion in
$q_\chi/Q$ separates the conductor dependence. For $L'>N_0$ the
additional factor is at most $e^{C u_+}$, where $u_+=\max(u,0)$,
and
$\max(\log(N_0/L'),0)\ge z-u_+$.
Thus Minkowski's inequality and summation over the dyadic
lengths $L'$ give \eqref{realstripbd}.
\end{proof}

In particular, for two normalized polynomials of lengths $U,V$
on a conductor rectangle, replacing a sharp endpoint by a smooth
weight with transition width $\Delta Q$ introduces an error
\begin{align}
       \ll Q\left(\Delta+\Delta^{-C}
              \min\{\ell^{-c},\ell^C e^{-c(x+|\log(U/N_0)|
                                        +|\log(V/N_0)|)}\}\right)^{1/2}.
 \label{stripcost}
\end{align}
Indeed, we apply Cauchy--Schwarz, using \eqref{realstripbd} for
the polynomial with larger $|\log(L/N_0)|$ and
Lemma~\ref{freemean} for the other. Decreasing $c$ absorbs the
passage from the maximum to the sum of the two absolute logarithms.
We may include arbitrary bounded phases depending on the character,
as well as a smooth joint weight in the original normalized
variables by Fourier inversion.

For $Hmn\in\cube$, bounded weights and $0<\delta<1/6$,
the contribution is $O_\delta(Q(UV)^{-\delta})$ uniformly in
$H$. There are $O(Q)$ characters. Writing $r=mn=r_H b^3$ as
in \eqref{sumcub} and using $\Nm r\asymp UV$, we obtain
\[
 \sum_{\substack{\Nm m\asymp U,\,\Nm n\asymp V\\Hmn\in\cube}}
       \frac{1}{\sqrt{\Nm(mn)}}
 \ll (UV)^{-\delta}\tau(r_H)(\Nm r_H)^{-1/2+\delta}
      \sum_b \tau(b^3)(\Nm b)^{-3/2+3\delta}
 \ll_\delta (UV)^{-\delta}.
\]
Here the series converges absolutely, and the factor involving
$r_H$ is bounded by the divisor estimate. In particular, these
terms admit a power saving on the scales $UV\ge Q^{1-2\zeta_1}$
of Section~\ref{sec:newrect}, where $\zeta_1<1/2$.

\Needspace{18\baselineskip}
\section{The noncube sum near the conductor}\label{sec:newrect}

We combine the estimates for unequal lengths with the cancellation
among factorizations from Section~\ref{sec:transratio}. The bound
must decay in three parameters, since we shall sum over the two
conductor factors, the two factors of $r$ and the size of $r$
relative to the conductor.

Fix the local character at $\la$ in \eqref{defbox} and take $M\ge J\ge1$,
$U\ge V\ge1$ by symmetry. Put $Q=MJ$, $N_0=\sqrt Q$, $\ell=\log(3Q)$,
$\ell_2=\log(3\ell)$ and
\begin{equation}\label{xyt}
 T=\sqrt{UV},\quad x=\log(M/N_0),\quad
           y=\log(U/T),\quad t=\log(T/N_0).
\end{equation}
\begin{thm}\label{newrect}
There exist $c>0$, $0<\zeta_1<1/2$ and a positive integer $k$
such that, uniformly for the lengths in \eqref{xyt} satisfying
$|t|\le\zeta_1\log Q$, we have
\begin{equation}\label{newrectbd}
       |S_+(M,J;U,V)|\ll_H \|\mathcal W\|_k Q\ell^{-c}
                                   e^{-c\max(x,y,|t|)} .
\end{equation}
The same bound holds, with the same implied constant, if the
sum is further restricted to $q_\chi$ in any interval. In particular, for each $N>0$ the factor
$\ell^{-c}e^{-c\max(x,y,|t|)}$ is $O_N(\ell^{-N})$ when
$\max(x,y,|t|)\ge C_N\ell_2$ for a sufficiently large $C_N$.
\end{thm}

\begin{proof}
We first take smooth weights and suppress $H$ and a fixed seminorm of
$\mathcal W$. Put $S=Q^{-1}S_+$ and $\dot S=\partial_y S$ at fixed
$Q,x,t,\mathcal W$. We shall integrate $\dot S$ from a point where
reflection of the longer polynomial gives cancellation. For fixed
conductor coordinates write $W_*(u,v)$ for the original test.
Since $U=Te^y$, $V=Te^{-y}$, the new test is
$W=(-u\partial_u+v\partial_v)W_*$ and
\[
 \int_0^\infty W(u,z/u)\frac{\dd u}u
   =-\int_0^\infty\frac{\dd}{\dd u}W_*(u,z/u)\dd u=0
          \qquad(z>0).
\]
Thus \eqref{ratiozero} holds also after Fourier inversion in the conductor
variables, separate dilations and multiplication by a smooth function of
$uv$. Fix $0<\zeta_0<1/500$ and $0<\zeta_1<\zeta_0$ sufficiently small.
We may take $Q$ large.

\subsection{Reflection in the longer conductor variable}
For $2\le D,D_*\le Q^\sigma$, with $\sigma>0$ sufficiently small, we claim
\begin{align}
 |S| &\ll D^{-c_1}+ D^C e^{t/2}\qquad(t\le0),\label{Smallt}\\
 |\dot S| &\ll D^{-c_1}
       +D^C e^{C|t|}\big(D_*^{-c_1}+D_*^C\ell^C e^{-c_1 x}\big).
 \label{dotfar}
\end{align}
We require $y\le3x/4$ or $x,y\le\zeta_0\log Q$ only in \eqref{dotfar}.

Expand $\mu^2(AB)=\sum_{l^2\mid AB}\mu(l)$ and first take $|l|_K>D$.
Use the full polynomials, imposing the unit condition. Since
$\Nm w(A,B)\ge |l|_K^2$ and the multiplicity is at most
$\tau(w(A,B))$, Lemma~\ref{freemean} and Cauchy--Schwarz give
$O(D^{-c_1})$ for the nonprincipal characters after separation of the tests.
For a principal character we must have $A=da^3$, $B=db^3$ with the
same cubefree $d$. The number of such pairs is
\[
           \ll Q^{1/3}\sum_{|d|_K\ll J}|d|_K^{-2/3}
            \ll Q^{1/3}J^{1/3}=Q^{1/2}e^{-x/3}.
\]
Subtracting the terms $|l|_K\le D$ from $\mu^2(AB)$ bounds the signed
tail by $O(D)$. The trivial bound $O(T)$ per pair thus gives
$O(De^{t-x/3})$ in $S$. In $\dot S$ the double Mellin residue vanishes
since $\wh W(1/2,1/2)=0$. Moving the two $L$-arguments to
$\Rea s=1/2+\epsilon_0$, with $\epsilon_0$ sufficiently small,
bounds the single residues and integrals by $O_\eps(Q^\eps\sqrt U)$
per pair, including omitted Euler factors. Their total is
\[
 \ll_\eps DQ^{-1/4+\eps}e^{(y+t)/2-x/3}\ll DQ^{-1/5},
\]
since $y/2-x/3\le x/24\le(\log Q)/48$ if $y\le3x/4$, and otherwise
$y\le\zeta_0\log Q$. For both estimates the cubes removed from the
full polynomials cost $O_\eps(Q^\eps T^{-1/3+\eps})$ by \eqref{sumcub},
including divisor multiplicities.

For $|l|_K\le D$ write $A=\alpha_0 a$, $B=\gamma b$. At each prime of $l$
the indicator of total valuation at least two is the sum of the divisibility
indicators $(2,0),(1,1),(0,2)$ less $(2,1),(1,2)$. Hence
$l^2\mid\alpha_0\gamma\mid l^3$, with at most $5^{\omega(l)}$ choices
for the pair. Write $m=s_1u$, $n=s_2v$, extracting all powers at primes
dividing $3H$ or occurring at least twice in $mn$. Put
\[
 w=s_1s_2,\quad W_0=\Nm w,\quad U'=U/\Nm s_1,\quad
 V'=V/\Nm s_2,\quad T'=T/\sqrt{W_0}.
\]
Then $z=uv$ is squarefree and $(z,3Hw)=1$. Take the orientation
$\chi_A\bar\chi_B$, conjugating throughout for the other orientation.
In each term of the unit projection, write the chosen generator of $Hw$
up to sign as $\omega^j\lambda^\nu d_1d_2^2d_3^3$ with $d_1d_2$
squarefree and the $d_i$ primary. By \eqref{raydata} the primitive
character $\xi$ in $a$ has tame part $\chi_{d_1z}\bar\chi_{d_2}$ and
is nonprincipal since $Hmn\notin\cube$. Fixing $z\bmod9$ fixes its type
at $\la$, including the value there if unramified. Its conductor norm is
\begin{equation}\label{c0fine}
 F=c_0|z|_K,\qquad c_0=3^{e(\xi)}\Nm(d_1d_2)
                   \ll \Nm(\rad H)\sqrt{W_0},
\end{equation}
where $e(\xi)$ is the exponent at $\la$. The bound follows since every
prime of $w$ outside $3H$ occurs at least twice.

Enforce the extra coprimality conditions at $3Hw$ by inclusion and exclusion
at $r_1,r_2$ as in Section~\ref{sec:realstrip}. The remaining $a$ runs
over all ideals, whereas $r_2,b$ are primary. Put
\[
 L_1=M/\Nm(\alpha_0 r_1),\qquad J_1=J/\Nm(\gamma r_2),\qquad
 E_*=c_Kc_0(T')^2/L_1.
\]
Apply \eqref{rawFE} in $a$ and write the dual ideal as $\la^h(e)$,
$e$ primary. On $3^h|e|_K/E_*\asymp Y$ the two lengths are $J_1$ and
$E=Y E_*/3^h$. Let $r_1'$ be the part of $r_1$ prime to $3$.
Apart from a class factor at $3$ and separate fixed characters in $b,e$
with their zeros, the phase is
\[
 \GG(z)\bar\chi_z(a_0be),\qquad a_0=d_1(\alpha_0 r_1')^2\gamma r_2 .
\]
Indeed \eqref{rootfac} and \eqref{twistmult} give
$\GG(d_1z)=\GG(d_1)\GG(z)\bar\chi_z(d_1)$, and
$\chi_z(\alpha_0 r_1')=\bar\chi_z((\alpha_0 r_1')^2)$ even at the zeros.
Reciprocity gives $\bar\chi_z(b)\bar\chi_z(e)$ from the second sum
and the dual sum. The cross factor $\bar\chi_u(v)$ is already in $\GG(z)$.

With $p=|z|_K/(T')^2\asymp1$, the scalar for the two normalized
polynomials satisfies
\begin{equation}\label{precisescale}
 \frac{L_1\sqrt{EJ_1}}{QT\sqrt{c_KF}}
    =\frac{\sqrt{L_1J_1}}{QT}\,3^{-h/2}Y^{1/2}p^{-1/2}.
\end{equation}
By \eqref{strans} the transformed test is $\ll_N(1+Y)^{-N}$.
Fourier inversion in the normalized $b,e$ coordinates leaves the
original test in $u,v$ multiplied by a smooth function of $p$, preserving
\eqref{ratiozero} for $\dot S$. All fixed seminorms have the same decay.

Cauchy--Schwarz in $u,v$ and the like orientations in \eqref{rectin}
give, for fixed data,
\[
 \ll_N \frac{e^t3^{-h/2}Y^{1/2}(1+Y)^{-N}}{W_0\sqrt{\Nm r_1}}
     (1+\sqrt{J_1/T'})(1+\sqrt{E/T'}).
\]
In the positive sums we dropped bounded product factors, including
the squarefree restriction and any exclusion of $z=1$. Nonempty lengths
below one can be rescaled to one by fixed factors. By \eqref{c0fine},
\[
 J_1/T'\le\sqrt{W_0}e^{-x-t},\qquad
 E/T'\ll_H D^C(\Nm r_1)Y3^{-h}e^{t-x}.
\]
Thus $(\Nm r_1)^{-1/2}$ absorbs the loss from the dual length. Starting
with an extra power of decay in $Y$, we obtain
\[
 \ll_N D^C W_0^{-3/4}3^{-h/2}Y^{1/2}(1+Y)^{-N}
 \begin{cases}e^{t/2},&t\le0,\\ e^{2t},&t>0.\end{cases}
\]
For fixed $l,\alpha_0,\gamma,w$ the remaining divisor and local choices
cost $O_{H,\eps}(W_0^\eps)$. The squarefull count gives
$O_{H,\eps}(W_0^{1/2+\eps})$ choices of $w$ per dyadic interval, allowing
arbitrary powers at primes dividing $3H$. Summation over $w,h,Y$ thus
allows a small positive power of $\max(W_0,3^h,Y,Y^{-1})$. Summing also
over $l,\alpha_0,\gamma$ costs $D^C$. For small $\sigma$ the cube error
and $DQ^{-1/5}$ are absorbed in $D^{-c_1}$, while
$De^{t-x/3}\le De^{t/2}$ for $t\le0$. This proves \eqref{Smallt}.
For $|l|_K\le D$ the tail in either sum is
\begin{equation}\label{Smallsieve}
       \ll D^C e^{C|t|}D_*^{-c_1}
    \quad\text{on}\quad
       \max\{W_0,3^h,Y,Y^{-1}\}>D_*
\end{equation}

For $\dot S$ in the remaining range, first sum over $uv=z$. If
$Hw\in\cube$, the excluded $z=1$ lies outside the support since
$|z|_K\asymp(T')^2\ge Q^{1-2\zeta_1}/D_*$ and $\sigma<1-2\zeta_1$.
Expanding the classes modulo $9$ in characters gives
$\mathfrak B(a_0be)$ in \eqref{ABfour}, with the prime-to-$3$ part of
$\rad(Hw)$ as omission. Put $R'=(T')^2$, $M'=\max(U',V')$ and
$Z=J_1E$. After extracting $\sqrt{R'}$ in \eqref{precisescale} and
undoing the two polynomial normalizations the scalar is
$\ll (DD_*)^C/(N_0\sqrt Z)$. Grouping by $be$ and applying
Cauchy--Schwarz with $\sum_{|r|_K\ll Z}\tau(r)^2\ll Z\ell^C$
bounds the square of this contribution by
\[
 \ll (DD_*)^C\ell^C B(R',M',C|a_0|_KZ)/Q.
\]
Since $Z\ll(DD_*)^C Qe^{-2x+2|t|}$, $R'=Qe^{2t}/W_0$,
$M'\le U=N_0e^{t+y}$ and $|a_0|_K\ll(DD_*)^C$, the four terms of
\eqref{Bfinal} give, by \eqref{logcost},
\[
 \ll (DD_*e^{|t|})^C\ell^C
 \left\{e^{-2x}+e^{-2x/3}
        +Q^{-1/6}(e^{y-2x/3}+e^{y-4x/3})\right\}.
\]
Here $y-2x/3\le x/12\le(\log Q)/24$ if $y\le3x/4$, and otherwise
$y\le\zeta_0\log Q$. Taking square roots, summing over the remaining
$O((DD_*)^C)$ choices and reducing $c_1$ proves \eqref{dotfar}.

\subsection{Reflection in the polynomial variables}
For $0\le x,y\le\zeta_0\log Q$ reflection in both variables and
in the longer variable alone give, respectively,
\begin{align}
       |S| &\ll \ell^C e^{-c_2t}+Q^{-c_2}
                                                &&(t\ge0),\label{bothlarge}\\
       |S| &\ll \ell^C e^{2|t|}\big(e^{-y/3}
                           +e^{(x-2y)/3}\big)+Q^{-c_2} .
                                                  \label{onelarge}
\end{align}
For each fixed $B_5$ and
$\max(x,y,|t|)\le B_5\ell_2$, one has the stronger bounds
\begin{align}
       |S| &\ll_{B_5,N}\ell_2^C e^{-t}+\ell^{-N}
                                  &&(t\ge0),\label{bothlog}\\
       |S| &\ll_{B_5,N}\ell_2^C e^{2|t|}\big(e^{-y/3}
                           +e^{(x-2y)/3}\big)+\ell^{-N}
                                                   \label{onelog}
\end{align}
for every fixed $N>0$.

Restoring the cubes costs $O(Q^{-c_2})$ by \eqref{sumcub}. Reflecting
both polynomials as in Proposition~\ref{polyimb} gives $\epsilon_\chi^2$
and lengths $Y_1 Q/U,Y_2 Q/V$ of product $P=Qe^{-2t}Y_1Y_2$ on relative
dyadic intervals. The transformed weights and their fixed logarithmic
derivatives are $\ll_j w_j(Y_1)w_j(Y_2)$, where
$w_j(Y)=Y^{1/2}(1+Y)^{-j}$, by the simple pole at $-1/2$.
Before including these weights Lemma~\ref{freemean} gives $O(1)$,
which suffices for $P>Q$. For $P<Q^{1-1/100}$ extract
$(Y_1Y_2)^{1/4}\le Q^{(2\zeta_1-1/100)/4}$ from the weights. The
remaining dyadic sums converge. Otherwise, combining the polynomials
gives coefficients $\ll\tau(r)$ after separation of the weights.
Corollary~\ref{longrect} gives $O(\ell^C\sqrt{P/Q})$, also valid for
$P>Q$, and summation gives \eqref{bothlarge}. For one reflection,
the three terms of \eqref{singlepoly} divided by $Q$ are, apart
from the common loss,
\[
 e^{-y},\qquad e^{-(y+2t)/3},\qquad e^{(x-2y-t)/3}.
\]
Since $\zeta_0+\zeta_1<1/200$, the second assertion of
Corollary~\ref{longrect} gives \eqref{onelarge}.

For \eqref{bothlog} and \eqref{onelog} keep the polynomial variables
separate. On the primitive family we may restrict $Y_i$ to
$[\ell^{-B_6},\ell^{B_6}]$ and the extracted powers of $\la$ to norms
$\le\ell^{B_6}$ at cost $O(\ell^{-N})$ by Lemma~\ref{freemean},
the bounds for $w_j$ and geometric decay at $3$. Take $B_6$ sufficiently
large in terms of $B_5,N$. There are $O(\ell_2^C)$ choices.

Apply \eqref{rootfac} on coprime pairs, then truncate inversion of
$(A,B)=1$ at $|g|_K\le D=\ell^{B_7}$, keeping $A,B$ separately
squarefree. On other pairs the right side of \eqref{rootfac} merely
defines a bounded coefficient. For $A\ne B$ we have $AB^2\notin\cube$.
The discarded terms have multiplicity at most $\tau(w(A,B))$ and
$\Nm w(A,B)>D^2$. With the unit condition and all zeros retained,
Lemma~\ref{freemean} gives $O(\ell^{-N})$ for $B_7$ large enough.
For $A=B$ the truncated sum introduces
$\ll\sum_{|g|_K\le D}J/|g|_K\ll J\log(2D)$ terms. Multiplying by
$\sqrt P/Q$ or $\sqrt{VE_0}/Q$, where $E_0=Y_1Q/U$, and summing with
the weights gives $O(\ell_2^C e^{-x-t})$ or $O(\ell_2^C e^{-x-y})$,
respectively.

Write $A=gu$, $B=gv$, $G=|g|_K$, and let $H'$ be the prime-to-$3$
part of $H$. For primary polynomial indices $d,e$, \eqref{twistmult}
gives the respective factors in $u$
\[
 \GG(u)^2\bar\chi_u(de)\chi_u(gH'),\qquad
 \GG(u)\chi_u(d)\bar\chi_u(g(H')^2e),
\]
up to fixed classes, with conjugate factors in $v$. Here
$\chi_u(H')=\bar\chi_u((H')^2)$ also at the zeros. We keep
$\ind_{(g,H'de)=1}$ until taking absolute values in $d,e$.

In the first case the conductor polynomials are of type $P^{(2)}$
in \eqref{levP}. Let $D',E'$ be the lengths after removing powers
of $\la$. Then $D'E'\le P$, and $M/G,J/G$ are within logarithmic
factors of $\sqrt{D'E'}$, with $|gH'|_K$ bounded by a logarithmic
power. Cauchy--Schwarz and Proposition~\ref{mass2} bound the contribution
per $g$, apart from the weight, by
$\ell_2^C D'E'/(G\sqrt{QP})$. Since $\sum_{|g|_K\le D}1/G\ll\ell_2$,
summation proves \eqref{bothlog}.

In the second case $d,e$ come from $n,m'$ in Proposition~\ref{polyimb}.
Apply Proposition~\ref{N2log} with twist $g(H')^2$ and lengths enlarged
to the same fixed multiple of $V$ and $\max(V,E_0)$, respectively.
For each $g$ the normalized bound is
\[
 \ll \frac{\ell_2^C\max(V,E_0)}{G\sqrt Q\sqrt{V E_0}}
       \left\{(V+M^{2/3}V^{1/3})(V+J^{2/3}V^{1/3})\right\}^{1/2}.
\]
After division by $\sqrt Q$ the square root is
$\ll e^{t-y}+e^{(t-y)/3}+e^{(x+2t-2y)/3}$. Also $E_0/V=Y_1e^{-2t}$, so
\[
 w_j(Y_1)\frac{\max(V,E_0)}{\sqrt{VE_0}}
        \ll e^{|t|}(1+Y_1)^{-j+1}.
\]
Summing over the retained scales and $g$ proves \eqref{onelog}.

\subsection{Cancellation among factorizations of a fixed product}

We show that, for fixed $B_5$ and a sufficiently small
fixed $\alpha>0$, there are $c_4,\alpha'>0$ such that
\begin{align}
 |\dot S|&\ll \ell^{-c_4}
       \quad\text{for}\quad
 0\le x\le B_5\ell_2,\quad
 0\le y\le x/2+\alpha\ell_2,\quad |t|\le\alpha'\ell_2.
 \label{dotcenter}
\end{align}
Take $10\alpha<\eta_0$ in Theorem~\ref{trans0}. In both ranges below
we first sum the weight over $uv=r$, then take absolute values.
Only at this point may we drop bounded factors depending on $r$.
For two normalized conductor polynomials use
$2|P_1P_2|\le |P_1|^2+|P_2|^2$ with the measure $|d_W(r;U',V')|$.

\smallskip\noindent\emph{The range $x\le4\alpha\ell_2$.}
Restore the cubes by \eqref{sumcub} and put $m=\la^i m_1$,
$n=\la^j n_1$ with $m_1,n_1$ primary. On the primitive family
$3^{i+j}>\ell^\alpha$ contributes $O(\ell^{-\alpha/3})$
by Lemma~\ref{freemean} and the factors $3^{-(i+j)/2}$.
For the remaining $i,j$ truncate inversion of $(A,B)=1$ at
$D=\ell^\beta$, $0<\beta<\alpha/10$, keeping $A,B$ separately
squarefree. For $A\ne B$ the error is $O(D^{-c})$ as above. For $A=B$
the double residue vanishes by \eqref{ratiozero}, preserved under the
dilations. The estimate preceding \eqref{c0fine} and the count
$O(J\log(2D))$ give $O_\eps(Q^{-1/4+\zeta_1+\eps}\log(2D))$
after summation with the geometric weights. A nonprincipal character
at $3$ gives the same bound without residues.

Put $U'=U/3^i$, $V'=V/3^j$ and $T'=\sqrt{U'V'}$. The unit projection
and separation of the conductor coordinates give two polynomials of type
$P^{(0)}$ at $r=m_1n_1$, one conjugated, with $A_1=M/G,J/G$ and
$G=|g|_K$. We keep $(Hmn,g)=1$ and use $\chi_u(H')=\bar\chi_u((H')^2)$
in \eqref{levP}. Since $y\le3\alpha\ell_2$ and $\alpha'\le\alpha$,
\[
 \max(U'/T',V'/T',A_1/T',T'/A_1)
       \ll\ell^{4\alpha+\alpha'+\beta+\alpha/2}.
\]
Thus \eqref{trsmall} holds as $\log(3T')\asymp\ell$. By \eqref{trans0eq}
the normalized contribution per $g,i,j$ is
\[
           \ll \frac{(T')^2}{G N_0 T}\ell^{-\delta}
                   =\frac{e^t}{G\,3^{i+j}}\ell^{-\delta}.
\]
Summing costs $O(\ell_2)$, proving \eqref{dotcenter} for $\alpha'<\delta/2$.

\smallskip\noindent\emph{The range $x>4\alpha\ell_2$.}
Here $x-y\ge\alpha\ell_2$. Use \eqref{Smallsieve} with
$D=\ell^{\beta_1}$ and $D_*=\ell^{\beta_2}$. In the retained range
$\Nm(\alpha_0 r_1)\ll_H D^3 D_*$. With $M'=\max(U',V')\le U$,
\[
 \frac{J_1 M'}{(T')^2}\le W_0e^{y-x-t},\qquad
 \frac{E M'}{(T')^2}\ll_H D^3D_*^{5/2}e^{y-x+t}
\]
by \eqref{c0fine}. Thus for $A_1=J_1,E$ and sufficiently small
$\beta_1,\beta_2,\alpha'$,
\begin{equation}\label{shortcondition}
      A_1\max(U',V')
              \le (T')^2 (D D_* e^{|t|})^C e^{-x+y}
              \le (T')^2\ell^{-\alpha/2}.
\end{equation}
All lengths are within logarithmic factors of $T'$. The product
factors in \eqref{precisescale} and the phase preceding it, including
$\GG(uv)$ and the exclusions at $3Hw$, allow the reduction above to
two ordinary polynomials, now with unrestricted moduli.

Write each modulus uniquely as $f^2a$, $a$ squarefree, allowing
$(f,a)\ne1$. For $|f|_K\le\ell$ the polynomial at length
$A_1/|f|_K^2$ has type $P^{(0)}$ or its conjugate. Extracting $f^2$
introduces a bounded product factor and $1/|f|_K$ from normalization.
By \eqref{shortcondition} we may use \eqref{trshort} with
$\eta_1=\alpha/3$. Minkowski's inequality in $L^2(|d_W|)$ costs
$\sum_{|f|_K\le\ell}|f|_K^{-1}\ll\ell_2$ before squaring.

For $|f|_K>\ell$ majorize $|d_W|$ by summing a smooth nonnegative
product weight over $uv=r$ and expand the square. Different cubic
classes contribute $O(A_1/T')$ to the normalized square by
\eqref{atomin} and Cauchy--Schwarz as in \eqref{rectin}. For pairs
in the same class write the moduli as $d a_1^3,d a_2^3$ with $d$
cubefree and $|a_i|_K\asymp H_0$. Counting all triples, or first
counting the $O(A_1\sum_{|f|_K>\ell}|f|_K^{-2})=O(A_1/\ell)$
possible first moduli, gives
$\ll \min(A_1/H_0,A_1H_0/\ell)$ pairs per scale. Splitting at
$H_0=\sqrt\ell$ gives $O(A_1/\sqrt\ell)$ pairs. Thus each normalized
square is
$\ll\ell_2^2\ell^{-\delta}+A_1/T'+\ell^{-1/2}\ll\ell^{-\delta_1}$
for $0<\delta_1<\min(\delta,\alpha/2,1/2)$.

First allow $\beta_1,\beta_2,\alpha'\le1$ and fix $B_0$ in
Theorem~\ref{trans0} to cover all lengths, including division by
$|f|_K^2\le\ell^2$, and all fixed twists. This fixes $\delta_1$.
By \eqref{precisescale} the retained terms sum to
$\ll(DD_*e^{|t|})^C\ell^{-\delta_1}$. With $C$ large enough choose
$\beta_2,\beta_1,\alpha'$ successively so that
\[
 C(\beta_1+\beta_2+\alpha')<\min(\alpha/2,\delta_1),
 \qquad C(\beta_1+\alpha')<c_1\beta_2,
\]
also imposing the earlier restrictions on $\alpha'$. These inequalities
give \eqref{shortcondition} and a saving both here and in
\eqref{Smallsieve}. The remaining $D^{-c_1}$ is admissible.
This proves \eqref{dotcenter}.

\subsection{Integration and sharp intervals}
Put $d_*=\max(x,y,|t|)$. We first show that
\begin{equation}\label{allgap}
                 |S|\ll \ell^C e^{-c\max(x,y,|t|)}.
\end{equation}
In \eqref{dotfar} take $D_*=2e^{\alpha_5 x}$, then
$D=2e^{\alpha_6 x}$ with successively smaller positive exponents.
For $y\le3x/4$ this gives $|\dot S|\ll\ell^C e^{C|t|-c x}$. Hence
\[
 S(y)=S(3x/4)-\int_y^{3x/4}\dot S(v)\dd v
      \qquad(0\le y<3x/4).
\]
Along the segment $V\ge Q^{1/8-\zeta_1}$ since $x\le(\log Q)/2$.

For $x,y\le\zeta_0\log Q$, use \eqref{onelarge} at $3x/4$ or directly
at $y$ if $y\ge3x/4$. The integral costs at most a further factor
$O(\ell)$, giving $|S|\ll\ell^C e^{C|t|-c\max(x,y)}$.
Also $|S|\ll\ell^C e^{-c|t|}$ by \eqref{bothlarge} for $t\ge0$
and by \eqref{Smallt} with $D=2e^{\alpha_4|t|}$ for $t\le0$ and
small $\alpha_4>0$. Taking a small positive power of the first
bound and the complementary power of the second gives \eqref{allgap}.
For $\max(x,y)>\zeta_0\log Q$, use \eqref{singlepoly} in place of
\eqref{onelarge}, subtracting the cubes by \eqref{sumcub}. This gives
$|S|\ll_\eps Q^\eps e^{C|t|-c\max(x,y)}+Q^{-c}$.
Taking $\zeta_1,\eps$ sufficiently small in terms of $\zeta_0$
proves \eqref{allgap} also in this range.

Choose $B_5$ so that \eqref{allgap} gives $|S|\ll\ell^{-1}$ for
$d_*>B_5\ell_2$. Otherwise take $\alpha,\alpha'$ from \eqref{dotcenter}
with $2\alpha'<\alpha/3$. For $|t|\ge\alpha'\ell_2$ use \eqref{bothlog}
or \eqref{Smallt} with the preceding choice of $D$. For smaller $|t|$
use \eqref{onelog} when $y\ge y_0=x/2+\alpha\ell_2$, since then
$\min(y,2y-x)\ge\alpha\ell_2$. For $y<y_0$ integrate \eqref{dotcenter}
up to $y_0$, using \eqref{onelog} there with $B_5$ enlarged if necessary.
Here $V\ge1$ throughout and the length is $O(\ell_2)$. We obtain
$|S|\ll\ell^{-c}$ uniformly for smooth weights.

Since $\max(|t+y|,|t-y|)=y+|t|$, both the smooth bound and the
minimum in \eqref{stripcost} are $\ll\min(\ell^{-a},\ell^B e^{-ad_*})$
for some $a,B>0$. Interpolating with sufficiently small weight on the
second term bounds both by $F_*=\ell^{-\delta}e^{-\delta d_*}$
for some $\delta>0$. Smooth the endpoints of any conductor interval
over width $\Delta Q$. The seminorms increase by at most $\Delta^{-C}$,
and the two transition intervals are estimated with the original weight
by \eqref{stripcost} and \eqref{sumcub}. Thus for the restricted sum,
\[
 |S|\ll_H\|\mathcal W\|_k
  \left\{\Delta^{-C} F_*+(\Delta+\Delta^{-C}F_*)^{1/2}+Q^{-a'}\right\}
\]
for some $a'>0$, also when the transition intervals overlap. Taking
$\Delta=F_*^{1/(C+1)}$ proves \eqref{newrectbd} since $d_*\ll\log Q$.
\end{proof}

\section{Proof of Theorem~\ref*{central}}\label{sec:centralproof}

\subsection{A uniform estimate for the noncubes}
We combine Proposition~\ref{outer} with Theorem~\ref{newrect}
to bound the sum \eqref{annulardef} for every product length.
Recall that $h=(\nu_1+\nu_2)/2$. The decay in $P/X$ will allow
us to sum over $P$ both here and in Section~\ref{sec:twoshift}.

\begin{thm}[Uniform bound in the product length]\label{annularthm}
There are $\eta,c>0$ and an integer $k$ such that, for
$|\Rea\nu_i|\le\eta$, both choices of $\Phi$ and all
$P\ge1$, we have
\begin{equation}\label{annular}
 |\mathscr N_H(P,X;\boldsymbol\nu,W,\Phi)|
 \ll \|W\|_k X P^{-\Rea h}(\log(3X))^{-c}
                       \min(P/X,X/P)^c .
\end{equation}
The implied constant may depend on $H,\Phi$, a fixed compact
support for $W$ and a compact range for the imaginary
parts of the shifts. We may take $\eta<c/2$.
\end{thm}

\begin{proof}
Take $0<a<1/6$ with $3a/2<\zeta_1$ in Theorem~\ref{newrect}.
Outside $X^{1-a}<P<X^{1+a}$, \eqref{outerbound} gives
\eqref{annular} on taking $c\le\delta$ and $\eta$ sufficiently
small. In the remaining range suppress $\|W\|_k$.

First remove small conductors by inserting
$1-\Omega_0(q_\chi/X^{1-a})$, with $\Omega_0$ as in the partition
\eqref{partition}.
After multiplication by $P^{\Rea h}$, the omitted terms contribute
$O_\eps(X^{1-a+3\eta+\eps})$. Since $\min(P/X,X/P)\ge X^{-a}$,
this is admissible on taking $3\eta+\eps+ac<a$.
Indeed, after a dyadic partition in $m,n$ and Fourier inversion,
Lemma~\ref{freemean} and Cauchy--Schwarz give $O(QP^{2\eta})$
per rectangle, including the shifts and normalization. The cubes
satisfy the same bound by \eqref{sumcub}. Sum over $Q\ll X^{1-a}$.

Partition $A,B,m,n$ as in \eqref{defbox}, interchanging the shifts
with $m,n$ when necessary. Apart from any sharp endpoint the normalized
weight has bounded seminorms. We have
\[
      X^{1-a}\ll Q\ll_\Phi X,\quad UV\asymp P,\quad
      Q^{1-3a}\le UV\le Q^{1+3a}
\]
for large $X$. Thus
$|t|\le\zeta_1\log Q$ in \eqref{xyt}. The additional
factor in Theorem~\ref{newrect} is
\[
   P^{\Rea h}|U^{-\nu_1}V^{-\nu_2}|
      =(P/(UV))^{\Rea h}\exp(-y\Rea(\nu_1-\nu_2))
      \ll e^{2\eta y}.
\]
Put $d_*=\max(x,y,|t|)$ and denote the saving exponent
in \eqref{newrectbd} by $c_0$. Take $2\eta<c_0/4$.
Since $2t=\log(P/Q)+O(1)$, the exponential in that
theorem still gives
\[
           e^{-c_0 d_*+2\eta y}
              \ll e^{-c_0 d_*/2}\min(P/Q,Q/P)^{c_0/8}.
\]
For fixed dyadic $Q$ at most $O((1+j)^3)$ rectangles
have $j\le d_*<j+1$, by the definitions of $x,y,t$.
Thus the sum of $e^{-c_0d_*/2}$ over these rectangles is
bounded independently of $Q$.
For $0<b<\min(1,c_0/8)$ we have
\[
   \sum_{Q\ll_\Phi X}^{\rm dyadic}
       Q\min(P/Q,Q/P)^b
     \ll_\Phi X\min(P/X,X/P)^b .
\]
This follows from $|\log(P/Q)|\ge|\log(P/X)|-|\log(X/Q)|$
on summing the geometric progression in $Q^{1-b}$ below $X$. As $\ell\asymp\log(3X)$,
this proves \eqref{annular} after taking a common $c>0$
and reducing $\eta$ once more if necessary.
\end{proof}

\subsection{Summation over the product length}

\begin{proof}[Proof of Theorem~\ref{central}]
Apply Theorem~\ref{annularthm} at $\boldsymbol\nu=\mathbf0$ to
\eqref{partition}. Since the seminorms of $W_{P,Y}$ are bounded
independently of both lengths, we obtain
\begin{align}
 |\rH(X;\Phi,Y)|
 &\le\sum_{P=2^j,\,j\ge0}
       \left|\mathscr N_H(P,X;\mathbf0,W_{P,Y},\Phi)\right|\notag\\
 &\ll_{H,\Phi} \frac X{(\log(3X))^c}
              \sum_{P=2^j,\,j\ge0}\min(P/X,X/P)^c
 \ll_{H,\Phi} \frac X{(\log(3X))^c}.\label{absoluteannular}
\end{align}
Here we take absolute values only after summing over the
factorizations and the characters on each dyadic interval.
Taking $Y=Y_0$ in \eqref{absoluteannular} and substituting in
\eqref{split} proves \eqref{smfinal}, since the error in
Proposition~\ref{separation} saves a power of $X$.
Finally $\ph(1)=1$ and $\ph'(1)=-1$ for the sharp cutoff, which
gives \eqref{shfinal}.
\end{proof}

\subsection{Uniformity in the twist}

Since $C_H$ can be small, we measure the error relative to $C_HX$.
Write $\mathfrak h=\Nm\rad H$.

\begin{cor}\label{uniformtw}
There exist absolute $\kappa,c>0$ such that, uniformly for
$\mathfrak h\le(\log(3X))^\kappa$ and for either cutoff,
\begin{equation}\label{uniformeq}
 |S_H(X;\Phi)-\cJ_H(X;\Phi)|
          \ll_\Phi C_H X(\log(3X))^{-c}.
\end{equation}
The exponents of the primes of $H$ need not be bounded.
\end{cor}

\begin{proof}
Reducing the positive exponents of $H$ modulo three to $\{1,2,3\}$
preserves all character values (including zeros), the noncube condition
and \eqref{FH}. We may thus take $\Nm H\le\mathfrak h^3$.

We first check uniformity in \eqref{split} and \eqref{absoluteannular}.
For \eqref{split} and for \eqref{outerbound} at zero shifts we can
afford a factor $\mathfrak h^C$, since both estimates save a
power of $X$. In \eqref{sumcub}
we have $\Nm r_H\le\mathfrak h^2$ and use
$\tau(r_Hb^3)\le\tau(r_H)\tau(b^3)$. The bounds
\eqref{cnt1} and \eqref{roots} display their dependence
on the ideal. In the proof of \eqref{Dmeanbd} the
conductor norm on a block is between constant multiples
of $AB$ and $\mathfrak h AB$. Using actual dyadic
conductor blocks in \eqref{Kblock} therefore costs at
most $\mathfrak h^C$ including the change of length.
All geometric sums at primes over $3H$ are bounded by
$\prod_{\pp\mid3H}(1-(\Nm\pp)^{-1/2})^{-C}\ll\mathfrak h^{C'}$.
In \eqref{JtoSeq} the enlargement in the second argument
is by at most $\mathfrak h^3$, and \eqref{boostj} has
explicit dependence on the lengths. The strip estimates
for restoring the endpoints are independent of $H$ by
absolute values. These observations also apply to
discarding small conductors in the proof of Theorem~\ref{annularthm}.

On the remaining rectangles $\ell\asymp\log(3X)$. In the proof of
Theorem~\ref{newrect} first allow $\mathfrak h\le\ell$. The estimates
\eqref{Smallt}, \eqref{dotfar} and \eqref{Smallsieve} lose at most
$\mathfrak h^C$ by \eqref{c0fine} and the dyadic count of $w$, namely
$O_\eps(\mathfrak h^C W_0^{1/2+\eps})$, by summing
the geometric series at the primes of $3H$ separately.
On the retained ranges the moduli of the fixed symbols and
of the coprimality conditions have norm at most a fixed power of
$\mathfrak h DD_*$. In the use of \eqref{Bfinal} this
changes the upper limit on its outer argument and the
factor $\mathcal H_a$ by at most fixed powers of
$\mathfrak h$.

In \eqref{singlepoly} the enlargement by $H'$ costs
a power of $\mathfrak h$ by \eqref{boostj}. In
Corollary~\ref{longrect} the power savings absorb these fixed powers of $\ell$. We can place
$(H')^2$ in the second argument in the one-reflection
bound as in the proof of \eqref{onelog}.
Thus \eqref{allgap} holds with a possibly larger
absolute power of $\ell$, and $B_5$ can be fixed
independently of $H$. On the range of \eqref{bothlog}
and \eqref{onelog} the factors $g H'$ and $g(H')^2$
enter as twists of norm at most a fixed power of
$\ell$. Propositions~\ref{mass2} and~\ref{N2log} are
already uniform over such twists, and the exponents
in their losses in $\ell_2$ may be fixed for the
larger range $\mathfrak h\le\ell$.

Finally in \eqref{dotcenter} the first case again has
only a twist in the allowed range. In the second case
we insert a factor $\mathfrak h^C$ in the first upper
bound of \eqref{shortcondition} and in the costs of
the fixed data and the tails. We choose $\alpha,\beta_2,\beta_1,\alpha'$ so that the
inequalities in that argument are strict, using
$\mathfrak h\le\ell$ to fix the admissible ranges of lengths. The exponent supplied by
\eqref{trshort} for $\eta_1=\alpha/3$ is then fixed.
These inequalities persist if we choose $\kappa_0$ last,
since $\mathfrak h^C\le\ell^{C\kappa_0}$. This applies
also to \eqref{Smallt} for $-t\ge\alpha'\ell_2$.
The strip estimate \eqref{stripcost} is uniform in
the twist. Hence the proof of \eqref{newrectbd} and
the summation give an error $O_\Phi(X(\log(3X))^{-c_0})$
with some absolute $c_0>0$, for instance in the range
$\mathfrak h\le(\log(3X))^{\kappa_0/2}$.

It remains to compare the local constants. At every
$\pp\mid H$ put $z=Q^{-1/2}\le1/\sqrt3$. We have
$(1-z^3)^2 T_j(z)\ge3z^2$ for every $j$ and
\[
       (1-z^3)^2\big(T_0(z)+2z^2\big)
            =1+2z^3+2z^2(1-z^3)^2\le3 .
\]
Thus $C_H\ge C_1/\mathfrak h>0$. Taking
$\kappa<\min(c_0,\kappa_0)/2$ proves \eqref{uniformeq}
with $c=c_0/2$.
\end{proof}

\section{Two independent shifts and the conductor series}\label{sec:twoshift}

For independent shifts we apply Theorem~\ref{annularthm} directly
to a smooth partition of the two Dirichlet series. The average
$h$ of the shifts determines both the size of the error and the
boundary of the region of continuation in $w$.

\subsection{The shifted moment}
With $s_j=\half+\nu_j$ and $h=(\nu_1+\nu_2)/2$ as above, let
\[
 F_H(w;\boldsymbol\nu)=(w-1)^2\cB_H(w;s_1,s_2),\qquad
 C(\boldsymbol\nu)=F_H(1;\boldsymbol\nu),\qquad
 D(\boldsymbol\nu)=\partial_w F_H(1;\boldsymbol\nu).
\]
These functions are holomorphic for $w$ near one and
$|\Rea\nu_i|<1/12$ by \eqref{Bdef}. Write
$S_H(X;\Phi,\boldsymbol\nu)$ for \eqref{defM} with
$L(s_1,\chi)L(s_2,\chi)$ and put
\[
 \cJ_H(X;\Phi,\boldsymbol\nu)
 =X\big[C(\boldsymbol\nu)\{\ph(1)\log X+\ph'(1)\}
                            +D(\boldsymbol\nu)\ph(1)\big].
\]

\begin{thm}[Independent shifts]\label{indep}
There are $\eta,c>0$ such that for $|\Rea\nu_j|\le\eta$
and either cutoff,
\begin{equation}\label{indepbd}
 S_H(X;\Phi,\boldsymbol\nu)
 =\cJ_H(X;\Phi,\boldsymbol\nu)
      + O\left(X^{1-\Rea h}(\log(3X))^{-c}\right)
\end{equation}
locally uniformly in the imaginary parts. The constant
may depend on the fixed ideal $H$ and the test.
\end{thm}

\begin{proof}
Let $\phi$ be the function used in \eqref{partition}.
For fixed $\chi\in\cX$ we have the expansion
\begin{equation}\label{shiftedidentity}
 L(s_1,\chi)L(s_2,\chi)
  =\sum_{j\ge0}\sum_r
       \frac{\tau_{\boldsymbol\nu}(r)\chi(r)}{\sqrt{\Nm r}}
                                    \phi(\Nm r/2^j),
\end{equation}
with normal convergence on compact sets of shifts. For $\Rea s_i>1$
this is the partition of unity. Elsewhere Mellin inversion of $\phi$
against $2^{jz}L(s_1+z,\chi)L(s_2+z,\chi)$ and a shift to
$\Rea z=-B$ give $O_{\chi,B}(2^{-jB})$ for any fixed $B>0$
by entirety and polynomial vertical growth. Continuation proves the
identity for each character in the finite conductor sum.

We apply Theorem~\ref{annularthm} to the noncube part of
\eqref{shiftedidentity} after summing over $\chi$. Since
$|\Rea h|\le\eta<c/2$, the total is
\[
 \ll X^{1-\Rea h}(\log(3X))^{-c}
       \sum_{j\ge0}\min(2^j/X,X/2^j)^{c/2}
 \ll X^{1-\Rea h}(\log(3X))^{-c}.
\]
On $Hr\in\cube$ the sum is absolutely convergent
without the partition by \eqref{sumcub}, using
$|\tau_{\boldsymbol\nu}(r)|\le\tau(r)(\Nm r)^\eta$.
Lemma~\ref{counting} and \eqref{Bdef} therefore give
\begin{align*}
 \sum_{Hr\in\cube}\frac{\tau_{\boldsymbol\nu}(r)}
   {\sqrt{\Nm r}} A_{Hr}(X;\Phi)
  &=\Res_{w=1}\big[X^w\ph(w)\cB_H(w;s_1,s_2)\big]
                          +O_{H,\Phi}(X^{3/4})\\
  &=\cJ_H(X;\Phi,\boldsymbol\nu)+O_{H,\Phi}(X^{3/4}),
\end{align*}
on taking $\eta+\eps<1/6$ in \eqref{cnt1}.
This proves \eqref{indepbd}. At zero shifts it gives a second proof
of Theorem~\ref{central} from Theorem~\ref{annularthm}. The asymmetric
formula \eqref{afe} also separates the dual terms studied in
Section~\ref{sec:prime}.
\end{proof}

\subsection{Continuation of the triple Dirichlet series}

To retain the original conductor coefficients $\cD_I(w)$, put
\begin{align*}
 \mathscr U_H(\boldsymbol\nu,w)
   &=\sum_{Hr\in\cube}\frac{\tau_{\boldsymbol\nu}(r)}
           {\sqrt{\Nm r}} E_{Hr}(w),\\
 \mathscr V_{H,j}(\boldsymbol\nu,w)
   &=\sum_{Hr\notin\cube}\frac{\tau_{\boldsymbol\nu}(r)}
            {\sqrt{\Nm r}}\phi(\Nm r/2^j)\cD_{Hr}(w),
\end{align*}
where $E_{Hr}$ is defined by \eqref{proj}. For
$|\Rea\nu_i|<\eta$ and $\Rea(w-1+h)>0$ we have
\begin{equation}\label{directraw}
 \ZZ(s_1,s_2,w)=\cB_H(w;s_1,s_2)
            +\mathscr U_H(\boldsymbol\nu,w)
            +\sum_{j\ge0}\mathscr V_{H,j}(\boldsymbol\nu,w).
\end{equation}
The series defining $\mathscr U_H$ and the sum over $j$ both
converge normally on compact subsets of this domain.

In $\mathscr U_H$ the Kummer classes are represented by units. In the proof
of \eqref{proj} the finitely many omitted Euler factors
have product $O_{H,\eps}((\Nm r)^\eps)$ on compact
subsets of $\Rea w>1/2$. Thus \eqref{sumcub} gives
normal convergence of $\mathscr U_H$ there. On each
noncube block partial summation gives
\begin{equation}\label{blockmellin}
 \mathscr V_{H,j}(\boldsymbol\nu,w)
   =w\int_1^\infty
     \mathscr N_H(2^j,X;\boldsymbol\nu,\phi,\ind_{(0,1]})
                                            X^{-w-1}\dd X .
\end{equation}
For $\Rea w>1$ this follows first from absolute
convergence for fixed $j$. In the indicated region
the sum of absolute values of the integrands is bounded,
on compact subsets, by a constant times
\[
      |w|X^{-\Rea(w+h)}(\log(3X))^{-c}.
\]
Since $\Rea(w+h)>1$ and no character in $\cX$ has conductor
norm below two, the majorant is integrable. This proves
\eqref{blockmellin} by continuation and justifies interchanging
the sum over $j$ with the integral. For $\Rea w$ sufficiently
large we recover \eqref{directraw} by integrating the sharp
finite sum from \eqref{shiftedidentity} and using \eqref{proj}.
By uniqueness of analytic continuation the sum over $j$ in
\eqref{directraw} is independent of the choice of $\phi$.

\subsection{Boundary behavior in three variables}

\begin{cor}\label{centralseries}
In the range $|\Rea\nu_i|<\eta$ set $z=w-1+h$.
The series \eqref{raw} has a meromorphic continuation
to $\Rea z>0$ of the form
\begin{equation}\label{boundaryMDS}
 \ZZ(s_1,s_2,w)
  =\frac{C(\boldsymbol\nu)}{(w-1)^2}
      +\frac{D(\boldsymbol\nu)}{w-1}
      +G_H(\boldsymbol\nu,w).
\end{equation}
Here $G_H$ is jointly holomorphic in this region. For
$0<u=\Rea z\le1$ it satisfies, locally uniformly in
the shifts and for bounded $\Ima w$,
\begin{equation}\label{ghbd}
           G_H(\boldsymbol\nu,w)\ll u^{c-1},
                         \qquad\text{for some }0<c<1 .
\end{equation}
The quotient $G_H/w$, in the variable $z$ at fixed shifts,
has a primitive extending H\"older continuously with
exponent $c$ to $\Rea z=0$.
\end{cor}
\begin{proof}
For $X\ge1$ let
\[
 E(X)=S_H(X;\ind_{(0,1]},\boldsymbol\nu)
        -X\big(C(\boldsymbol\nu)(\log X-1)+D(\boldsymbol\nu)\big).
\]
By partial summation, initially for $\Rea w$ sufficiently large,
we have
\[
 G_H(\boldsymbol\nu,w)=D(\boldsymbol\nu)-C(\boldsymbol\nu)
       +w\int_1^\infty E(X)X^{-w-1}\dd X .
\]
The constant comes from the endpoint of the integral
of the main term. On writing $X=e^v$, the integral is
the Laplace transform in $z$ of
$e^{-(1-h)v}E(e^v)\ll(1+v)^{-c}$. After decreasing $c$ if
necessary, we may assume that $0<c<1$. Normal convergence on
compact subsets gives the continuation. For $0<u\le1$, the identity
$\int_0^\infty e^{-uv}v^{-c}\dd v=\Gamma(1-c)u^{c-1}$
gives \eqref{ghbd}. To construct the primitive, put
$B(v)=e^{-(1-h)v}(E(e^v)+D(\boldsymbol\nu)-C(\boldsymbol\nu))$.
Then $G_H/w$ is the Laplace transform in $z$ of $B(v)$.
A primitive vanishing at $z=1$ is
\[
    \int_0^\infty B(v)\frac{e^{-v}-e^{-zv}}{v}\dd v .
\]
For two points $z,z'$ in the closed right half-plane the difference
of their exponential factors is bounded by $\min(2,v|z-z'|)$.
Since $B(v)\ll(1+v)^{-c}\le v^{-c}$, the difference of the
values of the primitive is
\[
 \ll\int_0^\infty\min(2,v|z-z'|)\frac{\dd v}{v^{1+c}}
 \ll |z-z'|^c.
\]
The integral for the primitive is absolutely convergent up to the
boundary, which proves the assertion.
\end{proof}

In particular, at the center the original character
series is absolutely convergent for $\Rea w>1$ by
\eqref{centerupper}. For real $u\downarrow0$,
\begin{equation}\label{radialcentral}
 u^2\ZZ(\half,\half,1+u)=C_H+D_H u+O_H(u^{1+c}).
\end{equation}
Thus we recover both coefficients by approaching $w=1$ from
the right. The estimate leaves open the meromorphic continuation
of the full series across $w=1$ at the central shifts.

We can also differentiate the shifted asymptotic formula.
For any fixed nonnegative integers $i,j$, Cauchy's
formula on two fixed small circles gives
\[
 \left.
 \partial_{\nu_1}^{\,i}\partial_{\nu_2}^{\,j}
 \left[X^h\big(S_H(X;\Phi,\boldsymbol\nu)
             -\cJ_H(X;\Phi,\boldsymbol\nu)\big)\right]
 \right|_{\boldsymbol\nu=0}
             \ll_{i,j,H,\Phi}X(\log(3X))^{-c}.
\]
The factor $X^h$ is needed here. With it, differentiation
acts on each $L$-function by $\partial_s+\half\log X$,
and the error keeps the full logarithmic saving.

\section{Power savings to the right of the center}\label{sec:shift}

For shifts with positive real parts we can dispense with the upper
bound on the shifts in Theorem~\ref{indep}. The saving now depends on
the smaller real part.

\begin{thm}\label{offcenter}
Suppose that $\Rea \nu_1,\Rea\nu_2>0$. Put
$t=\min(\Rea\nu_1,\Rea\nu_2,1/2)$. With the notation
of Section~\ref{sec:twoshift} set
\begin{equation}\label{shiftpower}
 E_\Phi(t)=
 \begin{cases}
  1-t, &\Phi\in C_c^\infty(0,\infty),\\
  \max\{3/4,\,19/20-3t/5,\,1-t\},&\Phi=\ind_{(0,1]} .
 \end{cases}
\end{equation}
Then locally uniformly in these shifts,
\begin{equation}\label{shiftmain}
 S_H(X;\Phi,\boldsymbol\nu)
   =\cJ_H(X;\Phi,\boldsymbol\nu)
                +O_{H,\Phi,\eps}\big(X^{E_\Phi(t)+\eps}\big).
\end{equation}
For $H=(1)$ and equal real arguments $s_1=s_2=\sigma>1/2$,
the constants $C(\boldsymbol\nu)$ and
$D(\boldsymbol\nu)/C(\boldsymbol\nu)-1$ in the sharp
cutoff formula are given by \eqref{C1} and \eqref{B1}
with $U_Q$ replaced by $(1+2Q^{-3\sigma})/(1-Q^{-3\sigma})^2$.
\end{thm}

\begin{proof}
The estimate \eqref{centerupper} holds for every
$\sigma\ge1/2$ in place of $1/2$. Indeed, for coefficients
satisfying $\sum_{q_\chi\le X}|c_\chi|^2=1$ we apply the
three-lines principle to
\[
              (1+s)^{-1}\sum_{q_\chi\le X}c_\chi L(s,\chi)
\]
between $1/2$ and $2$. On the first line we use
\eqref{centerupper}, and on the other use absolute
convergence and the count $O(X\log(2X))$. Duality
gives the assertion inside the strip. Further to
the right absolute convergence suffices.

Put $W_0(y)=\av1 e^{z^2} y^{-z}\dd z/z$.
For each $\chi\in\cX$ we move the line of integration in
\[
       \av1 e^{z^2}X^z L(s_1+z,\chi)L(s_2+z,\chi)
                                           \frac{\dd z}{z}
\]
to $\Rea z=-t$, taking the residue at zero. On this line
we apply Cauchy--Schwarz and the bound just proved to the
two $L$-functions. The Gaussian decay gives
\begin{align}
 S_H(X;\Phi,\boldsymbol\nu)
 &=\sum_r\frac{\tau_{\boldsymbol\nu}(r)}{\sqrt{\Nm r}}
                 W_0(\Nm r/X) A_{Hr}(X;\Phi)
                +O_{H,\Phi,\eps}(X^{1-t+\eps}).
 \label{approxshift}
\end{align}
For $Hr\in\cube$ we use $W_0(y)=1+O(y^{t+1/8})$ and
$|\tau_{\boldsymbol\nu}(r)|\le\tau(r)(\Nm r)^{-t}$.
Equation~\eqref{sumcub} and Lemma~\ref{counting}
give the displayed main term in \eqref{shiftmain}
with error $O_{H,\Phi,\eps}(X^{3/4+\eps}+X^{1-t-1/8+\eps})$.
For smooth $\Phi$ the exponent $3/4$ can be replaced by $1/2$. In the cube case the Kummer classes
in \eqref{projexact} are represented by units, so
the Hecke factors are fixed. On the line $1/2+\epsilon_0$
the remaining Euler product is
$O_{\epsilon_0,\eps}((\Nm(Hr))^\eps)$ as in the proof
of \eqref{Dmeanbd}. Moving the conductor line to this
position and summing over cubes gives the improvement
by rapid decay of $\ph$.

For smooth $\Phi$, \eqref{smoothforward} gives
$O(X^{1/2+\eps}X^{1/2-t+\eps})$ for the noncubes.
For the sharp cutoff we apply \eqref{retainedtwo} to the smooth
dyadic blocks $P\le X$, with the additional factor $P^{-t}$. Up to
$X^\eps$ the resulting bound is
\[
 \min\{X^{3/4}P^{1/3-t},\,X^{7/8}P^{1/8-t}\}.
\]
The two expressions agree at $P=X^{3/5}$. On each side of that
point the minimum is monotone, so it suffices to consider
$P=1,X^{3/5},X$. These give the three exponents in \eqref{shiftpower}.

For $P>X$ we separate the indices by a smooth dyadic partition
and Mellin inversion. Applying \eqref{freemeanbd} and
Cauchy--Schwarz and summing over conductor rectangles, we obtain
a bound $O_\eps(X^{1+\eps}P^{-t}(1+P/X)^{-3}\log(2P))$ for the full sum.
The cubes satisfy the same bound by \eqref{sumcub}.
This proves the theorem after decreasing $\eps$.
\end{proof}

\begin{cor}[A second region of continuation]\label{shiftcor}
Equation~\eqref{boundaryMDS} with a jointly holomorphic
remainder holds also in the region
\[
 \Rea s_i>1/2,\qquad
 \Rea w>\max\{1/2,\,3/2-\Rea s_1,\,3/2-\Rea s_2\}.
\]
\end{cor}
\begin{proof}
We use a smooth dyadic partition $\sum_{j\in\Z}\phi(2^{-j}y)=1$
on $(0,\infty)$, with $\phi\in C_c^\infty(0,\infty)$. Initially
for $\Rea w$ sufficiently large we subtract from \eqref{raw} the integral
\[
 \int_1^\infty (C(\boldsymbol\nu)\log y+
 D(\boldsymbol\nu))y^{-w}\dd y
 =\frac{C(\boldsymbol\nu)}{(w-1)^2}+
                  \frac{D(\boldsymbol\nu)}{w-1}.
\]
We apply the partition to the conductor sum and the integral.
For each sufficiently large $2^j$ we use \eqref{shiftmain} with $X=2^j$ and
$\Phi(y)=\phi(y)y^{-w}$ and multiply by $2^{-jw}$. The
integral cancels the main term exactly. The series of
differences converges normally on compact subsets of the
indicated region since only finitely many seminorms of
the weights enter. The finitely many other scales give
holomorphic functions. The two continuations agree by
uniqueness.
\end{proof}

As $t\downarrow0$ this boundary tends to one and the line in
\eqref{approxshift} approaches the pole of $1/z$. At $t=0$ the
saving in \eqref{indepbd} comes from Theorem~\ref{newrect}.

\section{A prime contribution to the dual sum}\label{sec:prime}

Matching the local character at $\la$ with the dual index in
\eqref{afe} gives a sum over all primary primes up to a common bound.
This calculation is independent of Theorem~\ref{central}.

\subsection{Matching the two local possibilities at three}
We assume $(H,3)=1$ and take the sharp cutoff. Put $T=X/9$. For each
primary prime $\pi$ with $\Nm\pi\le T$, we take $A=\pi$, $B=1$ in
Section~\ref{sec:root}. There is a unique character $\theta_\pi$ of
order dividing three modulo $\la^2$ with
$\theta_\pi(\omega)=\overline{\chi_\pi(\omega)}$. In fact, the six
units give all the invertible classes modulo $\la^2$. Let $\xi_\pi$
denote the resulting primitive Hecke character. Its conductor has norm
$3^e\Nm\pi\le X$, with $e=0$ if $\chi_\pi(\omega)=1$ and $e=2$
otherwise. In particular this selection includes every primary prime
up to $T$ exactly once in the chosen orientation.

Since $\pi\equiv1\bmod 3$, we have $\theta_\pi(\pi)=1$. For $e=2$ the
three pairs of residues $\pm1,\pm\omega,\pm\omega^2$ in the local
Gauss sum give
\[
 \kappa_{\theta_\pi}
 =\frac{2-\theta_\pi(\omega)-\theta_\pi(\omega)^2}{3}=1.
\]
Also $\chi_\pi(\lambda^3)=1$. Hence \eqref{rootfac} reads
\begin{equation}\label{primelocal}
 \epsilon_{\xi_\pi}=
 \begin{cases}
 \chi_\pi(\lambda)\GG(\pi)&(e=0),\\
 \GG(\pi)&(e=2).
 \end{cases}
\end{equation}

Let $\mathcal B_H^*=\{b:(b,3)=1,\ Hb^2\in\cube\}$. We use
\eqref{afe} with $Y_e=3^{3e}Y$ for each character with
$e=v_\la(\ff_\chi)$, where $Y>0$ is arbitrary. This choice affects
the two lengths in \eqref{afe} but leaves their product unchanged.
For each $b\in\mathcal B_H^*$ we select the dual index
\[
 r_e(b)=\begin{cases}\la^2 b&(e=0),\\ b&(e=2).\end{cases}
\]
For both values of $e$ we have
\begin{align}
 \frac{\tau(r_e(b))}{\sqrt{\Nm r_e(b)}}&=\frac{\tau(b)}{\sqrt{\Nm b}},
 &\frac{Y_e\Nm r_e(b)}{q_{\xi_\pi}^2}&=\frac{9Y\Nm b}{(\Nm\pi)^2},\label{matchw}\\
 \epsilon_{\xi_\pi}^2\,\xi_\pi(H)\overline{\xi_\pi(r_e(b))}
 &=\GG(\pi)^2\,\ind_{\pi\nmid Hb}. \label{matchphase}
\end{align}
Indeed $\tau(\la^2)=\sqrt{\Nm\la^2}=3$. For $e=0$ the factor
$\overline{\chi_\pi(\lambda^2)}$ cancels the square of
$\chi_\pi(\lambda)$ in \eqref{primelocal}. The condition on $Hb^2$
accounts for the remaining character values. For $e=2$ the same
condition suffices directly. In the terminology of
Corollary~\ref{dualcube} this selection contains both noncubes
and cubes, since $Hr_e(b)^2\in\cube$ precisely when $e=2$.

For an integer $k$ let
\begin{equation}\label{matched}
 P_{H,k}(T,Y)=
 \sum_{\substack{\pi\ {\rm primary\ prime}\\\Nm\pi\le T}}
 \Theta(\pi)^k\GG(\pi)^2
 \sum_{\substack{b\in\mathcal B_H^*\\\pi\nmid Hb}}
 \frac{\tau(b)}{\sqrt{\Nm b}}\,
 V\!\left(\frac{9Y\Nm b}{(\Nm\pi)^2}\right).
\end{equation}
Equations \eqref{matchw} and \eqref{matchphase} show that the
selected terms contribute $P_{H,0}$, or $2\Rea P_{H,0}$ if we
also include the conjugate characters. We introduce the auxiliary
averages with $k\ne0$ to specify which angular frequency gives a
main term under Conjecture~\ref{hypprime}. Put
\begin{equation}\label{mass}
 M_H=\sum_{b\in\mathcal B_H^*}\frac{\tau(b)}{\sqrt{\Nm b}},
 \qquad M_1=\prod_{\pp\ne\la}U_Q.
\end{equation}
Both expressions converge absolutely. In fact $b=b_0d^3$ with
$v_\pp(b_0)$ the least nonnegative residue of $v_\pp(H)$ modulo
three and $(d,3)=1$. This also gives convergence with an extra
factor $\log(2\Nm b)$.

\subsection{An unconditional bound from the cubic large sieve}
\begin{prop}\label{primebound}
For fixed $k\in\Z$ and $(H,3)=1$, uniformly for $T\ge2$ and $Y>0$,
\[
 P_{H,k}(T,Y)\ll_{H,k,\eps} T^{24/25+\eps}.
\]
\end{prop}
\begin{proof}
Put $h=k+1$. By \eqref{squareG}, on primes
$\Theta(\pi)^k\GG(\pi)^2=-\Theta(\pi)^h\overline{\GG(\pi)}$.
Lemma~\ref{thetaest} holds with $\Theta$ replaced by $\Theta^h$,
with a constant depending on $h$. In its proof we replace $x/|x|$
by $(x/|x|)^h$ on the fixed annulus and use $\Theta(e^3)^h$ in the
inversion over cubes. These changes preserve the derivative bounds
in \eqref{FourierL1}.

Let $\Lambda$ denote the ideal von Mangoldt function away from $3$,
and put $\log_{\Nm}(a)=\log\Nm a$. On a dyadic interval of norm
scale $Z$, set $U=Z^{2/25}$ and $\Delta=Z^{-1/25}$. We use the
convolution identity
\begin{align*}
 \Lambda
 &=\mu_{\le U}*\log_{\Nm}-\mu_{\le U}*\Lambda_{\le U}*\ind
   +\Lambda_{\le U}+\mu_{>U}*\Lambda_{>U}*\ind .
\end{align*}
Here $\ind$ is the constant function one. The identity follows by
expanding $\Lambda=\mu*\log_{\Nm}$ and
$\log_{\Nm}=\Lambda*\ind$. We apply it to the sum of
$\Lambda(a)\Theta(a)^h\overline{\GG(a)}$.
The first two terms have a short factor of norm at most $U^2$,
with coefficients bounded by $\tau(r)\log(2Z)$. In the first term
the other logarithm is absorbed into the smooth weight, costing
$O(\log(2Z))$ in its derivative bounds. The estimate \eqref{TypeI}
therefore applies. The third term vanishes on large blocks. In the
last term the two factors $\mu_{>U}$ and $\Lambda_{>U}*\ind$ have
norms exceeding $U$. Their coefficients are divisor bounded up to
logarithms, so \eqref{TypeII} applies. Smoothing the endpoints costs
$O((\Delta Z+\sqrt Z)\log(2Z))$. This gives $O_{k,\eps}(Z^{24/25+\eps})$
on each block, including a truncated last block. The Gauss sum
vanishes on proper prime powers. Removing the logarithm by partial
summation yields
\begin{equation}\label{primeunw}
 A_k(t):=\sum_{\substack{\pi\ {\rm primary\ prime}\\\Nm\pi\le t}}
 \Theta(\pi)^k\GG(\pi)^2\ll_{k,\eps}t^{24/25+\eps}.
\end{equation}
For fixed $b$, the function $t\mapsto V(9Y\Nm b/t^2)$ has uniformly
bounded supremum and total variation by \eqref{decay}. Removing primes
dividing $Hb$ costs $O_H(1)$ after summing over $b$, by the logarithmic
convergence following \eqref{mass}. Partial summation of
\eqref{primeunw} now gives the assertion.
\end{proof}

For $Y=X^{199/100}$ the full dual sum with these lengths still satisfies
the bound $O_{H,\eps}(X^{99/100+\eps})$. Indeed, the proof of
\eqref{roots} works for each fixed $e$ in \eqref{AB}. We may therefore
apply \eqref{oneterm} with $Y_e$ for each of the finitely many $e$.
Subtracting the contribution in Proposition~\ref{primebound} preserves
this bound for the other dual terms.

\subsection{A conditional refinement for the same prime sum}\label{sec:cond}

We take the prime averages in the OpenAI preprint
\cite[Theorems 1.1 and A.1]{OA} as a conjecture. Squaring a cubic Gauss
sum shifts the angular mode, so the distinction between the zero and
nonzero modes is essential.

\begin{hyp}[Prime Gauss sums in fixed angular modes]\label{hypprime}
Let $c_*=(2\pi)^{2/3}/(3\Gamma(2/3))$. For each fixed integer $\ell$,
as $t\to\infty$,
\begin{equation}\label{OAeq}
 \sum_{\substack{\pi\ {\rm primary\ prime}\\\Nm\pi\le t}}
 \Theta(\pi)^\ell\GG(\pi)
 =\ind_{\ell=0}\frac65 c_*\frac{t^{5/6}}{\log t}
 +o_\ell\!\left(\frac{t^{5/6}}{\log t}\right).
\end{equation}
\end{hyp}
We use this assertion only for fixed $\ell$ and with no restriction
on the ray class of $\pi$. To see which value of $\ell$ occurs in
\eqref{matched}, we use \eqref{squareG} on primes to write
\[
 \Theta(\pi)^k\GG(\pi)^2
 =-\overline{\Theta(\pi)^{-k-1}\GG(\pi)}.
\]
Thus the original moment corresponds to $k=0$ and hence to
$\ell=-1$ in \eqref{OAeq}. The first moment for $\ell=0$ alone
does not give the cancellation for $\GG(\pi)^2$ predicted in
\cite[(A.14)]{OA}.

\Needspace{15\baselineskip}
\begin{thm}[Conditional estimate for the prime contribution]\label{condthm}
Assume Conjecture~\ref{hypprime}. Fix $H$ prime to $3$. For every fixed
integer $k\ne-1$, uniformly in $Y>0$,
\begin{equation}\label{condzero}
 P_{H,k}(T,Y)=o_{H,k}\!\left(\frac{T^{5/6}}{\log T}\right).
\end{equation}
For the auxiliary angular average $k=-1$ and any $Y=o(T^2)$,
\begin{equation}\label{condmain}
 P_{H,-1}(T,Y)=-\frac65 c_* M_H\,\frac{T^{5/6}}{\log T}
       +o_H\!\left(\frac{T^{5/6}}{\log T}\right).
\end{equation}
In particular, the selected terms of the untwisted second moment,
including both orientations, contribute
$2\Rea P_{1,0}(X/9,Y)=o(X^{5/6}/\log X)$.
\end{thm}
\begin{proof}
Write $B(t)=t^{5/6}/\log t$ for $t\ge 2$. Conjugating \eqref{OAeq} at
$\ell=-k-1$ gives
\[
 A_k(t)=-\ind_{k=-1}\frac65 c_* B(t)+o_k(B(t)).
\]
When $k\ne-1$, $\sup_{2\le t\le T}|A_k(t)|=o_k(B(T))$. Partial summation
as in Proposition~\ref{primebound} gives \eqref{condzero}, uniformly
in $b$ before multiplication by $\tau(b)/\sqrt{\Nm b}$ and summation.
The excluded primes again contribute $O_H(1)$.

For $k=-1$, fix $b$ and $0<\eta<1$. On $[\eta T,T]$ the weight
$V(9Y\Nm b/t^2)$ tends to one and its total variation tends to zero
by \eqref{decay}. On the complementary interval the weighted and
unweighted sums are both $O(B(\eta T))$ for large $T$. Partial
summation followed by $T\to\infty$ and then $\eta\downarrow0$ gives
the claimed limit for each $b$. The same variation bound gives an
$O(B(T))$ majorant independent of $b$. Dominated convergence using
\eqref{mass} proves \eqref{condmain}.
\end{proof}

For $H=(1)$ the selected terms have $b=d^3$, $(d,3)=1$, and $k=0$.
Including both orientations, Proposition~\ref{primebound} gives
$2\Rea P_{1,0}(X/9,Y)\ll_\eps X^{24/25+\eps}$ unconditionally,
uniformly in $Y$. Conjecture~\ref{hypprime} improves this estimate
only for the selected prime sum. The main term in \eqref{condmain}
belongs to the auxiliary average $k=-1$, and \eqref{unitcase} for the
full moment is unconditional.

\Needspace{12\baselineskip}

\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt plus .5pt}
\raggedright

\bibitem{BF} H. M. Bui and A. Florea,
\emph{Moments of Dirichlet $L$-functions with prime conductors over function fields},
\href{https://doi.org/10.1016/j.ffa.2020.101659}{Finite Fields Appl. \textbf{64} (2020), 101659}.

\bibitem{DFDS} C. David, A. de Faveri, A. Dunn and J. Stucky,
\emph{Non-vanishing for cubic Hecke $L$-functions},
\href{https://arxiv.org/abs/2410.03048v4}{arXiv:2410.03048v4}.

\bibitem{DFLnv} C. David, A. Florea and M. Lal\'in,
\emph{Nonvanishing for cubic $L$-functions},
\href{https://doi.org/10.1017/fms.2021.62}{Forum Math. Sigma \textbf{9} (2021), e69}.

\bibitem{DFLmean} C. David, A. Florea and M. Lal\'in,
\emph{The mean values of cubic $L$-functions over function fields},
\href{https://doi.org/10.2140/ant.2022.16.1259}{Algebra Number Theory \textbf{16} (2022), 1259--1326}.

\bibitem{DIPP} A. Diaconu, B. Ion, V. Pa\c{s}ol and A. A. Popa,
\emph{On the second moment and non-vanishing of central values of
Hecke $L$-functions of $r$-th order characters},
\href{https://arxiv.org/abs/2607.27131v1}{arXiv:2607.27131v1}.

\bibitem{dF} A. de Faveri, \emph{Optimal large sieve for fixed order characters},
\href{https://arxiv.org/abs/2610.04045v1}{arXiv:2610.04045v1}.

\bibitem{DR} A. Dunn and M. Radziwi{\l}{\l},
\emph{Bias in cubic Gauss sums: Patterson's conjecture},
Ann. of Math. (2) \textbf{200} (2024), 967--1057.
Equation numbers refer to \href{https://arxiv.org/abs/2109.07463v3}{arXiv:2109.07463v3}.

\bibitem{Flo} A. Florea,
\emph{The second and third moment of $L(1/2,\chi)$ in the hyperelliptic ensemble},
\href{https://doi.org/10.1515/forum-2015-0152}{Forum Math. \textbf{29} (2017), 873--892}.

\bibitem{GR} S. Goel and A. Ray,
\emph{The second moment of cubic Dirichlet $L$-functions over function fields},
\href{https://arxiv.org/abs/2505.12015v2}{arXiv:2505.12015v2}.

\bibitem{HB} D. R. Heath-Brown,
\emph{Kummer's conjecture for cubic Gauss sums},
Israel J. Math. \textbf{120} (2000), 97--124.

\bibitem{Hong} Z. Hong,
\emph{A secondary term in the first moment of primitive cubic Dirichlet
$L$-functions}, \href{https://arxiv.org/abs/2611.01451v2}{arXiv:2611.01451v2}.

\bibitem{fusion} \emph{One reflection and local tubes for the second moment of primitive cubic characters},
unpublished manuscript.

\bibitem{OA} OpenAI, \emph{An unconditional first moment for cubic Gauss sums},
\href{https://github.com/openai/math/blob/main/preprints/An-unconditional-first-moment-for-cubic-Gauss-sums-September-25-2026/paper.pdf}{preprint dated September 25, 2026}.
The assertions of Theorems 1.1 and A.1 and equation (A.14) are treated
here as conjectural.

\bibitem{Pat} S. J. Patterson,
\emph{A cubic analogue of the theta series},
J. Reine Angew. Math. \textbf{296} (1977), 125--161.
\end{thebibliography}
\endgroup
\end{document}